%% file: main.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all,pdfauthor={Skander Jeddi},pdftitle={The Two-Color Path Decomposition and Universal Torsion Realization in Quota-Downset Chessboard Complexes},pdfsubject={Combinatorial topology and integral homology},pdfkeywords={chessboard complexes, quota downsets, homology, torsion, Smith normal form}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\bc}[2]{\binom{#1}{#2}}
\newcommand{\Ht}{\widetilde H}
\newcommand{\Ct}{\widetilde C}

\newcommand{\gr}{\mathrm{gr}}
\title[Quota-downset chessboard complexes]{The Two-Color Path Decomposition and Universal Torsion Realization in Quota-Downset Chessboard Complexes}
\author{Skander Jeddi}
\date{January 2, 2027 (Version 4)}
\begin{document}
\begin{abstract}
Let \(X_n(P)\) be the simplicial complex of partial colorings of \(n\) labelled slots, with at most one color per slot and total color profile in a coordinatewise downset \(P\).
We prove that every two-color \(X_n(P)\) has torsion-free integral reduced homology, without an anchor or rectangular-quota assumption. The proof splits the signed exterior module integrally and multigradedly into free blocks and an explicit path-incidence residual, simultaneously for every downset on the board.
In contrast, with three colors every finite abelian group occurs as the entire torsion subgroup of the reduced homology in one degree, with explicit free rank, no other reduced homology, and slot permutations acting on the torsion by their sign. Thus three colors are sharp for arbitrary profile downsets. A relative projection of the primitive tensor-cycle basis reduces complete-lower-skeleton exclusions to subset-interval incidence; the construction realizes both individual cyclic orders and full classical Wilson diagonal forms. 
We also characterize when these complete-lower-skeleton complexes have finite reduced homology without a free or top-degree summand: a necessary orbit-matching condition removes interior ternary exclusions, after which small binomial incidence matrices determine nonsingularity, group order, a filtered integral presentation, and the entire primary group at primes exceeding the board size.
We extend the pure-finite criterion to arbitrary lower omissions without increasing the board size. An endpoint-box projection resolution accounts for all color numbers under an explicit local acyclicity hypothesis. With three colors, pure realization is nonuniversal: every cyclic group occurs, but a noncyclic pure group needs at least four generators, and its board size is at most one more than its generator count. The three-color rank-four catalog has exactly three groups. Finally, for every three-color quota downset, with arbitrary lower omissions, free ranks and all integral invariant factors are computable deterministically in polynomial bit complexity in the board size, with binary-encoded multiplicities and without large-integer factorization. The algorithm combines an integral finite-precision bound, small rank-two tensor coefficient modules, and strict multigraded reconstruction of a quotient-bundle linear resolution. The corresponding unrestricted small-prime homology algorithm for four or more colors is not established. On three slots a finite-group action criterion determines exactly which primary groups are purely realizable.

On exactly four slots with unrestricted color count we now obtain a complete decision theorem for pure finite homology in the only possible nonzero finite degrees, one and two. A finite abelian group \(G\) occurs solely in reduced first homology if and only if its order is prime to six. Necessity follows from integral triviality of the slot action on finite pure first homology, Klein-group localization at two, and a fixed-graph parity argument at three. Sufficiency is an actual quota construction using integral apex condensation and a transport-neutral signed-degree block. For pure second homology, arbitrary lower omissions give no additional realizable groups: the existence question reduces exactly to nonsingular equivariant integral endomorphisms of sums of four ordinary permutation modules. We prove a bounded local Smith decision criterion with at most \(46r\) dimensions, where \(r\) is the generator rank of the 2-primary component of the prescribed group, and an effective fixed-rank polynomial-bit decision procedure. The complexity concerns decision, not the size or construction time of expanded realizing boards. The previously established elementary and rank-three invariant-factor classifications are retained. The results concern arbitrary quota downsets rather than rectangular chessboard complexes.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\section{Introduction}

A generalized chessboard complex typically constrains the number of rooks in each row and column. Here column capacity is one, and the vector of row occupancies must belong to an arbitrary coordinatewise downset. This allows different maximal profiles on the same board. In particular, a union of several quota boxes need not itself be a quota box.

We study torsion in this larger class, retaining the strong symmetry of all permutations of the slots. The original torsion theorems and their computational and structural extensions motivate this revision.

\begin{itemize}
\item Every two-color profile downset, at every board size, has torsion-free integral reduced homology. We obtain exact ranks by a compatible graded exterior splitting and a path residual (Theorems~\ref{thm:path} and~\ref{thm:two}).
\item Three colors suffice to realize every finite abelian group as the \emph{entire torsion subgroup}, with explicit generators, degree, free rank, and slot symmetry. Theorem~\ref{thm:universal} proves that three is the minimum for every nontrivial torsion group.
\item In the complete-lower-skeleton class, pure finite homology is governed by exact orbit matching and small binomial blocks (Theorems~\ref{thm:pure} and~\ref{thm:local}). The resulting criterion distinguishes the realization of prescribed torsion from realization without additional free homology.
\item Theorem~\ref{thm:rankgap} proves a sharp obstruction to pure universality and gives the complete rank-four catalog, independent of the order of the proposed group. Theorem~\ref{thm:allthree} gives the complete deterministic polynomial-bit three-color integral homology algorithm, and Theorem~\ref{thm:projection} gives an all-color projection resolution under local acyclicity. Theorem~\ref{thm:unrestrictedpure} replaces the full-lower-skeleton assumption by an exact equivalence for arbitrary three-color pure finite profiles.
\item With unrestricted color count, on exactly four slots the elementary and rank-three 2-primary possibilities were completely classified (Theorem~\ref{thm:four}); Section~\ref{sec:localization} establishes general prime-power slot restrictions. Theorem~\ref{thm:threefixed} gives the exact three-slot group-action criterion. These results do not impose the three-color rank-gap restriction.
\item In degree two on four slots, Theorems~\ref{thm:orbit-universal-four}, \ref{thm:lower-omission-four}, and~\ref{thm:h2-fpt-four} give universal ordinary orbit presentations, exact removal of lower omissions for group existence, and bounded, effective fixed-rank decision, respectively. All exponents are covered, without a claim about a compact realizing board.
\item In degree one on four slots, Theorem~\ref{thm:h1-four} completes the classification: precisely groups of order prime to six occur. The necessity uses the triviality of the integral slot action and two different prime obstructions; the sufficiency constructs all allowed cyclic orders using a signed-degree neutral block and then takes direct sums.
\end{itemize}

The distinction from rectangular quotas is important. Joji\'c, Vre\'cica and \v{Z}ivaljevi\'c establish connectivity and shellability for multiple chessboard complexes in a stable range \cite[Theorems 3.2 and 4.4]{JVZ}. Limonchenko and Yu give a much broader small-row classification, including torsion-freeness for rectangular quotas with at most three rows and more general column capacities \cite{LY}. Our three-color torsion families are nonrectangular. In particular, they are not counterexamples to that classification.

Björner, Wachs and Welker's poset fiber theorems \cite{BWW}, together with the rectangular shellability result, already yield abstract stable homology formulas for arbitrary feasible profile downsets. We explain the overlap in Section~\ref{sec:literature}. The chain-level exterior construction in Section~\ref{sec:exterior} is related to Joha's characteristic-independent exterior socle series \cite{Joha}; the full two-color path residual works at every anchor and gives a simultaneous integral description for all restrictions. Wilson's diagonal form \cite{Wilson}, Bier's integral bases \cite{Bier}, and the subset-intersection block methods of Ducey et al.\ \cite{Ducey} are central to the last part. We credit these matrix results explicitly; no new general Johnson-scheme Smith problem is claimed.

The paper supplies proofs rather than an experimental homology classification. Small exact Smith calculations serve as controls and examples, not as evidence replacing the global arguments. It makes no historical priority claim.

\section{Quota downsets and oriented complexes}\label{sec:setup}

Let \(n,k\geq0\). There are \(n\) labelled slots and \(k\) colors. A \emph{feasible profile} is a vector \(a=(a_1,\ldots,a_k)\in\N^k\) with \(|a|=\sum_i a_i\leq n\). A \emph{quota downset} \(P\) is a set of feasible profiles closed under coordinatewise decrease. Define \(X_n(P)\) to consist of the partial colorings
\[
  (S_1,\ldots,S_k),\qquad S_i\subseteq[n],\quad
  S_i\cap S_j=\varnothing\ (i\ne j),\quad (|S_1|,\ldots,|S_k|)\in P.
\]
We distinguish the empty-face complex \(P=\{0\}\) from the void complex \(P=\varnothing\). A face of size \(d\) lies in augmented simplicial degree \(d-1\). Its orientation is the increasing order of occupied slots, regardless of color. Thus deletion or insertion at a slot has sign \((-1)^{c}\), where \(c\) is the number of occupied earlier slots.

For a commutative coefficient ring \(A\), define the graded tensor algebra
\begin{equation}\label{eq:R}
 R_n(A)=\bigotimes_{v=1}^n{}^{\gr}
 \left(A\oplus\bigoplus_{i=1}^k A x_{iv}\right).
\end{equation}
All \(x_{iv}\) have total degree one and multidegree \(e_i\); two positive-degree letters in the same slot multiply to zero. Different slots anticommute in odd degrees. The increasing-slot basis consists of partial colorings. Define
\[
 M_i=\sum_v x_{iv},\qquad E_A=\Lambda_A(\ell_1,\ldots,\ell_k),
 \qquad \ell_i\cdot w=M_i w.
\]
Here \(M_i^2=0\) and \(M_iM_j=-M_jM_i\), even over \(A=\Z\). Left multiplication by \(M_i\) is signed insertion of color \(i\). We write \(M_J=\prod_{i\in J}M_i\) in increasing order and \(M_*=M_{[k]}\).

The dimension of the multidegree-\(a\) lattice over \(\Z\) is
\begin{equation}\label{eq:x}
 x_a=x_a(n,k)=\frac{n!}{(n-|a|)!\prod_i a_i!}.
\end{equation}
By convention \(x_a=0\) for any negative coordinate or \(|a|>n\).
The augmented cochain complex is precisely
\begin{equation}\label{eq:quotient}
 \Ct^\bullet(X_n(P);A)=R_n(A)\Big/\bigoplus_{a\notin P}R_n(A)_a,
 \qquad \delta=\sum_i M_i .
\end{equation}
The quotient is graded because the complementary degrees are upward closed, hence an exterior submodule. The cochain index is total degree minus one. Its degreewise dual over \(\Z\) is the ordinary oriented augmented chain complex. It is the \emph{signed} insertion in \eqref{eq:quotient}, not the unsigned colored inclusion operator, that gives simplicial homology.

\section{Integral exterior splitting}\label{sec:exterior}

We first prove a general exterior decomposition, then identify the entire residual for two colors. The proof works over every field and lifts integrally using primitivity. It is included to avoid requiring an external integral splitting theorem.

\begin{lemma}[One-blank common socle]\label{lem:socle}
Over any commutative ring \(A\), at a feasible degree \(a\) with \(|a|<n\),
\begin{equation}\label{eq:socle}
 \left(\bigcap_{i=1}^k\ker M_i\right)_a=M_*R_n(A)_{a-\one}.
\end{equation}
An analogous statement for selected colors holds by freezing the other colors, with the same positive blank count.
\end{lemma}
\begin{proof}
The reverse inclusion follows from the exterior relations. Induct lexicographically on \(k,n\). For \(k=0\) both sides are the whole module. For \(n=0\) there is no positive blank grade. A selected color of degree zero gives an injective insertion map at any positive blank count: with the other colors fixed there is one basis element, and its insertions are distinct with unit signs; distinct fixed other-color sets stay disjoint. Thus both sides vanish in that case.

Write \(d=|a|\). For a homogeneous common-kernel vector, split the last slot as
\[
 w=w_0\otimes1+\sum_i w_i\otimes x_{in}.
\]
The components \(w_0,w_i\) have sizes \(d,d-1\) on the first \(n-1\) slots. Let \(M'_j\) denote insertion on those slots. The common-kernel equations, by the graded tensor convention, are
\[
 M'_j w_0=0,\qquad
 M'_j w_i=-(-1)^d\delta_{ij}w_0 .
\]
Fix a color \(i\). Freeze its occupied slots in \(w_i\). Identify each resulting fiber with the signed algebra on the remaining slots by multiplying the fixed color-\(i\) monomial on the right, with its unit reordering sign. Left multiplication by any other color commutes with this identification, since terms using a frozen slot vanish. This fiber has positive blank count \(n-d\). The induction on the number of colors gives
\[
 w_i=\Bigl(\prod_{j\ne i}M'_j\Bigr)y
\]
for a homogeneous preimage assembled across the fibers. Consequently \(w_0=\pm M'_*y\). Absorb the sign into \(y\) and subtract \(M_*(y\otimes1)\) from \(w\). The blank component is now zero. All the remaining colored components are killed by all \(M'_j\) and have positive blank count \(n-d\), so the induction on \(n\) makes each one a full product image. Applying \(M_*\) with the last colored slot already occupied attaches these images, with no additional last-slot insertions. Their sum recovers the remaining vector. This proves \eqref{eq:socle} integrally, with no division.
\end{proof}

Define
\begin{equation}\label{eq:m}
 m_b=\sum_{0\leq u\leq b}(-1)^{|u|}x_{b-u}
 \quad (|b|\leq n-k),
\end{equation}
and set \(m_b=0\) for negative coordinates or \(|b|>n-k\).

\begin{theorem}[Integral free-interior split]\label{thm:free}
There is a multigraded integral \(E_\Z\)-module isomorphism
\[
 R_n(\Z)\simeq
 \bigoplus_{|b|\leq n-k} E_\Z[-b]^{m_b}\ \oplus N,
 \qquad N_b=0\ (|b|\leq n-k),\quad M_*N=0.
\]
It may be chosen once for the full board, independently of \(P\). The residual is a free abelian group in every degree. For every \(b\), the map \(M_*:R_n(\Z)_b\to R_n(\Z)_{b+\one}\) has only unit nonzero Smith factors.
\end{theorem}
\begin{proof}
First work over a field \(K\). Every nonzero left ideal of \(E_K\) contains \(\ell_{[k]}\): in a nonzero polynomial choose an inclusion-minimal supported monomial \(\ell_J\) and left multiply by the complementary monomial. Only terms supported in \(J\) survive, and there is no smaller supported term. Therefore if \(\ell_{[k]}y\ne0\), the map \(e\mapsto ey\) embeds a shifted regular module.

The regular module splits off over a field. In detail, \(\tau\) denotes the top-coefficient map, and the pairing \((u,e)\mapsto\tau(ue)\) is perfect, with signed complementary monomials as dual bases. The map \(e\mapsto(u\mapsto\tau(ue))\) identifies the regular left module with \(E_K^*\), with left action \((af)(u)=f(ua)\). The latter is injective because
\(\operatorname{Hom}_{E_K}(-,E_K^*)\simeq\operatorname{Hom}_K(-,K)\) is exact. Taking the degree-zero part of a retraction makes it multigraded. Peel off these regular summands until the residual has zero full-product action. This terminates by finite dimension.

By Lemma~\ref{lem:socle}, projected onto the residual, its common socle is zero in sizes \(<n\). If a nonzero homogeneous residual element has size at most \(n-k\), choose an inclusion-maximal product of distinct generators which does not annihilate it. Its image lies in the common socle; the product has length \(<k\), so its size is \(<n\), a contradiction. Hence the residual is zero through size \(n-k\). Every free-generator grade has \(|b|\leq n-k\), because the full product raises size by \(k\). Comparing dimensions in these grades gives
\[
 x_b=\sum_{J\subseteq[k]}m_{b-\one_J}.
\]
Formal inversion of \(\prod_i(1+z_i)\) yields \eqref{eq:m}. The full-product rank on degree \(b\) therefore equals \(m_b\) over every field, including at the boundary where the target size is \(n\).

Now work integrally. Equality of rational and every prime-field rank of the full-product map implies its nonzero Smith factors are units. Its image is therefore primitive in each target grade. In a nonzero homogeneous image choose a primitive \(z=M_*y\) and an integral functional \(\lambda\), supported on its grade, with \(\lambda(z)=1\). Define the regular-dual map
\[
 m\longmapsto (u\longmapsto\lambda(um)).
\]
It is left \(E_\Z\)-linear by the same dual action. The top-coefficient pairing on \(E_\Z\) is unimodular, so its inverse produces a map \(r:R_n(\Z)\to E_\Z[-b]\) with \(b=\deg y\). It preserves multidegrees and sends \(y\) to \(1\), because the functional on \(uy\) is zero outside top exterior degree and is one on the top monomial. Hence \(e\mapsto ey\) is split injective, with retraction \(r\).

The remaining direct summand inherits primitivity of all full-product images: the cokernel of the residual image is a direct summand of that of the original image, which is torsion-free. Repeat the primitive-element construction until the residual has zero full-product action. Each step removes \(2^k\) abelian ranks. The remaining residual is graded free abelian, and the same common-socle argument establishes its required support. This proves the claimed split over \(\Z\), without invoking self-injectivity over the integers.
\end{proof}

For \(b\in P\), let
\[
 K_b(P)=\{J\subseteq[k]:b+\one_J\in P\},
\]
a simplicial complex on the colors (possibly with ghost vertices).

\begin{corollary}\label{cor:link}
Fix the split in Theorem~\ref{thm:free}. For every downset \(P\), the augmented cochains decompose integrally into \(m_b\) copies of the augmented cochains of \(K_b(P)\) shifted upward by size \(|b|\), for all \(b\in P\), \(|b|\leq n-k\), plus the quotient residual \(N_P\). The residual cochains occur only in simplicial degrees at least \(n-k\). The decompositions commute with the quotient maps for smaller downsets.
\end{corollary}
\begin{proof}
Quotienting by all outside grades acts separately on each multigraded summand. A regular block has basis \(\ell_J y_b\); the surviving monomials are exactly those with \(J\in K_b(P)\), and left multiplication by \(\sum_i\ell_i\) gives the ordered-color augmented cochain differential. Its index is \(|b|+|J|-1\). The residual support follows from Theorem~\ref{thm:free}. All constructions are multigraded, hence the quotient compatibility.
\end{proof}

The splitting need not be slot-equivariant. Even for a single color with \(n>1\), an integral invariant retraction onto the constant line would have to be a constant functional taking value one on the all-one vector, impossible. The construction is an integral chain-level split, not a decomposition as \(\Z\mathfrak S_n\)-modules.

\section{The complete two-color path residual}\label{sec:two}

For \(k=2\), write \(x,y\) for the exterior generators. Let \(n\geq1\). Define an \(E_\Z\)-module \(N^{\mathrm{path}}_n\) with basis
\[
 v_i\text{ in degree }(i,n-1-i),\quad 0\leq i<n,
 \qquad
 u_i\text{ in degree }(i,n-i),\quad 0\leq i\leq n,
\]
and actions
\begin{equation}\label{eq:path}
 xv_i=u_{i+1},\qquad yv_i=u_i,\qquad xu_i=yu_i=0.
\end{equation}

\begin{theorem}[Two-Color Path Decomposition]\label{thm:path}
There is a multigraded integral decomposition
\[
 R_n(\Z)\simeq
 \bigoplus_{|b|\leq n-2}E_\Z[-b]^{m_b}
 \ \oplus N^{\mathrm{path}}_n
\]
with explicit primitive projection onto, and section of, the path residual. It descends to every quota downset on the same board, including nonmonotone and nonrectangular quotas.
\end{theorem}
\begin{proof}
Define \(\pi:R_n(\Z)\to N^{\mathrm{path}}_n\) on oriented slot words as follows. A fully occupied word with \(i\) letters \(x\) maps to \(u_i\). A one-blank word with \(i\) letters \(x\) and blank at slot \(j\) maps to \((-1)^{j-1}v_i\). All words with at least two blanks map to zero.

This is exterior-linear. At full words insertions vanish. At a one-blank word, inserting either color produces the indicated adjacent full output with coefficient \((-1)^{j-1}\), as in \eqref{eq:path}. For two blanks \(j<l\), the two insertions of a fixed color have the same residual profile after projection and opposite signs:
\[
 (-1)^{(j-1)+(l-1)},\qquad
 (-1)^{(l-2)+(j-1)} .
\]
They cancel. At three or more blanks the projection still vanishes on all insertions.

A section \(\sigma\) in literal slot-word notation is
\[
 \sigma(u_i)=x^i y^{n-i},\qquad
 \sigma(v_i)=(-1)^i x^i\,\square\,y^{n-1-i}.
\]
The symbols here denote successive colored slots and \(\square\) the unique blank, not powers of a single exterior generator. Inserting either color in this blank produces the corresponding sorted full word, with total sign \(+1\). Thus \(\sigma\) is graded exterior-linear and \(\pi\sigma=1\).

Write \(F\) for the primitive free summand from Theorem~\ref{thm:free} with \(k=2\). Its generators have total degree at most \(n-2\), so \(\pi F=0\). The Hilbert series of the residual is
\[
 H_N(s,t)=\sum_{i=0}^n s^it^{n-i}+
           \sum_{i=0}^{n-1}s^it^{n-1-i}.
\]
The difference \((1+s+t)^n-H_N(s,t)\) vanishes at both \(s=-1\) and \(t=-1\), since the displayed sums telescope. It is divisible in \(\Z[s,t]\) by \((1+s)(1+t)\) and the quotient has total degree at most \(n-2\). The coefficients of that quotient are exactly \(m_b\) by \eqref{eq:m}. Hence \(F\) and \(\ker\pi\) have equal rank in every multidegree. Since \(F\) is primitive in \(R_n(\Z)\), it equals \(\ker\pi\). This proves the decomposition and, since all maps preserve multidegrees, the compatibility with downset quotients.
\end{proof}

When \(n=1\) the free part is zero and \eqref{eq:path} is the original three-element module. For \(n=0\), the only possible surviving word is the empty word, giving \(\Z\) in augmented degree \(-1\) if allowed; otherwise everything is zero.

\begin{theorem}[All-anchor two-color torsion-freeness]\label{thm:two}
Every two-color quota-downset complex \(X_n(P)\) has torsion-free integral reduced homology and cohomology. All nonzero Smith factors of its signed simplicial boundary maps are units. The same unit assertion holds for signed insertion using any subset of the two colors. Exact ranks are given by the formulas below.
\end{theorem}
\begin{proof}
For each retained generator profile \(b\) in the free summand, write \(X,Y,XY\) for the indicators of \(b+(1,0),b+(0,1),b+(1,1)\in P\), respectively. The truncated regular block is the cochain complex on the empty face, some subset of the two vertices, and possibly their edge. It has a single free cohomology generator in size \(|b|\) if neither \(X\) nor \(Y\) is present, and one in size \(|b|+1\) if both are present but \(XY\) is absent. Otherwise it is acyclic. Its nonzero Smith factors are units in every case. Multiply these contributions by \(m_b\).

The surviving path residual has vertex rows and edge columns
\[
 V=\{i:(i,n-i)\in P\},\qquad
 A=\{i:(i,n-1-i)\in P\},
\]
respectively. Its only differential is from size \(n-1\) to \(n\), sending \(v_i\) to the sum of the retained \(u_i,u_{i+1}\). Multiplying row \(i\) by \((-1)^i\) turns this into a submatrix of an oriented path incidence matrix. Every minor of such a matrix is \(0,\pm1\): expand along a column having at most one nonzero entry, if possible, otherwise the row sum is zero. The same argument applies to the row-restricted matrix, including half-edges and zero columns. Hence all nonzero Smith factors are units.

To compute its rank, start with the path graph on all \(n+1\) vertices and keep precisely the edges \(A\). Let \(C\) be the number of connected components all of whose vertices belong to \(V\), including isolated vertices. The kernel of the transpose of the row-restricted incidence consists of constant vectors on each component, extended by zero on the omitted vertices. Thus a component contributes one kernel dimension exactly if every vertex of that component is retained. The rank is \(r=|V|-C\). Add \(|A|-r\) free generators in size \(n-1\) and \(|V|-r\) in size \(n\) to the free-block ranks above. Size is converted to simplicial degree by subtracting one.

If only one color is active in the differential, the path matrix has at most one unit per column and per row; the truncated free blocks likewise split into elementary unit maps or zero maps. This proves the supplementary unit claim. Finally the dual integral chain complexes have the same unit Smith factors and the same free homology ranks, by universal coefficients or direct dualization.
\end{proof}

\begin{example}[Nonrectangular and outside the box-fiber stable range]
For \(n\geq5\), let \(P\) be the union of quota boxes with maximal profiles \((n-1,1)\) and \((1,n-1)\). The only free-block cohomology contribution comes from \(b=(1,1)\), with \(m_{(1,1)}=n^2-3n+1\). Its size is three. The path retains \(V=\{1,n-1\}\) and \(A=\{0,1,n-2,n-1\}\), so \(r=2\). Consequently
\[
 \Ht_2(X_n(P);\Z)\simeq\Z^{n^2-3n+1},\qquad
 \Ht_{n-2}(X_n(P);\Z)\simeq\Z^2,
\]
with all other reduced groups zero. Both maximal profiles have total \(n\) and support two, outside the sufficient box-fiber bound in Section~\ref{sec:literature}. The example illustrates the all-anchor formula; no claim is made that its abstract homology could not have been computed by some earlier method.
\end{example}

\section{Three colors and the interval projection}\label{sec:interval}

We now exploit the full lower skeleton and remove selected maximal profile orbits. This regime is enough to realize all finite cyclic torsion orders and, subsequently, every finite abelian torsion group.

Let \(X\) be the full join of \(n\) three-point sets, with colors \(1,2,3\) in each slot. We take \(n\geq2\). Write \(Y=X_n(P)\) for any quota downset obtained by retaining every face of size \(<n\) and an arbitrary union of full profile orbits. Let \(\mathcal R\subseteq\{0,\ldots,n\}\) be the retained \emph{binary} weights, so full profile \((n-r,r,0)\) is retained precisely when \(r\in\mathcal R\). Let \(\mathcal T\) be the omitted full profiles \((a,b,c)\) with \(c>0\). These data determine \(Y\).

\begin{theorem}[Subset-interval matrix]\label{thm:interval}
Define an integer matrix \(L\) with columns indexed by subsets \(S\subseteq[n]\) of sizes in \(\mathcal R\) and rows indexed by omitted words from profiles in \(\mathcal T\). A row word is determined by its disjoint color-\(2\) and color-\(3\) slot sets \(B,C\); all remaining slots have color \(1\). Set
\[
 L_{(B,C),S}=\one_{\{B\subseteq S\subseteq B\cup C\}}.
\]
Then
\begin{equation}\label{eq:relative}
 \Ht_{n-1}(Y;\Z)\simeq\ker L,\qquad
 \Ht_{n-2}(Y;\Z)\simeq\coker L,\qquad
 \Ht_q(Y;\Z)=0\quad(q\ne n-1,n-2).
\end{equation}
The identifications arise from integral unit elimination in a relative presentation.
\end{theorem}
\begin{proof}
At every slot, the augmented chain complex in size grading is \(\Z^3\to\Z\), the summation map. The ordered basis change to the differences \(1-3,2-3\) and the letter \(3\) is unimodular. The first two degree-one generators are cycles and the last maps to the empty face with coefficient one. Tensor these decompositions with the usual graded signs. Every tensor summand containing a unit two-term factor is contractible, so the top reduced homology of \(X\) is free of rank \(2^n\), with primitive cycle basis
\[
 z_S=\bigotimes_{v\in[n]}
 \begin{cases}
  2_v-3_v,&v\in S,\\
  1_v-3_v,&v\notin S,
 \end{cases}
 \qquad S\subseteq[n],
\]
where tensor factors are in slot order. All lower reduced groups of \(X\) vanish.

The relative chain complex \(C(X,Y)\) is concentrated in degree \(n-1\), free on omitted full words. The pair long exact sequence gives
\[
 0\to\Ht_{n-1}(Y)\to \Z^{2^n}
 \xrightarrow{\ \Phi\ }\Z^{\{\text{omitted full words}\}}
 \to\Ht_{n-2}(Y)\to0,
\]
and all lower reduced groups of \(Y\) vanish. The map \(\Phi\) projects the actual full cycle \(z_S\) to its coefficients on omitted oriented full words.

A binary omitted word with color-\(2\) subset \(U\) has coefficient \(\delta_{S,U}\). Each such row is a distinct unit selector; eliminate it and its column. In a ternary row, a color-\(2\) slot demands membership in \(S\), a color-\(1\) slot demands nonmembership, and a color-\(3\) slot contributes \(-1\) regardless of membership. Its coefficient is
\[
 (-1)^{|C|}\one_{\{B\subseteq S\subseteq B\cup C\}}.
\]
Normalize each row by \((-1)^{|C|}\), then clear the binary selector columns using the unit rows. The resulting matrix is the direct sum of an identity block and the claimed interval matrix \(L\). This integer unimodular elimination proves \eqref{eq:relative}.
\end{proof}

\begin{corollary}[Weight/profile component reduction]\label{cor:components}
Form a bipartite graph on the retained weights \(r\in\mathcal R\) and omitted ternary profiles \((a,b,c)\in\mathcal T\), with an edge precisely when \(b\leq r\leq b+c\). Then \(L\) separates integrally into independent blocks indexed by the connected components of this graph. Isolated weights contribute free kernel rank \(\binom nr\); isolated ternary profiles contribute free cokernel rank \(\binom nb\binom{n-b}{c}\).
\end{corollary}
\begin{proof}
The entry condition in Theorem~\ref{thm:interval} implies the graph condition. Reorder rows and columns according to their components; entries between components vanish. Row and column counts give the isolated contributions.
\end{proof}

This reduction does not assert a closed-form Smith description for arbitrary interacting components. We next exhibit separated components with exact Smith groups.

\section{Subset-incidence realization and arbitrary cyclic orders}\label{sec:wilson}

Let \(1\leq r\leq t\leq n\). Omit full profiles
\begin{equation}\label{eq:omits}
 \{(n-j,j,0):0\leq j\leq t,\ j\ne r\}
 \ \cup\ \{(n-t,0,t)\}.
\end{equation}
Retain all other full profiles and all lower faces. Put \(x_j=\binom nj\), \(x_{-1}=0\), and let \(W_{t,r}\) have \(t\)-subset rows, \(r\)-subset columns, entry \(\one_{\{S\subseteq T\}}\).

\begin{theorem}[Topological realization of subset-incidence factors]\label{thm:wilson}
For the omissions \eqref{eq:omits}, one has
\[
 \Ht_{n-2}(Y;\Z)\simeq\coker W_{t,r},\qquad
 \Ht_{n-1}(Y;\Z)\simeq
 \Z^{2^n-\sum_{0\leq j\leq t,\ j\ne r}x_j-\rk_\Q W_{t,r}} .
\]
All other reduced groups vanish. If \(r+t\leq n\), the exact groups are
\begin{align*}
 \Ht_{n-2}(Y;\Z)&\simeq
 \Z^{x_t-x_r}\ \oplus\
 \bigoplus_{j=0}^r
 \left(\Z/\bc{t-j}{r-j}\Z\right)^{x_j-x_{j-1}},\\
 \Ht_{n-1}(Y;\Z)&\simeq\Z^{\sum_{j=t+1}^n x_j}.
\end{align*}
If \(r+t>n\), set \(a=n-t\), \(b=n-r\). Then
\begin{align*}
 \Ht_{n-2}(Y;\Z)&\simeq
 \bigoplus_{j=0}^{a}
 \left(\Z/\bc{b-j}{a-j}\Z\right)^{x_j-x_{j-1}},\\
 \Ht_{n-1}(Y;\Z)&\simeq
 \Z^{\sum_{j=t+1}^n x_j+x_r-x_t}.
\end{align*}
Factors of order one contribute zero groups.
\end{theorem}
\begin{proof}
After the binary selectors in Theorem~\ref{thm:interval} are cleared, all remaining columns of sizes \(>t\) are zero in the ternary row block. The columns of size \(r\) give exactly \(W_{t,r}\), because \(B=\varnothing\) and \(|C|=t\). This proves the unconditional reduction and the rank of the top kernel.

For \(r+t\leq n\), Wilson's integral diagonal form \cite[Theorem 2]{Wilson}, applied with the transpose convention if necessary, gives cyclic factors \(\binom{t-j}{r-j}\) of multiplicity \(x_j-x_{j-1}\) and rank \(x_r\). These displayed factors are a diagonal-form decomposition of the group, not necessarily ordered Smith invariant factors. If \(r+t>n\), complement and transpose give the incidence matrix with smaller size \(a=n-t\), larger size \(b=n-r\), and \(a+b<n\). Apply the same theorem in that range; the rank is \(x_t\). The formulas follow.
\end{proof}

\begin{corollary}[Cyclic torsion at three colors]\label{cor:cyclic}
For every \(t\geq2,\ n\geq t+1\), take \(r=1\) in \eqref{eq:omits}. Then
\[
 \Ht_{n-2}(Y;\Z)\simeq \Z^{\binom nt-n}\oplus\Z/t\Z,\qquad
 \Ht_{n-1}(Y;\Z)\simeq\Z^{\sum_{j=t+1}^n\binom nj}.
\]
In particular every nontrivial cyclic order occurs with the minimum three colors.
\end{corollary}
\begin{proof}
The formula is a special case of Theorem~\ref{thm:wilson}. There is also a short direct proof of the torsion. The rows of \(W_{t,1}\) are all indicator vectors of \(t\)-subsets, of coordinate sum \(t\). For any distinct \(i,j\), choose \(t-1\) other slots, possible since \(n\geq t+1\), and subtract the two rows obtained by adding \(i\) and \(j\). This yields \(e_i-e_j\). Hence the row lattice is exactly
\[
 \{z\in\Z^n:\sum_i z_i\in t\Z\}.
\]
Its quotient is cyclic of order \(t\), and its rank is \(n\); transposition preserves the nonzero Smith factors. The rank and cokernel assertions follow. No Wilson theorem is needed for this special case. Minimum color count follows from Theorem~\ref{thm:two}, since a one-color quota is a simplex skeleton.
\end{proof}

When \(n=t+1\), the last construction has precisely \(\Z/t\) in degree \(t-1\) and \(\Z\) in degree \(t\). For a \emph{pure finite} cyclic realization, omit in addition all binary weights \(>t\), leaving only weight \(1\) retained. Then the interval matrix has no zero columns. It is the square matrix \(W_{t,1}\) (equivalently \(J-I\), by indexing its rows by the missing slot), so only \(\Z/t\) survives. This distinction between the two realizations will be useful below.

\section{Universal finite abelian torsion}\label{sec:universal}

\begin{theorem}[Three-Color Universal Torsion Realization]\label{thm:universal}
Let
\[
 G=\bigoplus_{j=1}^m\Z/t_j\Z,\qquad m\geq1,\quad t_j\geq2,
 \quad
 r_j=1+\sum_{i<j}t_i,\qquad n\geq1+\sum_{j=1}^m t_j .
\]
There is an explicit three-color quota downset on \(n\) slots such that
\begin{equation}\label{eq:universal}
 \Ht_{n-2}(Y;\Z)\simeq\Z^{\,f}\oplus G,\qquad
 \Ht_q(Y;\Z)=0\quad(q\ne n-2),
\end{equation}
where
\[
 f=\sum_{j=1}^m
 \left[\binom n{r_j-1}\binom{n-r_j+1}{t_j}
       -\binom n{r_j}\right].
\]
The torsion subgroup has explicit orbit-sum cycle generators of orders \(t_j\), and every permutation of the slots acts on it by its sign. Thus three is the least number of colors for each nontrivial finite abelian torsion group within this class.
\end{theorem}
\begin{proof}
Retain all faces of size \(<n\). Retain exactly the binary weights
\[
 \mathcal R=\{r_1,\ldots,r_m\}.
\]
In addition to the omitted binary words, omit precisely the ternary full profiles
\[
 (a_j,b_j,c_j)=(n-r_j+1-t_j,\ r_j-1,\ t_j),
 \qquad j=1,\ldots,m.
\]
All three counts are nonnegative, and \(a_j\geq1\) by the choice of \(n\). These profiles are distinct, since the \(b_j\) strictly increase; all have \(c_j>0\). This is a feasible downset, since only full profiles have been excluded, and it is invariant under all slot permutations.

The interval of row profile \(j\) is
\[
 [b_j,b_j+c_j]=[r_j-1,r_j-1+t_j].
\]
It includes exactly one retained weight \(r_j\). The preceding weight is at most \(r_j-2\) (all \(t_i\geq2\)); the following weight is \(r_j+t_j\), immediately above the upper endpoint. Thus the interval matrix in Theorem~\ref{thm:interval} is a direct sum of blocks \(A_j\), with columns all \(r_j\)-subsets and rows disjoint \(B,C\), \(|B|=r_j-1,\ |C|=t_j\). Its row vector is
\[
 \sum_{i\in C}e_{B\cup\{i\}},
\]
where the \(e_S\) are column-coordinate vectors. There are exactly
\[
 N_j=\binom n{r_j},\qquad
 M_j=\binom n{r_j-1}\binom{n-r_j+1}{t_j}
\]
columns and rows respectively.

We compute the row lattice of \(A_j\). Every row has coordinate sum \(t_j\). Fix \(B\) of size \(r_j-1\) and distinct \(i,i'\notin B\). The bound \(n\geq r_j+t_j\) allows a set \(D\) of \(t_j-1\) slots disjoint from \(B\cup\{i,i'\}\). Subtracting the rows with \(C=D\cup\{i\}\) and \(C=D\cup\{i'\}\) gives
\[
 e_{B\cup\{i\}}-e_{B\cup\{i'\}}.
\]
The graph on \(r_j\)-subsets joined by exchanging one element is connected: successively exchange elements in the symmetric difference to connect any pair. Accordingly these differences generate the entire sum-zero lattice. Together with one row of sum \(t_j\), they give exactly
\begin{equation}\label{eq:rowlattice}
 \operatorname{row}_{\Z}(A_j)=
 \{z\in\Z^{N_j}:\sum_S z_S\in t_j\Z\}.
\end{equation}
The row quotient is \(\Z/t_j\), and the matrix has full column rank. Therefore
\[
 \ker A_j=0,\qquad
 \coker A_j\simeq\Z^{M_j-N_j}\oplus\Z/t_j\Z.
\]
All the retained binary columns lie in these full-column-rank blocks. Combining with Theorem~\ref{thm:interval} proves \eqref{eq:universal}.

For the explicit torsion generator, let \(\tau_j\) denote the sum of all the omitted oriented full words of ternary profile \(j\), with coefficients \(+1\), as a relative top class. The sign normalization and elimination in the interval presentation sends it to \((-1)^{t_j}\one\) in its own row block and zero elsewhere. Since \(A_j\one=t_j\one\), its class in the cokernel has order dividing \(t_j\). If \(h\one=A_j z\) for an integral \(z\), the unique rational solution, by full column rank, is \(z=(h/t_j)\one\). Hence \(t_j\mid h\). The class has exactly order \(t_j\) and generates the sole cyclic torsion of its block. Before elimination the identity is
\[
 \Phi\left(\sum_{|S|=r_j}z_S\right)
 =(-1)^{t_j}t_j\,\tau_j,
\]
because the binary omitted weights do not match \(r_j\), and no other omitted ternary interval meets it.

The connecting homomorphism in the augmented pair sequence sends \(\tau_j\) to the boundary of this sum of omitted full words, a canonical cycle in \(Y\) of degree \(n-2\). Every slot permutation \(g\) acts on any full oriented word by permuting its labels and multiplying by \(\sgn(g)\); similarly \(g z_S=\sgn(g)z_{gS}\) since all tensor factors have odd degree. In particular \(g\tau_j=\sgn(g)\tau_j\), since its summands comprise a whole profile orbit. The connecting homomorphism is equivariant, so this is the action on the actual torsion generators. No equivariant splitting of the accompanying free group is asserted.

The lower bound of three colors follows from Theorem~\ref{thm:two}; all nontrivial groups are realized by the construction. The zero group requires no torsion construction, for example a one-color simplex.
\end{proof}

\begin{example}\label{ex:two2}
For \(G=(\Z/2)^2\), choose \(n=5\), \(r_1=1,r_2=3\). The two omitted ternary profiles are \((3,0,2)\) and \((1,2,2)\). The blocks have \((M,N)=(10,5),(30,10)\), respectively. Thus the entire reduced homology is
\[
 \Ht_3(Y;\Z)\simeq\Z^{25}\oplus(\Z/2)^2.
\]
For \(G=\Z/2\oplus\Z/3\), one may take \(n=6\), \(r_1=1,r_2=3\). The two relative orbit sums generate cyclic subgroups of orders two and three, with direct sum the whole torsion subgroup.
\end{example}

The free summand in Theorem~\ref{thm:universal} is intentional and explicitly counted. The theorem does not show that \(G\) itself, without additional free rank, always occurs as the entire single reduced group. The next section gives a structural constraint and exact criterion in the complete-lower-skeleton case.

Every nontrivial instance of the construction is nonrectangular: it retains every size-\((n-1)\) profile, so any quota box containing all its lower faces must allow at least \(n-1\) of each color. Such a box also contains the forbidden profile \((n-t_1,0,t_1)\), since \(2\leq t_1\leq n-1\). It retains a full profile with support at least two (for example \((0,1,n-1)\)), outside the sufficient box-fiber stable bound. The sharp color threshold is therefore a statement about arbitrary profile downsets, not about usual row-capacity matrices.

\section{Pure finite homology and boundary profiles}\label{sec:pure}

We continue with the complete-lower-skeleton setting of Theorem~\ref{thm:interval}. Say that \(Y\) has \emph{pure finite homology} if \(\Ht_{n-1}(Y)=0\) and \(\Ht_{n-2}(Y)\) is finite (possibly zero). By \eqref{eq:relative} this is equivalent to the interval matrix \(L\) being square and invertible over \(\Q\).

\begin{lemma}[Orbit obstruction]\label{lem:orbit}
If \(Y\) has pure finite homology, no omitted ternary profile \((a,b,c)\) with \(c>0\) can have all three counts positive. For every partition of two or fewer positive parts, the number of omitted ternary profile orbits of that sorted shape equals the number of retained binary weights of that shape.
\end{lemma}
\begin{proof}
After binary selector elimination, the interval matrix still intertwines the slot permutations: both row and column modules have the common sign twist, and the removed binary selectors identify invariant orbit sets. Cancelling the common sign, invertibility forces an isomorphism of rational permutation modules.

The permutation character of ordered set partitions of given sizes depends only on the multiset of positive part sizes \(\lambda\). These characters for distinct partitions of \(n\) are linearly independent. Indeed evaluate at a permutation with cycle partition \(\mu\). A fixed ordered set partition must assign every whole cycle to one block, so nonzero character forces \(\mu\) to refine \(\lambda\) by grouping cycle lengths. In particular \(\lambda\) has at most as many parts as \(\mu\), and equality forces \(\lambda=\mu\) as partitions. At \(\mu=\lambda\) the evaluation is strictly positive by assigning each cycle to one block of the matching size. Ordering by increasing number of parts gives a triangular character evaluation matrix with nonzero diagonal.

Hence isomorphism of the row and column modules forces equal multiplicities of each sorted positive profile. All retained binary columns have at most two positive parts; an interior ternary row orbit would contradict that requirement. The remaining equalities are exactly the stated orbit counts.
\end{proof}

Suppose now that all omitted ternary profiles lie on the boundary. Write their row types as
\[
 U_q=(n-q,0,q),\quad 1\leq q\leq n,
 \qquad
 L_q=(0,q,n-q),\quad 0\leq q<n.
\]
The all-color-\(3\) profile \(U_n=L_0\) is counted once (we use \(U_n\)). Index \(U_q\) rows by the color-\(3\) subset \(T\) of size \(q\), and \(L_q\) rows by the color-\(2\) subset \(T\). The interval entries are, respectively, \(\one_{\{S\subseteq T\}}\) and \(\one_{\{T\subseteq S\}}\). Let \(\mathcal R\) still denote the retained binary weight set.

For each \(0\leq j\leq\lfloor n/2\rfloor\) put \(d_j=\binom nj-\binom n{j-1}\). Define the small integer matrix \(B_j\) with rows from selected \(U_q,L_q\) for which \(j\leq q\leq n-j\), and columns \(r\in\mathcal R\) with \(j\leq r\leq n-j\). Its entries are
\begin{align}
 B_j(U_q,r)&=
 \begin{cases}
  \binom{q-j}{r-j},& r\leq q,\\0,&r>q ,
 \end{cases}\label{eq:upper}\\
 B_j(L_q,r)&=
 \begin{cases}
  \binom{n-q-j}{r-q},& r\geq q,\\0,&r<q .
 \end{cases}\label{eq:lower}
\end{align}
An empty matrix has rank zero and square empty determinant one.

\begin{theorem}[Pure finite criterion]\label{thm:pure}
A complete-lower-skeleton three-color quota complex has pure finite homology if and only if:
\begin{enumerate}
\item no omitted ternary profile has all three counts positive;
\item for each sorted two-part shape \((n-j,j)\), including its one-part endpoint, the orbit counts from Lemma~\ref{lem:orbit} match;
\item every small square \(B_j\) is nonsingular over \(\Q\).
\end{enumerate}
In this case its sole possibly nonzero reduced group \(G\) has
\begin{equation}\label{eq:order}
 |G|=\prod_{j=0}^{\lfloor n/2\rfloor}
 |\det B_j|^{d_j}.
\end{equation}
It admits an integral filtration with successive quotients \((\coker B_j)^{d_j}\). In particular, if all but one grade have unit determinant, the remaining grade gives the entire integral group, not merely its order.
\end{theorem}
\begin{proof}
The necessity of the first two conditions is Lemma~\ref{lem:orbit}; their satisfaction makes all the \(B_j\) square. We prove an integral triangular form for the coupled matrix, using ordinary Boolean subset lattices and the classical Bier basis.

Write \(V_r=\Z^{\binom nr}\) with subset basis. For a standard subset \(J=\{a_1<\cdots<a_j\}\), meaning \(a_i\geq 2i\), put
\[
 v_J^{(r)}=\sum_{\substack{S\supseteq J\\ |S|=r}}S.
\]
Bier's theorem \cite{Bier} gives a unimodular basis consisting of these vectors for \(j\leq \min(r,n-r)\). In the low half this is the usual Bier matrix; see also \cite[Theorem 1.3]{Ducey}. The high-half extension follows by complement: the complement map \(C_r:V_r\to V_{n-r}\) sends
\[
 v_J^{(r)}\longmapsto \sum_{I\subseteq J}(-1)^{|I|}v_I^{(n-r)}.
\]
Every subset of standard \(J\) is standard, and when \(r\) is in the high half all these subsets have size at most \(n-r\). Thus this transformation is triangular with diagonal \((-1)^{|J|}\) in the low-half basis, proving unimodularity in the high half.

Filter each basis by the size of its standard labels. Complement preserves the filtration and its action on the associated grade \(j\) is scalar \((-1)^j\), preserving the labels. For \(r\leq q\), the upper inclusion map \(V_r\to V_q\) sends \(v_J^{(r)}\) to
\[
 \binom{q-j}{r-j}v_J^{(q)}.
\]
This follows by choosing the remaining \(r-j\) elements of a subset of a given \(q\)-set. When \(j\leq \min(q,n-q)\), the target vector is literally a basis vector. Otherwise \(j>n-q\), since \(j\leq r\leq q\). Express this vector in the complementary degree using the subset expansion just displayed and discard the zero terms of degree \(>n-q\). Complement back. The result is a combination of standard basis labels of sizes at most \(n-q<j\). Thus the whole map preserves the filtration, with the stated scalar on each shared associated grade, and zero when that grade is absent in the target. For \(r>q\) the upper matrix is zero. A lower incidence map is the upper incidence from \(n-r\) to \(n-q\) conjugated by the source and target complements. The complement signs cancel on each shared grade, giving \(\binom{n-q-j}{r-q}\) as in \eqref{eq:lower}.

Now use these same integral bases in every source and target orbit and reorder by grade, then by standard label. The entire coupled interval matrix has a block upper triangular form whose diagonal grade-\(j\) block is, up to permutations, \(B_j\) repeated \(d_j\) times. This is a single unimodular change of the complete many-level matrix; independent diagonalizations of its individual inclusion blocks would not suffice. The standard-label count is \(d_j\), as in the classical Bier basis. The triangular construction is closely related to the subset-intersection block form of \cite[Theorem 1.7]{Ducey}.

In the matched case the diagonal blocks are square. Hence the matrix is nonsingular if and only if all \(B_j\) are nonsingular, and its determinant magnitude is \eqref{eq:order}. This gives sufficiency and the exact criterion. To obtain the group filtration, use the initial grade filtrations in the source and target. Each diagonal quotient map is injective in the nonsingular case. The snake lemma yields at each step a short exact sequence from the previous grade's cokernel into the new cokernel, with quotient \((\coker B_j)^{d_j}\). The filtration follows. If just one grade is nonunimodular, all other quotient groups vanish, proving the last assertion; otherwise the extensions need not split.
\end{proof}

Theorem~\ref{thm:pure} determines the order and existence of pure finite homology for every full-skeleton exclusion pattern, not the entire integral group in all mixed cases. We can obtain additional exact information even without orbit matching if all omitted ternary profiles are on the boundary.

\begin{theorem}[Rational ranks and large-prime groups]\label{thm:local}
For an arbitrary boundary-only interval matrix \(L\), without matching or nonsingularity assumptions,
\[
 \rk_\Q L=\sum_j d_j\,\rk_\Q B_j.
\]
For every prime \(p>n\), its cokernel over \(\Z_{(p)}\) is a direct sum of the cokernels of \(B_j\) over \(\Z_{(p)}\), each repeated \(d_j\) times. Thus in the pure finite case the \(p\)-primary torsion group is the direct sum of the corresponding small primary groups. In rectangular cases the same local decomposition includes free parts.
\end{theorem}
\begin{proof}
Let \(K=\Q\) or \(K=\Z_{(p)}\) for \(p>n\), and work in the subset lattices \(V_r(K)\). The unsigned Boolean insertion \(U\) and deletion \(D\) satisfy
\[
 DU-UD=(n-2r)I\qquad\text{on level }r.
\]
This follows by counting matched single-element terms; the distinct swaps cancel. Put \(H_j=\ker(D:V_j\to V_{j-1})\) for \(j\leq\lfloor n/2\rfloor\), with \(H_0=V_0\). For \(h\in H_j\), define the lift to level \(r\geq j\) by
\[
 h_r(S)=\sum_{\substack{J\subseteq S\\ |J|=j}}h(J);
\]
equivalently \(h_r=U^{r-j}h/(r-j)!\). All factorials up to \(n\) are units over \(K\). The commutator gives
\[
 Uh_r=(r-j+1)h_{r+1},\qquad
 Dh_r=(n-r-j+1)h_{r-1}\quad(r>j),
 \qquad Dh_j=0.
\]

For \(r\leq n/2\), induct on \(r\). On the previous level \(V_{r-1}\), by the induction split, \(DU\) acts on the lifted \(H_j\)-component by \((r-j)(n-r-j+1)\), a product of positive integers at most \(n\), hence a unit over \(K\). Thus \(DU\) is invertible there, \(U\) is a split injection and \(D\) a split surjection. Explicitly every \(v\in V_r\) decomposes as \(U(DU)^{-1}Dv\) plus an element of \(\ker D\). The first summand is the sum of the lifted \(H_j\) with \(j<r\); the new \(H_r\) is free since it is a direct summand over a field or PID. Its rank is \(d_r\). This proves the decomposition through the middle level.

For higher levels use complement. Since \(h\in\ker D\), summing its coefficients over supersets of any \(I\) of size \(<j\) gives zero (iterate deletion and divide by a unit factorial). Inclusion-exclusion then gives
\[
 h_{n-r}(S^c)=(-1)^j h_r(S).
\]
Thus complementary lifts give the direct sum for all levels, with \(j\leq\min(r,n-r)\). The same identity makes the lift zero above \(n-j\), since the complementary level is below \(j\). Upper insertion between selected levels acts on shared grade \(j\) by \eqref{eq:upper}, by counting intermediate subsets; lower incidence acts by \eqref{eq:lower}, by complement. A nonexistent grade has zero output, not an off-diagonal contribution. Therefore in these harmonic bases the coupled matrix becomes a literal direct sum of \(B_j\) with \(d_j\) copies, over both coefficient rings. This proves the rank formula and the local Smith decomposition.
\end{proof}

\begin{example}
Pure finite noncyclic groups are possible: let \(n=5\), retain only binary weight \(2\), and omit \(U_3\) (in addition to all the other binary weights). This is the square Wilson inclusion matrix \(W_{3,2}\), with cyclic-factor decomposition
\(\Z/3\oplus(\Z/2)^4\) by Theorem~\ref{thm:wilson}; there is no free or top summand.
\end{example}

\begin{example}
For \(n=4\), take retained weights \(1,2\), omitted boundary rows \(L_1,U_2\). The orbit counts match, and
\[
 B_0=\begin{pmatrix}1&3\\2&1\end{pmatrix},
 \qquad
 B_1=\begin{pmatrix}1&2\\1&1\end{pmatrix},
 \qquad B_2=(1).
\]
The determinants are \(-5,-1,1\), respectively. Thus the group is precisely \(\Z/5\) by the integral filtration. For \(n=5\), weights \(1,2,3\) and rows \(L_1,U_2,U_3\) give
\[
 B_0=\begin{pmatrix}1&4&6\\2&1&0\\3&3&1\end{pmatrix},
\]
whose determinant is \(11\), with the higher-grade blocks unimodular. Hence the group is \(\Z/11\). These examples illustrate primary factors larger than the board size without claiming arbitrary pure group realization.
\end{example}

\begin{remark}
The direct full-skeleton criterion of this section concerns selected maximal profile exclusions. For arbitrary lower omissions its exact pure-finite reduction is proved in Theorem~\ref{thm:unrestrictedpure}. Likewise, the integral graded filtration alone does not give a canonical direct sum of small cokernels at primes \(p\leq n\); extensions between grades may be nontrivial. Theorem~\ref{thm:rankgap} gives global restrictions and the rank-four catalog, rather than a complete catalog of pure finite groups. In the orbit-matched square case the small matrices have size at most \(n+1\); unrestricted boundary-only rectangular blocks have at most \(2n-1\) rows and \(n+1\) columns. The entries have polynomial bit length in \(n\). Thus the compressed determinant-factor and rational-rank calculations are polynomial in the numerical board size; explicitly printing the possibly exponentially long group order or all invariant factors has additional output cost. The filtration calculation alone does not solve the small-prime extension problem. The full three-color Smith computation is achieved separately in Theorem~\ref{thm:allthree}.
\end{remark}

\input{projection-pure.tex}
\input{pure-groups.tex}
\input{smith-precision.tex}
\input{binary-coefficients.tex}
\input{bundle-algorithm.tex}

\input{fixed-board.tex}

\input{h2-new.tex}

\input{h1-new.tex}

\section{Prior results, scope, and verification}\label{sec:literature}

\subsection{Stable homology and exterior overlap}

The boxed-quota topology and the prior poset-fiber argument deserve explicit acknowledgement. The case \(P=\{0\}\) has only the empty face and is immediate; set it aside here. For any other feasible nonempty downset \(P\), the profile map from the nonempty face poset of \(X_n(P)\) to \(Q=P\setminus\{0\}\) is surjective. At profile \(b\), the lower fiber is the face poset of the rectangular quota complex \(X_n([0,b])\). If
\begin{equation}\label{eq:BWWbound}
 n\geq\max_{b\in Q}(|b|+|\supp b|-1),
\end{equation}
then, by \cite[Theorems 3.2 and 4.4]{JVZ}, each nonempty lower fiber has the homotopy type of a wedge of \((|b|-1)\)-spheres (or is contractible) and is \((|b|-2)\)-connected. Its strict lower fiber has dimension at most \(|b|-2\), with the empty case at \(|b|=1\). Hence the hypotheses of the poset fiber theorems \cite[Theorems 1.1 and 2.5]{BWW} apply. The conclusion is a homotopy wedge description with a copy of the order complex of \(Q\), attaching at each profile \(b\) the join of its lower fiber with the upper interval order complex.

The upper interval \(Q_{>b}\) is homotopy equivalent to \(K_b(P)\): the maps \(a\mapsto\supp(a-b)\) and \(J\mapsto b+\one_J\), on nonempty faces, are monotone, one composite the identity and the other pointwise below the identity. Similarly \(Q\) itself is homotopy equivalent to \(K_0(P)\). The empty upper interval has the augmented empty-face convention. Each lower-fiber wedge multiplicity is its signed Euler count \(\sum_{u\leq b}(-1)^{|u|}x_{b-u}\). Thus the abstract stable homology formulas from Corollary~\ref{cor:link}, when the residual vanishes or is confined to the top degree, already follow from established results, even with the support-dependent bound \eqref{eq:BWWbound}. This is stronger homotopy information; we do not claim independent priority for these stable groups.

The exterior-module machinery in Theorem~\ref{thm:free} also has substantial overlap with Joha's characteristic-independent socle series \cite[Theorem 5.6]{Joha}. In his signed dual model, the transpose of contraction fills the blank, with sign counted by earlier blanks. Conjugating by the diagonal sign \(\prod_{v\text{ occupied}}(-1)^{v-1}\) converts this to the occupied-slot sign used here. The resulting field-independent top-product ranks, and therefore unit integral Smith factors, already follow from his theorem. The characteristic-zero free-range result \cite[Proposition 7.1 and Corollary 7.2]{Joha} also overlaps the field decomposition. We include the elementary arbitrary-ring one-blank argument and primitive integral multigraded retractions to obtain the specific simultaneous chain split, not to assert previously unknown rank or stable homology formulas.

\subsection{Nonrectangular torsion and matrix theory}

Ordinary chessboard torsion has an extensive literature, including \cite{SW}; bounded-row classification and recent integral torsion constructions are treated in \cite{LY}. In particular the latter already gives torsion-free homology for multiple chessboard complexes with at most three rows, and uses relative homology bases and capacity redistribution for torsion in larger rectangular families. Our profile downsets are broader, and Section~\ref{sec:universal} retains one slot per vertex while excluding entire nonrectangular maximal profile orbits. It is not a new assertion of generic torsion existence in arbitrary subcomplexes or of abstract realization of abelian groups by Moore spaces. Its restrictive subject is the slot-symmetric downset class, the sharp two-versus-three-color threshold, and the exact integral torsion and action within that class.

The primitive cycle projection in Theorem~\ref{thm:interval} gives a topological realization of classical inclusion matrices. The diagonal factors in Theorem~\ref{thm:wilson} are Wilson's result, not a new diagonal form. The integral block triangularization in Theorem~\ref{thm:pure} invokes classical Bier bases and is close to the subset-intersection formalism of Ducey et al.\ \cite[Theorems 1.3 and 1.7]{Ducey}. Their fixed-level intersection Smith results, including the Johnson scheme and its Bose--Mesner algebra, are not being re-established here. In the present application, the orbit obstruction and the coupled boundary-profile interpretation lead to the pure-finite criterion and local calculations. We do not make a historical absence claim about these conclusions. Relevant broader settings include deleted joins, Alexander tuples and generalized chessboard complexes \cite{JPVZ}.

\subsection{Exact controls and reproducibility}

This fourth version preserves the public third version (Zenodo DOI \href{https://doi.org/10.5281/zenodo.25905006}{10.5281/zenodo.25905006}), the published second version (Zenodo DOI \href{https://doi.org/10.5281/zenodo.25877570}{10.5281/zenodo.25877570}, Hexagon \href{https://hexagonmath.org/2701.00580v2}{2701.00580v2}), and the published first version (Zenodo DOI \href{https://doi.org/10.5281/zenodo.25867293}{10.5281/zenodo.25867293}, Hexagon \href{https://hexagonmath.org/2701.00580v1}{2701.00580v1}). Those public versions remain unchanged. The earlier finite classifications and the new constructive results distinguish their explicit finite arithmetic verifications from the uniform mathematical arguments. The following first-version finite checks were carried out using literal slot-oriented boundaries, integer Smith normal form, and independent constructions of the presented matrices:
\begin{itemize}
 \item Exterior split: 1,848 full-product rank checks over four fields, 1,008 one-blank socle checks, and 462 exact full-product Smith forms.
 \item Two-color path: 19,680 exact projection intertwining identities, 160 section identities, 164 multigrade checks, and 125 arbitrary downsets with 447 literal integral boundary Smith comparisons and 125 path Smith calculations.
 \item Inclusion realization: 55 full tensor-projection and 55 classical incidence Smith forms, 22 literal top boundary Smith forms, and 15 cyclic-order checks.
 \item Universal torsion: 23 block Smith forms, 12 full tensor-projection Smith forms, four literal top boundary Smith forms, 19 explicit generator identities, and 13 slot-transposition-equivariance checks.
 \item Pure finite classification: 59 rational-rank and 59 integral Bier-block checks, 45 pure determinant comparisons, 34 all-prime grade-zero comparisons, and 590 large-prime Smith comparisons (including two nontrivial large-prime examples).
\end{itemize}
Version 2 added the following recorded exact controls.
\begin{itemize}
 \item Unrestricted pure reduction: 74 exact corrected-skeleton group comparisons, 652 literal boundary Smith calculations; 84 enlarged-box equivalences and 62 horizontal projection homology comparisons.
 \item Pure groups: 28,275 graded determinant monotonicity checks, 3,076 augmented unit determinants, 196 independent path dynamic programs, and 963 matched patterns through $n=6$ (627 nonsingular), including the exact rank-four catalog.
 \item Integral precision: 91 row-contingency and Young-presentation checks, 140 large-prime Smith comparisons, and 96 signed blank-label Smith comparisons.
 \item Binary modules: 1,232 literal primary comparisons (472 nontrivial), 4,238 component matrices, 80 idempotent lifts, and 120 compressed-factor alignment tests.
 \item Binary-side map: 98 literal primary checks, including 31 nontrivial; 20 independently constructed full-skeleton quota boundaries.
 \item Strict bundle reconstruction: 75 arbitrary quota downsets, 240 local Smith comparisons (including three nontrivial primary torsion cases), over finite nonreduced local rings. Independent boundary-orientation hostile replay: 216 local maps (three nontrivial primary maps).
\end{itemize}
All recorded controls passed. The accompanying archive \path{chessboard-v4-reproducibility.zip} retains the exact first-version Python~3/SymPy checkers, together with the revision checkers, dependency scripts and historical execution records enumerated in its README and checksum manifest. They include empty quotas, ghost colors, nonmonotone profile cases, rectangular versus nonrectangular examples, stable and complementary Wilson ranges, repeated and mixed cyclic factors, and singular or unmatched boundary matrices.

Version 3 added the fixed-board constructions and localization results. The archived exact controls include four-slot signed projection/Smith comparisons, independently materialized oriented-boundary calculations, and complete finite-action enumerations for the four specified fixed low-exponent groups. Their finite tests do not replace the uniform algebraic proofs, except for the explicitly finite exhaustive action exclusions. The V3 results are frozen at research checkpoint \texttt{782385bf9c3e}. Version 4 adds the complete pure-\(H_1\) order criterion and the general pure-\(H_2\) realization decision theorem. The new exact source and execution records are separately indexed in the reproduction archive: the full ordinary orbit matrices and their literal profile circuits, the bounded integral and local Smith tests, and the neutral-block identities and complete selected-degree first-homology replays. The \(H_2\) decision algorithm has an effective finite-rank Presburger precomputation; the expanded board construction has no polynomial-bit complexity claim. The \(H_1\) arithmetic criterion does not classify mixed homology, and the \(H_2\) group-existence reduction does not identify individual complexes. The archive retains the V3 reproduction archive without asserting a fresh run of every historical check.

\subsection*{Disclosure and limitations}
This work was developed with substantial AI assistance in mathematical exploration, proof development, exact computational verification, manuscript preparation, and adversarial checking. Independently assigned internal AI-assisted audits checked the new pure-\(H_1\) construction and obstruction proof, the \(H_2\) orbit realization and arbitrary-omission lift, the canonical bound and local arithmetic repair, and the semilinear valuation argument. These are not independent human peer review or Lean/formal kernel certification. No priority claim is made. The explicit nested-block filtration need not split at small primes, although the full three-color algorithm computes the actual Smith group. The arbitrary higher-color small-prime homology complexity bound, general realization of prescribed mixed homology, and pure realization on unrestricted slot counts are outside the proved scope. The four-slot \(H_2\) result gives an exact decision criterion, not a short closed list of all invariant factors or a polynomial bound on an expanded realizing board. The integral exterior split need not be slot-equivariant.

\end{document}

%% file: projection-pure.tex
\section{Endpoint boxes and relative projection resolutions}\label{sec:projection}

Write $X$ for the full join on $k$ colors (all feasible profiles), $Y=X_n(P)$, and assume $P\ne\varnothing$, $n\ge1$, $k\ge2$. For $l\le u$ componentwise with $|u|\le n$, define
\[
 K(l,u)=\{J\subseteq[k]:l+\sum_{i\in J}(u_i-l_i)e_i\in P\}.
\]
We use augmented homology, including the void-complex convention. When all widths equal one, this is $K_l(P)$.
\begin{theorem}[Endpoint-box and projection resolution]\label{thm:projection}
Over any coefficient ring $A$, the vanishing of the augmented homology of every unit link $K_b(P)$, $|b|\le n-k$, is equivalent to that of every $K(l,u)$. Under this hypothesis the entire reduced homology of $Y$ is the homology of the following horizontal complex of free $A$-modules:
\begin{equation}\label{eq:projection}
 B\longrightarrow\bigoplus_{|I|=k-1} B_I
 \longrightarrow\bigoplus_{|I|=k-2}B_I\longrightarrow\cdots
 \longrightarrow\bigoplus_{|I|=1}B_I.
\end{equation}
The first term lies in degree $n-1$, and $B_I$ in degree $n-k+|I|-1$. Here $B=(A^{k-1})^{\otimes n}$. For each proper nonempty $I$, choose a baseline color $c_I\notin I$. Then $B_I$ is the free lattice on full words in the other $k-1$ letters whose profile restricted to $I$ is forbidden. Matrices are tensor changes of difference basis, restriction to forbidden target words, and alternating deletion of one index. All maps commute with the slot action, with its uniform orientation sign on top words.
\end{theorem}
\begin{proof}
A zero-width direction makes $K(l,u)$ a cone or void. For a positive-width direction $i$, its augmented complex, indexed by size, is the mapping cone of the inclusion of the endpoint complex on the other directions at $u_i$ into that at $l_i$. Move $i$ to first position to obtain the usual cone signs. If successive unit-width cones are acyclic, the successive inclusions are quasi-isomorphisms, as is their composite. Induct on the number of enlarged widths. Every intermediate box is feasible, since its upper corner is bounded by $u$. This proves the equivalence, including $n<k$ when every feasible box has zero width.

For $I\subseteq[k]$ let $Y_I$ impose only the quota on the coordinates in $I$, leaving the other colors free. Thus a face of profile $a$ belongs to $Y_I$ iff $a_I\in P$, where $a_I$ has zeros outside $I$. Let $C_I=\Ct_*(X,Y_I;A)$. For $J\subset I$ the quotient projection $C_I\to C_J$ is a chain map. Alternating index deletions give an exact sequence of complexes
\[
 0\longrightarrow C_{[k]}\longrightarrow
 \bigoplus_{|I|=k-1}C_I\longrightarrow\cdots\longrightarrow
 \bigoplus_{|I|=1}C_I\longrightarrow0.
\]
Indeed, face by face its horizontal row is the relative augmented simplex on the color set modulo $K(0,a)$. It is exact by the first assertion and the simplex-pair exact sequence. The empty subset term vanishes because $0\in P$.

For proper $I$, choose $c=c_I\notin I$ and use the local vertex basis $e_h-e_c$ ($h\ne c$) and $e_c$, with the blank. This triangular integral change respects $Y_I$: expansion only decreases the constrained counts. Freeze the slots bearing the differences and their labels. Their boundary is zero. Each such summand has differential the augmented simplex on the remaining slots, up to the shuffle sign from moving frozen degree-one factors first. The relative quotient retains precisely frozen tuples whose $I$-counts are forbidden. They are contractible if a slot remains; otherwise they give a single top cycle. Thus $H_j(C_I)=0$ for $j\ne n-1$, and its top cycles form exactly $B_I$. The same calculation with no quota gives $B=\Ht_{n-1}(X)$.

Totalize the proper-subset resolution, with facets at horizontal position zero and total degree vertical degree minus horizontal position. Row exactness gives a quasi-isomorphism from $C_{[k]}$ into this total complex. The canonical inclusions of the top cycle modules $B_I$ commute with every projection (no top boundaries exist); their total inclusion is a quasi-isomorphism by the vertical homology filtration, which has only one nonzero row. The original quotient map $\Ct_*(X)\to C_{[k]}$, on top cycles, becomes the alternating projection from $B$ to the facet terms. The shifted cone of this quotient computes $\Ct_*(Y)$, giving exactly \eqref{eq:projection}. No extension ambiguity is involved.

Explicitly a source difference $e_h-e_{c_I}$ is expressed in the new baseline $c_J$ as $(e_h-e_{c_J})-(e_{c_I}-e_{c_J})$, taking a term with identical subscripts as zero. Expand this in all slots, retain words forbidden on $J$, and multiply by the sign of the deleted index in the ordered set $I$. This is precisely the induced top-cycle map.
\end{proof}
\begin{corollary}\label{cor:purelinks}
If $Y$ is rationally acyclic, exactly one axis cap is full, and the unit links are rationally acyclic. For $k\le5$ they are integrally acyclic. For arbitrary $k$, if reduced integral homology is finite and concentrated in degree $n-2$, all unit links are integrally acyclic. In these integral cases \eqref{eq:projection} computes the complete groups. Under integral unit-link acyclicity, if there is a full axis, the lowest homology $\Ht_{n-k}(Y)$ vanishes. In particular for rationally acyclic four-color downsets, torsion can occur only in degrees $n-3,n-2$.
\end{corollary}
\begin{proof}
In the free-interior decomposition of Theorem~\ref{thm:free} every feasible $b\in P$, $|b|\le n-k$, has positive free multiplicity: the full product of $k$ insertions on any word of that grade has a coefficient $\pm1$ for each distinct injection into blank slots, hence is nonzero, and its rank counts exactly those generators. Therefore rational acyclicity forces rational acyclicity of each such direct summand. A complex on at most $k$ vertices can have torsion in reduced $H_i$ only for $1\le i\le k-5$: combinatorial Alexander duality gives $\widetilde H_i\simeq\widetilde H^{k-i-3}$ of the dual, and the universal coefficient theorem requires cohomological degree at least two for torsion. In the shifted link summand such torsion gives cohomological torsion in degree $i+1+|b|\le n-4$, incompatible with pure finite homology in degree $n-2$. This gives the integral assertions.

For the axis condition use the alternating trace of an $n$-cycle on the augmented chain complex. The only fixed basis faces are empty and retained monochromatic full words. Each contributes respectively $-1$ or $+1$ to the alternating trace, the latter by cancellation of the orientation sign with its degree sign. Rational acyclicity forces the sum zero.

Under the integral local acyclicity hypothesis of Theorem~\ref{thm:projection}, if $c$ is the full axis, $B_{\{c\}}=0$. Each pair $\{i,c\}$, when proper, maps onto $B_{\{i\}}$ by a coordinate projection in a common outside baseline. Its other singleton projection is zero. Summing these maps surjects onto the last term of \eqref{eq:projection}. For $k=2$ use the full axis as ambient baseline; the ambient map onto the other singleton is itself the coordinate projection. This proves the lowest vanishing.
\end{proof}

\section{Unrestricted pure finite homology with three colors}\label{sec:unrestrictedpure}
Here and below pure finite means all reduced integral homology vanishes except for a finite group in degree $n-2$ (zero allowed). This section removes the lower-skeleton assumption of the interval presentation in Theorem~\ref{thm:pure}; it does not assert that every finite group occurs purely.

\begin{theorem}[Unrestricted pure-profile reduction]\label{thm:unrestrictedpure}
Let $k=3$, $n\ge2$, and $P\ne\varnothing$ (the void complex has zero reduced groups and is handled separately). Write $f(a,b,c)$ for the indicator of $P$. Rational acyclicity implies that exactly one axis cap is full and
\begin{align}\label{eq:pairidentity}
 f(a,b,c)={}&f(a,b,0)+f(a,0,c)+f(0,b,c)\\
 &-f(a,0,0)-f(0,b,0)-f(0,0,c)+1.\notag
\end{align}
Conversely whenever \eqref{eq:pairidentity} holds and the third axis cap is full, put $d_i=\max\{t:t e_i\in P\}$ and
\[
\begin{split}
 R&=\{r:(n-r,r,0)\in P\},\\
 U&=\{q:(n-q,0,q)\notin P,\ n-q\le d_1\},\\
 L&=\{q:(0,q,n-q)\notin P,\ q\le d_2\}.
\end{split}
\]
Let $A$ be the subset-interval map with columns all subsets of sizes $R$, upper rows of sizes $q\in U$ with entries $1_{S\subseteq T}$, lower rows of sizes $q\in L$ with entries $1_{T\subseteq S}$. Then
\[
 \Ht_{n-1}(Y)=\ker A,\qquad \Ht_{n-2}(Y)=\coker A,
\]
and all other reduced groups vanish. These identifications respect the slot action up to the uniform sign twist. In particular the pure finite realizability problem for arbitrary profiles is equivalent to the full-lower-skeleton, boundary-only problem on the same board. Formula \eqref{eq:pairidentity}, the unique full axis, and the orbit-count and nonsingularity tests of Theorem~\ref{thm:pure} are necessary and sufficient for a specified downset to have pure finite homology.
\end{theorem}
\begin{proof}
For at most three vertices a nonvoid augmented complex is acyclic iff its reduced Euler characteristic vanishes: the possibilities are a point, an edge, a two-edge path, or a filled triangle, with ghost vertices allowed. Direct inspection excludes all others. Consequently each unit link is acyclic iff $\sum_{J\subseteq[3]}(-1)^{|J|}f(b+\one_J)=0$, also true for omitted $b$. Summing these mixed differences over all unit boxes between zero and $(a,b,c)$ telescopes to \eqref{eq:pairidentity}, and the converse follows by taking differences. The full axis necessity is Corollary~\ref{cor:purelinks}. The cases with a zero coordinate, including $n<3$, satisfy the identity automatically there.

Apply Theorem~\ref{thm:projection} in three colors. The terms after the ambient rank-$2^n$ lattice are $B_{12}\oplus B_{13}\oplus B_{23}$, then $B_1\oplus B_2\oplus B_3$, with $B_3=0$. Map $B_{13}$ onto $B_1$ in the common baseline color 2, and $B_{23}$ onto $B_2$ in baseline color 1. The coordinate projection is onto and has no other singleton image. Explicitly the pivot coordinates of $B_{13}$ have color-1 count $>d_1$, and those of $B_{23}$ have color-2 count $>d_2$. They are already forbidden. Dropping both pivot sets identifies the kernel of the last map integrally with the remaining coordinates: the omitted pivot coordinates are recovered from their equations with unit coefficients. Thus the group presentation reduces to the ambient map to these remaining coordinates.

Use ambient difference basis $x=1-3,y=2-3$, with $y$-subset $S$. Pair 12 in baseline 3 gives unit selector rows for sizes outside $R$. Pair 13 in baseline 2 uses $x'=1-2,y'=3-2$: $x=x'-y'$, $y=-y'$. A color-3 subset $T$ receives coefficient $(-1)^{|T|}1_{S\subseteq T}$, and the remaining levels are precisely $U$. Pair 23 in baseline 1 uses $x''=2-1,y''=3-1$: $x=-y''$, $y=x''-y''$. A color-2 subset $T$ receives coefficient $(-1)^{n-|T|}1_{T\subseteq S}$, with remaining levels $L$. Normalize these row signs and eliminate selector rows with their columns. This is exactly $A$, integrally. All removed sets are full slot orbits, and the signs are constant per orbit, so the identifications are equivariant after the common orientation twist.

Now form a downset retaining every lower face and excluding full profiles precisely of the forms $(n-r,r,0)$ for $r\notin R$, $(n-q,0,q)$ for $q\in U$, $(0,q,n-q)$ for $q\in L$. These lists are disjoint by the cap tests and full third axis. Its interval presentation is the identical matrix $A$. Thus its groups agree with the original. The finite-only criterion follows by applying Theorem~\ref{thm:pure} to this corrected presentation; when rationally acyclic the top kernel is zero since it is free.
\end{proof}

\begin{example}
At $n=3$ take maximal profiles $(0,2,1),(1,2,0),(0,0,3),(1,0,2),(1,1,1)$. The lower face profile $(2,0,0)$ is omitted, but \eqref{eq:pairidentity} holds. Here $R=\{2\}$, $U=\varnothing$, $L=\{1\}$. The corrected matrix is the $3\times3$ point--pair incidence matrix, with Smith factors $1,1,2$. Hence precisely $\Ht_1(Y)=\Z/2$.
\end{example}

%% file: pure-groups.tex
\section{Restrictions on pure finite groups}\label{sec:puregroups}
In contrast with unrestricted torsion-subgroup realization, pure realization is not universal. We establish the generator-rank gap, including an exact finite catalog at rank four. Work with the corrected boundary presentation of Theorem~\ref{thm:unrestrictedpure}; the unique full axis is color 3, so all retained levels and selected row types are in $\{1,\ldots,n-1\}$. In a nonsingular matched presentation put $d_j=\binom nj-\binom n{j-1}$, with $\binom n{-1}=0$, and $B_j$ as in Theorem~\ref{thm:pure}. We use absolute determinants (empty determinant one).

\subsection{Planar paths and monotonicity}
On the triangle $x,y\ge0$, $x+y\le N$, with east and north edges, row $U_q$ has source $(0,N-q)$ and row $L_q$ has source $(q,0)$. Sink $r$ is $(r,N-r)$. Counts are the upper and lower binomial entries. Order uppers by increasing $q$, then lowers by increasing $q$, and sinks by increasing $r$. By the Lindstr\"om--Gessel--Viennot determinant lemma the absolute determinant counts vertex-disjoint families pairing these orders: intersecting tuples cancel by switching tails at the first intersection, and inverted pairs of boundary endpoints intersect by planarity. Shared corners in a disjoint family must belong to the same path. Grade $j$ is the triangle of size $N=n-2j$ with levels shifted by $j$.

A path starting at $(x_i^0,y_i^0)$ at time $s_i=x_i^0+y_i^0$ has, at time $t$, bounds
\[
 \ell_i(t)=\max(x_i^0,r_i+t-N),\qquad
 u_i(t)=\min(r_i,x_i^0+t-s_i).
\]
The active indices at time $t$ form an interval $[l(t),h(t)]$ if nonempty, since uppers arrive successively from the right and lowers from the left. The extremal feasible envelopes are
\begin{equation}\label{eq:env}
 L_i=\max_{a=l,\ldots,i}(\ell_a+i-a),\qquad
 H_i=\min_{a=i,\ldots,h}(u_a+i-a).
\end{equation}
If $L_i\le H_i$ at every active coordinate then both envelopes are actual families. Indeed their consecutive coordinates are strictly increasing and remain within individual bounds, fixing endpoints. Existing individual bounds increase by zero or one in time. A new upper at the left endpoint has $\ell_a=0$, so its new lower term is at most the former $L_i+1$; new right arrivals do not affect it. A new lower at the right endpoint has $u_a=t$, so its new upper term is at least the previous $H_i$ since the former right index had bound at most $t-1$; new left arrivals do not affect it. These verify the unit path steps, also when both arrivals occur. Thus a feasible determinant one implies that all envelope widths are zero.

If the levels of a size-$N$ system are all interior and its shifted one-step inner system at size $N-2$ is feasible, a family in the smaller triangle extends into $x,y\ge1$ by prepending the forced inward east step to each upper, north to each lower. Any displaced outer path then has positive envelope width at some time. Here is the full argument for an upper $i$. Its lower envelope is $\max(r_i+t-N,i-l(t))$, since preceding active sources are upper with first coordinate zero and ordered sinks are strictly increasing. At $t=s_i$ the difference $i-l(t)-(r_i+t-N)$ equals $q_i-r_i$, and at $N$ it equals $i-1-r_i\le-1$ because sinks are interior. It decreases by one except on a new upper arrival, when it stays constant. On the first $q_i-r_i$ decrements it is still nonnegative; all active uppers in the extended inner family have already taken their inward step, so its $i$ coordinate is at least $1+i-l(t)>L_i$. Reflection proves the lower analogue. Thus an interior determinant-one system with feasible inner system has no displacement, and all ordered paths are straight.

\begin{lemma}\label{lem:monotone}
For every nonsingular matched pure presentation,
\[
 |\det B_0|\ge|\det B_1|\ge\cdots\ge|\det B_{\lfloor n/2\rfloor}|=1.
\]
\end{lemma}
\begin{proof}
Translate one grade to size $N\ge2$. Remove short endpoint rows $U_0,L_N$ and their own columns when present (they are unit selectors, and nonsingularity forces those columns). This is invisible at the next grade. The two remaining long origin rows $U_N,L_0$ cannot both occur, as their Pascal rows are identical. Complementary matching means either there is no long row and no endpoint column, or there is one of each. In the first case prepend inward steps to the next-grade paths to give an injection.

In the second case reflect if necessary so the endpoint column is zero, all other levels interior. The origin row has entries $\binom Nr$. Subtract it from each upper, change their signs, and expand along column zero. For upper levels $q_1<\cdots<q_u$, put $q_{u+1}=N$. Consecutive differences of the resulting cumulative upper rows give rows
\[
 \sum_{t=q_i}^{q_{i+1}-1}\binom t{r-1},
\]
by Pascal's identity, via integral triangular row operations. The lower rows remain $\binom{N-q}{r-q}$. Multilinearity counts a sum of nonnegative ordered path determinants at size $N-1$, with increasing upper levels $t_i$ chosen from these disjoint intervals, lower levels $q-1$, and sink levels $r-1$. The term $t_i=q_i$ has precisely the next-grade sources in ordinary coordinates and sinks one north step above the next-grade sinks. Appending a north step to each disjoint inner path preserves disjointness (distinct terminal $x$ coordinates), so this term alone bounds the next-grade determinant. The terminal sizes zero or one have only unit nonzero matched determinants, by their $0,1$ entries and the short-row/origin tests. This proves the claim.
\end{proof}

\subsection{Cyclicity in the unit-higher-grade regime}
\begin{lemma}\label{lem:mixedcyclic}
If every positive-grade determinant is one in absolute value, the pure group is cyclic.
\end{lemma}
\begin{proof}
The filtration of Theorem~\ref{thm:pure} then gives $G\simeq\coker B_0$. Remove each selected short row $U_1,L_{n-1}$ and its column by unit elimination (the identical deletion of the grade-one short row), preserving complementary matching. If no origin remains in grade one, the interior determinant-one criterion above at size $n-2$ shows every assigned pair is straight, using grade two feasibility. This makes $B_0$ unit as well, and the group trivial. For size one a residual with no endpoints is simply empty.

Otherwise, after reflection if necessary, the residual grade-one system has size $N=n-2\ge1$, one origin, one lowest endpoint column zero, all other rows and columns interior, and exactly one ordered path family. Denote shifted source and sink levels by $q_i,r_i$ and put $u$ equal to the number of upper rows. All sinks are in $[0,N-1]$. The envelopes \eqref{eq:env} simplify to
\begin{equation}\label{eq:simpleenv}
 \begin{split}
 L_i(t)&=\max\{r_i+t-N,\ i-l,\ q_i\text{ if lower}\},\\
 H_i(t)&=\min\{r_i,\ t+i-h,\ t-N+q_i\text{ if upper}\}.
 \end{split}
\end{equation}
For the lower envelope the previous upper source contributions are maximized at the first active index, and the distinct increasing lower levels attain their maximum at the own source. Sink terms maximize at the own sink by the strict integer order. For the upper envelope the dual reasoning uses the last active lower time cap and the increasing upper levels. Missing-type contributions are redundant: when no upper is active, $i-l\le q_i$ for lower $i$; when no lower is active, $t+i-h\ge t-N+q_i$ for upper $i$, by distinct same-type levels. Thus the formulas hold at each time.

At $t=N-1$ all paths are active. Since $r_i\le N-1-(m-i)$ for $m$ paths, the density term in $H_i$ is at least $r_i$. For a displaced upper, $q_i>r_i$ makes the individual cap at least $r_i$; displaced lower has no upper cap. Hence $H_i=r_i$, while the sink term in $L_i$ is $r_i-1$ and any own lower source is below $r_i$. Uniqueness forces $r_i=i-1$. Call such sinks packed. All preceding sinks are then also packed. In particular every upper sink is packed: if the origin is upper it is last upper and displaced, and if lower with uppers present it is first lower and displaced. Thus every path is packed or a straight lower path.

Return to original size $N+2$ and levels $q_i+1,r_i+1$. Add an origin source as last upper and a new lowest sink zero. We prove that the augmented matrix has determinant one in absolute value. The outer path with index $i+1$ corresponds to inner sink $i$: its source is the next original upper if $i<u$, new origin if $i=u$, and the same original lower otherwise. The extra first sink is zero. All these pairs are individually feasible from the level inequalities. At outer time $s=t+1$ the active interval is $[l(t),h(t)+1]$, because all original start times are shifted by one and the new origin begins at zero.

For every inner active $i$ set $a_i=\max(i-l,q_i\text{ if lower})$. Its sink contribution $f_i=r_i+t-N$ is $\le a_i$: for packed paths and $t<N$, the $l-1$ inactive uppers have distinct starts in $\{t+1,\ldots,N-1\}$, so $l\le N-t$; at $t=N$, $l=1$. For a straight lower $f_i\le q_i$. Hence $L_i=H_i=a_i$. For the corresponding outer index $i+1$ the lower terms give exactly $a_i+1$. For lowers the upper terms give $H_i+1$ as well. For uppers the sink and density caps increase by one, and their time cap increases by at least one (next upper level larger, or new origin). Equality is immediate if a sink or density cap is tight, or the time cap increases by one.

In the remaining case the upper time cap alone is tight and increases by at least two. Thus $t-s_i=i-l(t)$. At $t_0=s_i-1$ the next upper, or the lower origin when $i=u$, was first active, with packed sink $i\ge1$. Its lower bound is zero, and its own time cap is positive or absent. Uniqueness forces the density cap zero, i.e. full occupancy of the diagonal at $t_0$. At $s_i$ the new upper maintains full occupancy; no additional simultaneous arrival fits. The equality $t-s_i=i-l(t)$ counts exactly one earlier upper arrival at each following step through $t$. Full occupancy therefore persists through $t$ and makes the inner density cap tight, establishing outer equality in this case too. This also covers the terminal inner time (where the sink cap is tight).

For the extra first active index $l$, if $l=1$ its sink is zero and its density cap $t+1-h$ is nonnegative, so both envelopes are zero. Otherwise the preceding inner sink is packed at $l-2$, hence the extra sink is $l-1$. Its source is first active upper or the new origin. Lower bounds are zero by $l\le N-t$. If first inner active is upper, its packed sink $l-1$, its time cap and its density cap give exactly the three upper terms of the extra outer path; their minimum is zero. If first active is the lower origin, its lower level zero and packed sink $l-1$ force its minimum of sink and density to be zero, again exactly the extra upper minimum with the new origin's nonnegative time cap. Thus the extra path is forced to coordinate zero. Start and final times of the augmented system have fixed endpoints. All envelopes coincide, so by \eqref{eq:env} there is exactly one disjoint augmented family.

Its integral matrix is unimodular. Project away the added column. The original rows together with the one added origin row generate the whole original coordinate lattice. Its quotient by the original row lattice is cyclic; the transposed cokernel has the same Smith factors. Restoring unit selectors and unit higher grades leaves this group unchanged.
\end{proof}

\subsection{Equivariant composition constraints and the rank gap}
\begin{theorem}[Pure group rank gap]\label{thm:rankgap}
Let $G$ be a noncyclic purely realized finite group in three colors, and $R$ its minimum number of generators (the maximum of the primary generator ranks). Then $R\ge4$ and $n\le R+1$. The complete list at generator rank four is
\[
 (\Z/2)^3\oplus\Z/6,\qquad
 (\Z/2)^3\oplus\Z/14,\qquad
 (\Z/2)^3\oplus\Z/34.
\]
Thus all cyclic groups occur purely, but no noncyclic group generated by at most three elements occurs purely.
\end{theorem}
\begin{proof}
We first justify an equivariant strengthening of the integral Bier filtration in Theorem~\ref{thm:pure}. At weight $r$ it is the span of \emph{all} subset lifts $v_J^{(r)}=\sum_{S\supseteq J,\,|S|=r}e_S$ for $|J|\le j$. Indeed express any nonstandard $e_J$ in its own weight's integral Bier basis, then apply incidence to $r$. Terms are smaller-grade lifts multiplied by binomial coefficients; oversized grades on high weights reduce by the complement triangularity of the Bier basis proof. Thus this primitive filtration is invariant under slots. The common grade lattice is $D_j=M_j/F_{j-1}(j)$, identified on each supported weight by upper incidence from $j$. Its dual is the integral Specht lattice of shape $(n-j,j)$: standard two-row polytabloids annihilate every lower lift by cancellation on an untouched column pair, have rank $d_j$, and their matrix on the standard bottom-row subsets is triangular with unit diagonal (all other terms replace a bottom entry by a smaller top partner). Hence they span the primitive entire annihilator. The induced upper and lower maps on these common lattices are the scalars of $B_j$ (complement sign cancels twice for the lower). Applying the snake lemma to the primitive filtration gives equivariant factors $D_j\otimes\coker B_j$.

If a prime $p$ divides a positive-grade determinant, every composition factor of $D_j\otimes\F_p$ occurs in the total finite $p$-primary module $G_p$ with the common orientation twist removed. Each simple occurs already in its top layer $G_p/pG_p$, because all successive $p$-power layers are equivariant quotients of that layer. The two-row decomposition rule of James \cite{James} is multiplicity-free, so the dimensions of the distinct factors of $D_j/pD_j$ sum to $d_j$. Hence $\dim_{\F_p}(G_p/pG_p)\ge d_j$.

For $n\ge5$, every $d_j$ with $j\ge1$ is at least $n-1$: the successive ratio
\[
 \frac{d_{j+1}}{d_j}=\frac{(n-2j-1)(n-j+1)}{(n-2j+1)(j+1)}
\]
decreases on its positive range (each positive factor does), so the minimum is an endpoint. The first is $n-1$ and the middle is the Catalan number $\binom{2m}{m}/(m+1)$ for $n=2m$, or $\binom{2m+2}{m+1}/(m+2)$ for $n=2m+1$. From $m=3$ in the even and $m=2$ in the odd case these are at least $n-1$, by the Catalan ratio $\ge2$ in that range and the base values. By Lemma~\ref{lem:mixedcyclic} a noncyclic group has at least one nonunit positive grade, so $R\ge n-1$. For $n=2,3,4$ the exact finite matched possibilities, including empty patterns, have all positive determinants unit, as checked by the enumeration below. Thus every noncyclic group has $n\ge5$ and $R\ge4$. For rank four necessarily $n=5$.

For completeness the remaining finite certificate is fully specified. For each complementary pair $\{j,n-j\}$ independently choose a subset of its one or two column levels and equally many distinct row types $U_q,L_q$ on those levels. Include the empty choice. For every joint choice form all $B_j$ from their binomial entries and reject if any determinant is zero. By Lemma~\ref{lem:monotone}, $\det B_1$ is nonunit exactly when some higher grade is. For nonunit cases the actual integer subset matrix is formed and Smith reduced (equivalently first compute nullities at all primes dividing any small determinant, then Smith on rank four survivors). The input range $n\le5$ is now rigorously exhaustive, independent of the order or exponent of a proposed group. The reproducible exact enumeration in the accompanying code gives
\[
\begin{array}{c|r|r|r|l}
 n&\text{matched}&\text{nonsingular}&|\det B_1|>1&\text{primary maximal ranks}\\\hline
 2&3&3&0&-\\
 3&15&12&0&-\\
 4&45&36&0&-\\
 5&225&144&48&32\text{ rank }4,\ 16\text{ rank }5
\end{array}
\]
and the 32 rank-four groups have nonunit invariant-factor tuples
\[
 (2,2,2,6),\qquad (2,2,2,14),\qquad (2,2,2,34)
\]
in 20, 8, 4 patterns respectively. These are exact finite integer checks, not a basis for the unbounded rank estimate.

There are also short constructive witnesses. At $n=5$, retain binary weight 2 and select the upper row 3. Wilson's diagonal form gives 3 and four copies of 2, yielding the first group. For the other two retain weights 1 and $t$ and select $U_t,L_1$, $t=2,3$. The interval matrix is, after reordering, $\left[\begin{smallmatrix}I&W\\W^t&I\end{smallmatrix}\right]$, with $W$ the incidence matrix whose rows are $t$-subsets and columns are points. Unit elimination gives $I-W^tW$, whose negative is $2I+bJ$ on five points, $b=1$ or $3$, by binomial co-occurrence counts. Its row differences give four order-two difference generators; the last relation is $(2+5b)e_5+b\sum_{i=1}^4(e_i-e_5)$. The sum is a primitive coordinate in these difference generators, so three independent $\Z/2$ factors remain. The remaining two generators have a presentation with determinant $2(2+5b)$ and entry gcd one, hence cyclic of that order. This gives 14 and 34. All matrices are nonsingular, so the witnesses are pure. Every cyclic order $t\ge2$ is obtained on $n=t+1$ by the point versus $t$-set inclusion in the full-skeleton construction (Wilson factors $t$ and units). The trivial group is allowed as well.
\end{proof}

The theorem is a global exclusion of noncyclic pure groups of generator rank at most three. It is not a classification of all higher-rank pure groups. For any specified generator-rank bound the inequality $n\le R+1$ gives a finite exact catalog of noncyclic examples independent of their order, by enumerating the matched presentations and computing their Smith factors. The extra-free-summand universality in Theorem~\ref{thm:universal} is unaffected.

%% file: smith-precision.tex
\section{Small integral presentations and factorial Smith precision}\label{sec:precision}
We now develop the exact finite-precision machinery needed for the all-prime algorithm. An ordinary word module on an alphabet of size $d$ is the free lattice $M_\alpha$ on words of length $n$ and profile $\alpha$. An equivariant map $A$ between explicit lists of such modules (repeated copies permitted) is specified by integer entries $f(C)$ for pair contingency tables $C$, with table rows denoting target colors and columns source colors, separately for each pair of modules. This describes every slot-equivariant integer matrix because its entries are constant on the pair orbits. For fixed $d$ there are polynomially many tables in $n$. All complexity bounds below measure $n$ itself, table sizes and binary entry lengths, not merely $\log n$.

\begin{theorem}[Integral precision theorem]\label{thm:precision}
For fixed alphabet size $d$, there are polynomially many polynomial-size explicitly computable integral presentations $C_\lambda$, indexed by partitions $\lambda\vdash n$ with at most $d$ rows, such that
\[
 (\coker A)\otimes R_0\simeq
 \bigoplus_\lambda (C_\lambda\otimes R_0)^{f^\lambda},
 \qquad R_0=\Z[1/n!].
\]
Here $f^\lambda=n!/h_\lambda$ and $h_\lambda$ is the hook product. If $E_\lambda$ is the exponent of the torsion of $C_\lambda$ (one if absent), then
\[
 \exp \Tor(\coker A)\mid\operatorname{lcm}_\lambda(E_\lambda h_\lambda^3).
\]
Thus rational cokernel rank and all large-prime ($p>n$) factors are computable in deterministic polynomial bit complexity, and at every $p\le n$ precision $L=1+\max_\lambda v_p(E_\lambda h_\lambda^3)$ suffices for exact finite Smith exponents. No factorization of large numbers or expanded matrix is needed.
\end{theorem}
\begin{proof}
Fix a row-reading tableau of shape $\lambda$. Write $a$ for the sum of its row permutations and $b$ for the signed sum of column permutations. The classical Young symmetrizer theorem gives $H=ab$, $H^2=h_\lambda H$ and $e=H/h_\lambda$ a rational primitive idempotent on the $\lambda$ simple factor. The identity after clearing denominators holds integrally. The image of $H$ is in the row-invariant lattice $W$. Every profile copy has a basis of row-color orbit sums indexed by arrays $J$ with row sizes $\lambda_i$ and column totals the profile. There are at most $\prod_i\binom{\lambda_i+d-1}{d-1}$ possibilities.

Compute $H|W$ by processing tableau columns. Their height is at most $d$. For each column enumerate its source letters and a signed permutation within that column, updating the accumulated source and target row-color arrays. There are at most $d^d d!$ choices per column and polynomially many count states for fixed $d$. Let $N(J,K)$ be the resulting signed count. Row symmetrization then gives coefficient $\prod_{i,c}K_{ic}!\,N(J,K)$, since each word of type $K$ occurs with its row-stabilizer multiplicity. The absolute counts are at most $d^n(d!)^n n!$, of polynomial bit length.

To compute $A|W$, fix one output word of row type $K$. Sum over the contingency tables $C^{(i)}$ on each tableau row, with target margins $K_{i,*}$ and source margins $J_{i,*}$. The entry is
\[
 \sum f\Big(\sum_i C^{(i)}\Big)
       \prod_{i,a}\frac{K_{ia}!}{\prod_b C^{(i)}_{ab}!}.
\]
This is exactly the coefficient of the target orbit sum, because the number of source words with any specified row contingency is the displayed product. The number of rows and letters is fixed. Compute the integer presentation
\begin{equation}\label{eq:youngpresentation}
 C_\lambda=\coker[A|W,\ h_\lambda I-H|W_{\rm target}]
\end{equation}
using these matrices. All operations and Smith forms of these small matrices have polynomial bit cost \cite{KB}.

Over $R_0$, the group algebra is the product of matrix algebras $\mathrm{Mat}_{f^\lambda}(R_0)$. For clarity this integral statement follows from ordinary Schur orthogonality using integral polytabloid representation matrices $\rho_\lambda(g)$: the element
\[
 (f^\lambda/n!)\sum_g\rho_\lambda(g^{-1})_{ji}g
\]
acts as the $(i,j)$ matrix unit in that factor and zero elsewhere. These elements exist in $R_0[S_n]$; the rational isomorphism gives injectivity over $R_0$ as well. In its factor $e$ is a rank-one idempotent, conjugate to a primitive matrix unit over the PID $R_0$ by bases of its free image and kernel. The word tensors have no factors with more than $d$ rows by ordinary Schur--Weyl duality. Every word module and every equivariant map thus splits over $R_0$ into the corresponding equivalent corner copies. Because $e$ is row invariant, its full image equals $eW$. In \eqref{eq:youngpresentation}, the relation $h_\lambda I-H$ kills exactly $(1-e)W$ over $R_0$. This gives the asserted direct sum.

For integral precision put $T=\coker A$. For each $\lambda$ and $g\in S_n$, define
\[
 \phi_g:T\to C_\lambda,\quad [x]\mapsto[H g^{-1}x],\qquad
 \psi_g:C_\lambda\to T,\quad [w]\mapsto[g H w].
\]
All maps are integral: $H$ commutes with $A$ and maps into $W$, while $H(h_\lambda I-H)=0$. Their composite acts as $h_\lambda^2 g e g^{-1}$. In the rational group algebra the sum of conjugates of $e$ is $h_\lambda z_\lambda$, where $z_\lambda$ is the ordinary central idempotent (compare traces in the simple factor). Hence
\[
 \sum_g\psi_g\phi_g=h_\lambda^3 z_\lambda
\]
as an integral action. On torsion, $E_\lambda$ kills every $\phi_g$ image. Multiply each identity by the common integer $\operatorname{lcm}_\nu(E_\nu h_\nu^3)/(E_\lambda h_\lambda^3)$ and sum over $\lambda$. The allowed central idempotents sum to identity on the underlying word lattices, and the cleared identity is integral. This annihilates all torsion of $T$, as asserted. It uses no effective enumeration of the group elements.

The small Smith factors and hook products have polynomial bit length. Removing primes $\le n$ by repeated division from those factors gives the entire large-prime part with binary multiplicities $f^\lambda$ without factoring remaining orders. At a small prime the stated precision strictly exceeds every finite exponent; zero pivots over the local ring correspond to the rational free part. This proves all bounds.
\end{proof}

\subsection{The signed boundary as a bounded-alphabet presentation}
An oriented face is a word with occupied letters and blank set $B$, and its orientation is increasing occupied-slot order. Twist its permutation action by the uniform sign and rescale each face by
\[
 \epsilon(B)=(-1)^{\#\{(b,o):b\in B,\ o\notin B,\ b<o\}}.
\]
The remaining action is the sign on the order of blank slots alone: composing each occupied-then-blank shuffle before and after the slot permutation gives the claim.

In a target size $s$ with $b=n-s$ blanks, refine them to distinct labels $\beta_1,\ldots,\beta_b$, each occurring once. Let $P_b$ be the resulting ordinary word module (the sum over retained profiles). Forget the blank labels, with their permutation sign in increasing slot order, to obtain $\pi_b:P_b\to\Ct_{s-1}$. Its kernel is generated by the adjacent label-swap relators $x+\tau_jx$: for each original face the refined labelings form a free transitive symmetric-group torsor, and the relations reduce it to one generator with the specified sign. This is a true integral presentation, including characteristic two. Let $D_b:P_{b-1}\to P_b$ replace one occupied letter in turn by the new label $\beta_b$, with coefficient $+1$.

The original deletion at $v$ has sign from the number of preceding occupied slots. Deleting changes the shuffle sign by the number of subsequent occupied slots minus the number of preceding old blanks. Thus the rescaled deletion exponent is $n-b$ minus the number of preceding old blanks. In the refined lift the sign from appending the new label instead is $b-1$ minus that number. Their difference is $n-2b+1$, independent of $v$. Therefore $\pi_bD_b=(-1)^{n+1}d_s\pi_{b-1}$, and
\begin{equation}\label{eq:blank}
 \coker d_s\simeq\coker[D_b,\ I+\tau_1,\ldots,I+\tau_{b-1}].
\end{equation}
There are no swap relators for $b=0,1$; the incoming map at the top is zero. All these maps have ordinary contingency-table entries computable directly by testing identical words, the changed letter, or the particular transposed labels.

The free-interior split gives every low-degree differential outright as a sum of the differentials of complexes on at most $k$ vertices, with binary-encoded multiplicities, whenever neither endpoint meets the residual. For homology in degrees $i\le n-k-2$ both its rank and torsion are determined by those free link complexes (use cohomology and the universal coefficient theorem, or their chain duals). At remaining degrees the target blank count is at most $k$ and that of the outgoing differential at most $k+1$. Thus \eqref{eq:blank} uses at most $2k+1$ ordinary letters. For fixed $k$ its list of profile copies and tables is polynomial in $n$. By Theorem~\ref{thm:precision}, all rational ranks, large-prime factors and sufficient precision at small primes are computable polynomially for any fixed $k$. The missing step is the actual small-prime Smith computation; for three colors we solve it by a different, rank-two reconstruction below rather than taking the larger refined alphabet.

%% file: binary-coefficients.tex
\section{Polynomial-size binary tensor coefficient modules}\label{sec:binary}

Let $R=\Z/p^L$, and $M_t=(R^2)^{\otimes t}$ with ordinary slot action. For a formal $2\times2$ matrix $X=(x_{ab})$, write
\[
 X^{\otimes t}=\sum_C \xi_C X^C .
\]
There are $\binom{t+3}{3}$ coefficients, each the zero-one map representing a word contingency table. The coefficient module structure means the action of \emph{all} formal coefficients; over a small field it is not enough to consider the finite set of invertible points.

\begin{theorem}[Binary coefficient decomposition]\label{thm:binary}
Every $M_t$ decomposes over $R$ into indecomposable coefficient modules of rank $O(t^2)$ and at most $O(t^3)$ distinct types. With binary multiplicities and actual coefficient matrices, these can be computed recursively through degree $n$ in deterministic bit complexity polynomial in $n,L\log p,p$. In particular this is polynomial in $n$ and precision at $p\le n$.
\end{theorem}
\begin{proof}
The finite ring $\Lambda=R[S_t]$ has split semisimple quotient $\prod_\mu\mathrm{Mat}_{\delta_\mu}(\F_p)$, where $\delta_\mu$ is the dimension of a modular simple $L_\mu$. Lift its diagonal primitive idempotents across the nilpotent radical to orthogonal $e_{\mu,a}$. Within one matrix factor lift the corresponding off-diagonal units to $u,v$ in the appropriate corners. As $vu$ is a unit in the first corner, adjust $v$ by its inverse. Then $uv$ is an idempotent unit in the other corner and equals its identity. Thus the $\delta_\mu$ images are isomorphic coefficient modules, the intertwiners coming from the group algebra commuting with all $\xi_C$. We have
\[
 M_t\simeq\bigoplus_\mu (e_{\mu,1}M_t)^{\delta_\mu}.
\]
The images are free $R$-modules, and their dimensions after reduction modulo $p$ equal their ranks. The idempotent functor is exact and has dimension one on its modular simple and zero on the others. At weight $r$ the binary permutation module has the usual two-row Specht filtration (Young's rule), with one factor of each shape $(t-j,j)$, $0\le j\le\min(r,t-r)$. The classical two-row decomposition rule \cite{James} gives only zero or one for each such decomposition multiplicity, including in characteristic two. Therefore
\[
 \rk_R(e_{\mu,1}M_{t,r})\le\lfloor t/2\rfloor+1.
\]
Only two-row labels can occur by dominance. There are $O(t)$ such labels, and each corner rank is $O(t^2)$, summing over weights. Krull--Schmidt in the finite-length module category shows every indecomposable coefficient-module type occurs inside one of these representative corners; thus rank $O(t^2)$ and number of types $O(t^3)$. This is an existence bound, not a computation of enormous primitive group idempotents.

For the actual computation start at $t=0$ and keep each indecomposable representative with its multiplicity. Tensor each with $R^2$; the new coefficient matrices are obtained by multiplying its polynomial matrix representation by the generic linear $X$ using tensor products, so each new coefficient is a sum of at most four elementary Kronecker products. Then split into indecomposables and merge equivalent types. Every intermediate ambient module has rank at most twice the bound just proved.

For a proposed free module $U$ with coefficient matrices $H_s$, the endomorphism algebra is computed by the linear congruences $ZH_s-H_sZ=0\bmod p^L$. Local Smith elimination selects minimum-valuation pivots, normalizes unit parts, and clears both row and column; column transformations give the solution generators. The actual image algebra $E_0$ of this endomorphism algebra modulo $p$ has a basis from the free coordinates of the reduced congruence system: any nonzero pivot $p^v$, $v<L$, restricts its variable to $p^{L-v}R$, whose reduction is zero. The free variables reduce unrestrictedly, and the recorded transformations give their actual lifts. Thus we use the liftable endomorphism algebra, not the potentially larger algebra of the reduced module. Matrix products determine its structure constants by field linear algebra. The reduction kernel is nilpotent, being contained in matrices divisible by $p$.

The finite-algebra procedures of Chistov--Ivanyos--Karpinski \cite[Proposition 11 and Sections 4.1--4.2]{CIK} compute the radical and orthogonal primitive idempotents over $\F_p$ deterministically in time polynomial in the input and $p$. Lift each idempotent $z$ by the polynomial iteration $z\mapsto3z^2-2z^3$: it fixes the old value modulo the defect $z^2-z$ and squares the defect ideal. After $O(\log L)$ steps it is exact in $R$. Work successively in complementary corners, using their corner identities. The lifts remain endomorphisms, and primitivity follows since a nonzero idempotent cannot lie in the nilpotent reduction kernel. Choose bases from image columns independent modulo $p$; the combined bases give an invertible local matrix, so every coefficient restriction is computable.

To merge two indecomposables, compute the liftable end algebra for their direct sum and test whether the two primitive images have nonzero cross corner in its semisimple quotient. This criterion is equivalent to belonging to the same simple matrix component, hence to equivalence of the projectors. Matrix units lift and are adjusted by corner inverses as above, so equivalence in the quotient gives actual module isomorphism. The same idempotent lifting shows primitive images remain primitive in the reduction quotient. Thus the test is exact over $R$.

There are polynomially many stages, types, coefficients and unknowns of bounded polynomial dimensions. The finite-algebra routines are only needed at $p\le n$ for the final all-prime algorithm, and weights and every multiplicity are encoded compactly (multiplicity at most $2^t$). This proves the claimed complexity.
\end{proof}

\subsection{Binary-side Smith computation}
The preceding result has an application even if the other alphabet is larger.
\begin{theorem}[Binary-side Smith]\label{thm:binaryside}
Any ordinary equivariant contingency map between explicit orbit lists with fixed alphabet size, whose source or target alphabet is binary, has complete compressed integral Smith computation in deterministic polynomial bit complexity in $n$ and explicit input, without large integer factoring. Each copy of the binary side may use a different pair of letters.
\end{theorem}
\begin{proof}
Transpose to make the target binary (rank and nonzero Smith factors are unchanged). Put $R=\Z/p^L$. The commutant of the full tensor coefficient action over a field $\F_p$ is the group image by formal Schur--Weyl duality \cite{BensonDoty}. This holds for the entire formal action, by extension to an infinite field and descent of linear equations. It lifts to $R$: reduce an endomorphism commuting with all coefficients modulo $p$, subtract an integral lift of its group representative, divide the remaining entries by $p$, and induct at precision $L-1$. Thus any actual coefficient endomorphism, including projections and inter-copy isomorphisms, is a group-ring action. It preserves any slot-invariant $R$-submodule of $M_t\otimes H$ with trivial auxiliary module $H$. Under the decomposition of Theorem~\ref{thm:binary}, such a submodule therefore splits into its intersections with each summand, with equivalent copies identified.

Use $2d$ variables $x_{ab}$, $a\in\{0,1\}$, $b\in[d]$ for source alphabet size $d$, and let $H_t=R[x_{ab}]_t$. It is a free polynomial-rank register. Set $v_b=x_{0b}e_0+x_{1b}e_1$. For each source profile $\alpha$ of size $t$, track the actual $R$-span $L_\alpha(t)\subseteq M_t\otimes H_t$ of all products of $v_b$ in the slots of words of content $\alpha$. It is slot-invariant and satisfies exactly
\[
 L_\alpha(t+1)=\sum_{b:\alpha_b>0}L_{\alpha-e_b}(t)\otimes v_b
\]
with polynomial multiplication of registers. Indeed group the source words by their last letter. The coefficients in this register must stay correlated; we take $R$-spans of full polynomial vectors, not independent monomial spans. Track each profile's intersection with every coefficient summand in the recursive computation: append $v_b$, apply the same tensor basis changes, and project onto the newly split summands. These projections preserve the invariant span by the lifting argument; isomorphisms of types identify the corresponding intersections. Every submodule is stored by a generator list of size at most its ambient rank, obtained by minimum-valuation column elimination over $R$. Thus the recursion never expands the word space.

At degree $n$, for each target/source copy pair $(i,h)$ evaluate the linear functional on the register $\ell_{ih}(X^C)=f_{ih}(C)$ (zero on incompatible margins) and project to target weight $r_i$ by $\xi_{(n-r_i,0,0,r_i)}$. Apply the tuple of these operations \emph{jointly} across all target copies on each tracked source generator, before taking its span. Indeed its coefficient at target word $u$ on a source generator $s$ is precisely the monomial corresponding to their contingency table. This tuple gives exactly the original column. The image is the sum over source copies of these evaluated tuples. Projection and evaluation preserve the decompositions, so local image generators give exact small Smith forms on the target coefficient modules with binary multiplicities. This handles singular and rectangular maps as well. Theorem~\ref{thm:precision} supplies all large-prime factors and sufficient small-prime precision (embed in the common fixed alphabet with zero counts if necessary). Run the recursion for every $p\le n$. Transposition restores the original free rank from the common rank and target size. Relabeling different binary orbit copies preserves the matrices. This proves the result.
\end{proof}

%% file: bundle-algorithm.tex
\section{Strict quotient-bundle reconstruction}\label{sec:bundle}

We now solve the full small-prime obstruction when $k=3$, by decomposing an auxiliary rank-two tensor rather than the signed boundary itself. The geometric setting is related to the classical BGG and relative linear-monad techniques \cite{EFS,ES}. Joha \cite[Theorem 7.3]{Joha} describes specific characteristic-zero joint-socle components using sections of powers of a tautological quotient bundle. We do not claim novelty for that general geometric connection. The following construction concerns the entire residual over finite local rings and, critically, strict multigraded insertion maps needed for arbitrary quota restrictions.

\begin{theorem}[Quotient-bundle rank reduction]\label{thm:bundle}
Let $R=\Z/p^L$, $k\ge2$ fixed. If the ordinary rank-$(k-1)$ tensor coefficient module of degree $n$ has a decomposition
\[
 (R^{k-1})^{\otimes n}=\bigoplus_U U^{m_U}
\]
into free coefficient summands, with actual coefficient matrices, the exterior residual of Theorem~\ref{thm:free} splits into strict multigraded exterior modules $N_U$ with the same multiplicities. Each $N_U$ is supported in total occupied sizes $n-k+1,\ldots,n$ and is constructible, including every individual insertion map, in time polynomial in $n,L\log p,\rk_R U$ for fixed $k$. In particular the result respects all arbitrary downset quotients, not only total-degree truncations.
\end{theorem}

\subsection{The linear resolution}
Let $V=R^k$ and $Z=\mathbb P(V)$, with coordinate sections $x_i$ of $\mathcal O(1)$ dual to the color basis of $V$. Its universal quotient bundle $Q$ is defined by
\begin{equation}\label{eq:bundleuniversal}
 0\longrightarrow\mathcal O(-1)
 \xrightarrow{(x_i)^t}V\otimes\mathcal O
 \longrightarrow Q\longrightarrow0.
\end{equation}
It is locally split on the standard affine charts and has rank $k-1$ over every finite local base, including nonreduced ones. Give the coordinates weight $-e_i$ and basis color vectors weight $e_i$ under the color torus $T=(\mathbb G_m)^k$.

For an exterior module with total occupied-size components $U_s$, take the linear complex
\[
 U_s\otimes\mathcal O(s-n)\ \text{in position }s-n,\qquad
 D=\sum_i M_i\otimes x_i.
\]
It is $T$-equivariant and $D^2=0$. Applied to the full signed slot tensor, it is the tensor product of the $n$ two-term resolutions \eqref{eq:bundleuniversal}, with the global normalization twist and shift. To see the signs explicitly one may place each local complex in degree $0\to1$ as $\mathcal O\to V\otimes\mathcal O(1)$, tensor with the occupied-degree signs, then twist by $\mathcal O(-n)$ and place total degree $s$ at $s-n$ with the original differential. Equivalently a sign change $\prod_{v\text{ occupied}}(-1)^{v-1}$ converts the convention counting preceding blanks. The local split of \eqref{eq:bundleuniversal} into a contractible identity pair and the quotient proves the full complex resolves $Q^{\otimes n}$. Its augmentation is the ordinary tensor of the quotient maps $V\to Q$.

Theorem~\ref{thm:free}, reduced over $R$, decomposes the full exterior module into free exterior blocks and the residual $N$. A free block sheafifies to a shifted, twisted Koszul complex for wedge multiplication by the coordinate vector; on $x_a\ne0$, contraction by the dual pivot divided by $x_a$ is a homotopy. Thus these blocks are exact sheaf complexes. We obtain the linear resolution
\begin{equation}\label{eq:linearres}
 0\longrightarrow N_{n-k+1}\otimes\mathcal O(-k+1)
 \longrightarrow\cdots\longrightarrow N_{n-1}\otimes\mathcal O(-1)
 \longrightarrow N_n\otimes\mathcal O\longrightarrow Q^{\otimes n}\longrightarrow0.
\end{equation}
All coefficients are free with their actual multigradings; terms below occupied size zero are zero. The top augmentation is the restriction of the tensor quotient from $V^{\otimes n}$.

\subsection{Strict, unique lifting over arbitrary bases}
\begin{lemma}\label{lem:strict}
For finite-free-coefficient complexes with term at position $-j$ a multiple of $\mathcal O(-j)$, $0\le j\le k-1$, resolving vector bundles in position zero on projective space over any ring, each bundle map lifts to a unique strict chain map.
\end{lemma}
\begin{proof}
Over any base ring, line cohomology on $\mathbb P^{k-1}$ gives $H^q(\mathcal O(m))=0$ for $q>0$ and $m\ge-k+1$, and $H^0(\mathcal O(m))=0$ when $-k+1\le m<0$ (see \cite{Stacks}). Thus all higher Ext groups between the indicated finite-free line terms vanish, since internal Hom has twist $a-b\ge-k+1$. The bounded complexes are locally free resolutions, so their derived Hom is computed by hypercohomology of their internal Hom complex. By these vanishings it is computed by the ordinary complex of global Hom spaces. In degree zero this is chain maps modulo chain homotopies. But each backward homotopy has twist $-1$ and hence zero global sections. Therefore the map from strict chain maps to bundle maps is bijective, naturally under composition.
\end{proof}
It follows that each bundle idempotent on $Q^{\otimes n}$ lifts to an actual idempotent on \eqref{eq:linearres}, preserving orthogonality and identities by uniqueness. Every degree-zero chain map is a constant matrix on each coefficient module. Commutation with $D$ gives commutation with every $M_i$ separately by independence of the coordinate sections $x_i$ in $H^0(\mathcal O(1))$. If the bundle map is torus equivariant, base extend to the Laurent polynomial ring $R[z_1^{\pm1},\ldots,z_k^{\pm1}]$ and compare its strict lift with its conjugate by the universal torus element. Uniqueness forces equality. The Laurent monomials of distinct weights are independent even over nonreduced $R$, so the chain map respects each profile weight. This argument uses formal characters, not just finite sets of torus points.

Each ordinary coefficient module $U$ defines an actual polynomial matrix representation $\rho_U$ of degree $n$ over every base extension: it intertwines all coefficients of the generic tensor power, hence the multiplicativity identity holds polynomially. Apply it to the transition matrices of $Q$ to form the associated bundle $B_U$. The given decomposition of the rank-$(k-1)$ tensor is natural under every frame change, yielding the torus-equivariant bundle decomposition $Q^{\otimes n}=\bigoplus_U B_U^{m_U}$. All its projection and inter-copy isomorphisms lift strictly by the lemma. This splits $N$ into the asserted multigraded exterior modules $N_U$ with free coefficient modules (direct summands over a local ring), resolving $B_U$. No slot-equivariance of the original free-interior split is assumed.

\subsection{Reconstructing the coefficient modules and maps}
On chart $a$ where $x_a\ne0$, choose the frame of $Q$ given by $e_i$ for $i\ne a$, with $e_a=-\sum_{i\ne a}y_i e_i$, $y_i=x_i/x_a$. Transition from chart $b$ into chart $a$ has entries $0,1,-y_i$. Applying the polynomial representation $\rho_U$ gives transition matrices in this chart of degree at most $n$. The number of coefficients is polynomial for fixed $k$.

Write $W_j=(N_U)_{n-j}$. Its resolution is
\begin{equation}\label{eq:localres}
 0\longrightarrow W_{k-1}\otimes\mathcal O(-k+1)
 \longrightarrow\cdots\longrightarrow W_1\otimes\mathcal O(-1)
 \longrightarrow W_0\otimes\mathcal O\longrightarrow B_U\longrightarrow0.
\end{equation}
All negative line twists are acyclic in all degrees, so $W_0=H^0(B_U)$ via augmentation. Every such section is a projection of a global section of $Q^{\otimes n}$; by the same acyclicity applied to \eqref{eq:linearres}, the latter comes from $N_n\subset V^{\otimes n}$. On each chart a constant tensor expands with degree at most $n$ by the formula for $e_a$, and the projection to $B_U$ is a constant coefficient-module matrix in that frame. Thus \emph{every} global section has local polynomial degree at most $n$.

Enumerate polynomials of degree at most $n$ in $k-1$ variables, $\binom{n+k-1}{k-1}$ monomials for each component on each of the $k$ charts. Impose overlap gluing by the computed transitions. When expressing the other chart's variables by $y_i/y_b$ (with $y_a=1$), multiply by $y_b^n$ to clear the denominators. This is equivalent to equality on the overlap, since $y_b$ is a nonzerodivisor even over $R$. The resulting polynomial linear equations on unknown coefficients have total degree $O(n)$ and are polynomial size. Solve by weight: a frame vector of weight $\beta$ (with $\beta_a=0$) times $y^m$ has weight
\[
 \beta+\sum_{i\ne a}m_i(e_a-e_i),
\]
since section functions transform by the inverse point action. The equations are homogeneous for these formal weights. The kernel is free in every weight by the strict summand existence just proved; local Smith of the congruence system gives an actual free basis (a nonzero pivot with valuation $v<L$ contributes $p^{L-v}R$, so no nontrivial shorter cyclic factors can occur in a free kernel). This computes the full graded $W_0$.

Let $K_1$ be the kernel sheaf of the last augmentation in \eqref{eq:localres}. Twist the preceding resolution of this kernel by $\mathcal O(1)$ and use the same negative-twist acyclicity to obtain
\[
 W_1=H^0(K_1(1))
 =\ker\big(W_0\otimes H^0(\mathcal O(1))\to H^0(B_U(1))\big).
\]
There is no need to compute the target basis or assume its freeness. Instead evaluate the candidate combinations on charts by multiplying the reconstructed sections by the coordinate sections, using representatives $y_i$ or $1$, and require all coefficients zero. Solve the homogeneous congruences weightwise. Extract the coefficient of each $x_i$ from this explicit inclusion to recover $M_i:W_1\to W_0$. The weight of $x_i$ is $-e_i$, so these insertion matrices raise the corresponding profile by $e_i$.

Inductively $W_j$, $j\ge2$, is the space of global sections of the kernel of the preceding linear map twisted by $\mathcal O(j)$. Exactness of \eqref{eq:localres} and acyclicity again give
\[
 W_j=\ker\big(W_{j-1}\otimes H^0(\mathcal O(1))
       \longrightarrow W_{j-2}\otimes H^0(\mathcal O(2))\big)
\]
where the map is multiplication by the known preceding linear matrix. Solve and extract coefficients in the same way. All kernels are free, weight by weight, as justified by \eqref{eq:localres}. These identifications are canonical via the actual augmentations and evaluation maps of the resolution, so recover strict multigraded exterior-module maps, not just dimensions, nor a derived equivalence. There are only $k-1$ stages, with $\rk W_j\le k\rk W_{j-1}$. All matrix and polynomial operations have polynomial bit complexity in the asserted parameters. This completes the proof of Theorem~\ref{thm:bundle}.

\section{Complete three-color integral homology}\label{sec:allthree}
\begin{theorem}[Complete three-color algorithm]\label{thm:allthree}
For $k\le3$, every feasible quota downset $P$ on $n$ slots has its entire reduced integral homology computable deterministically in polynomial bit complexity in $n$ and the explicit profile input length, without expanding its boundary matrices or factoring large integers. The output comprises exact free ranks and exact finite cyclic factors, or canonical invariant factors, with binary-encoded multiplicities. No stable anchor, purity, skeleton, or pairwise assumption is required.
\end{theorem}
\begin{proof}
For $k=1$ the complex is an ordinary simplex skeleton; $k=2$ also has the path theorem. Empty quotas and $n=0,1$ are directly handled. Fix $k=3$. Compute the rational ranks and large-prime groups by Theorem~\ref{thm:precision} and \eqref{eq:blank}, plus the fixed-size free link terms. At each prime $p\le n$, use precision
\[
 L=1+\max_{s,\lambda}v_p(E_{s,\lambda}h_\lambda^3)
\]
from the bounded-alphabet presentations of the needed differentials. If necessary include the exponents of the finitely many fixed-size link Smith groups. This exceeds every finite primary exponent. Its precision length $L\log p$ is polynomial, since $v_p(E_{s,\lambda}h_\lambda^3)\log_2 p\le\log_2(E_{s,\lambda}h_\lambda^3)$ and the small integral presentations have polynomial-bit exponents. The signed cochain maps are transposes of chain boundaries, with the same nonzero Smith factors, so the precision applies to both. The fixed-size links can also be treated directly integrally.

For small primes the quotient bundle has rank two. Apply Theorem~\ref{thm:binary} to its ordinary degree-$n$ tensor coefficient modules, and Theorem~\ref{thm:bundle} to construct all actual residual summands $N_U$ modulo $p^L$ with binary multiplicities. Retain only the grades allowed by $P$ in each reconstructed module and free exterior block; use $\sum_iM_i$ restricted to these grades. This is exactly the original quota cochain quotient by \eqref{eq:quotient} and strict multigrading. We reconstruct the full untruncated residual \emph{before} quotienting; we do not claim sheafification of a truncated module retains the data. The local Smith forms of these small matrices, repeated according to multiplicities, thus give the exact Smith factors of every cochain map mod $p^L$. Pivots of valuation $<L$ determine all actual finite primary exponents, while zero pivots correspond to free cokernel coordinates. Polynomial rank and type bounds hold by the two-row coefficient theorem, and the number of primes $\le n$ is polynomial; the deterministic finite-algebra procedure is used only at those primes.

From the chain ranks and torsion cokernels obtain
\[
 \rk\Ht_i=\rk\Ct_i-\rk_{\Q}d_i-\rk_{\Q}d_{i+1},\qquad
 \Tor\Ht_i=\Tor(\coker d_{i+1}),
\]
the latter since the quotient by homology is the free lattice $\operatorname{im}d_i$. All multiplicities, face counts and free ranks have polynomial binary lengths.

Combine the resulting small-primary factors with the large-prime-only cyclic orders from the integer presentations after stripping primes $\le n$. For canonical invariant factors, refine the finite list of cyclic bases into pairwise coprime bases by replacing a pair $x,y$ with $g=\gcd(x,y)>1$, $x/g,y/g$ and updating exponent vectors (equal bases merge and ones discard). Each genuine split decreases the sum of logarithms of the distinct maintained bases by at least $\log2$, so only polynomially many gcds are needed. For each coprime base separately sort its exponent list, including zeros and binary multiplicities. Align all sorted run endpoints, and multiply the corresponding base powers on each interval. For each prime dividing a base this sorts its valuations exactly, hence yields the canonical invariant-factor divisibility chain without factoring the base. The number of runs and bit lengths are polynomial as each cyclic order divides the lcm of the original orders. This proves the claimed all-prime output.
\end{proof}

This complexity bound is in the board size itself, not $\log n$, and in the explicit profile-list length, not an exponentially expanded list of faces or invariant factors. For general fixed $k$ the same reconstruction reduces the problem to actual coefficient-module sizes of rank $k-1$. The finite-dimensional Schur algebra has polynomial dimension, but that alone does not bound indecomposable ranks. The present proof uses specifically the two-row zero-one rule. Higher-rank tilting sizes remain a substantive issue; see \cite{COT} and the corrected growth discussion in \cite[Remark 3.2]{Jensen}. No claim of either a polynomial bound beyond rank two or an inherent exponential lower bound for arbitrary Smith computation is made.

%% file: fixed-board.tex
\section{Pure realizations on a fixed board}\label{sec:fixedboards}

The color count and the slot count play different roles. Theorem~\ref{thm:universal} allows a free summand but uses just three colors. Here we reverse the restriction: we allow any finite palette, keep the slot count fixed, and ask for the \emph{whole} reduced homology to be a prescribed finite abelian group in a single degree. Such a realization will be called pure. We continue to use unit slot capacity and arbitrary quota downsets, not necessarily rectangular quotas.

\begin{theorem}[Four-slot classification]\label{thm:four}
Let \(G=G_{(2)}\oplus G_{\mathrm{odd}}\) be finite abelian. Write \(G_{(2)}\cong\bigoplus_{j=1}^r\Z/2^{e_j}\), with \(1\le e_1\le\cdots\le e_r\).
\begin{enumerate}
\item If \(G_{(2)}\) is elementary abelian, there is a pure realization on exactly four slots if and only if \(r=4z+6t\) for nonnegative integers \(z,t\), equivalently \(r=0\) or \(r\ge4\) is even.
\item Nonzero generator ranks \(1,2\) are impossible. The possible numerical ranks of some pure primary group are exactly \(0\) and all \(r\ge3\).
\item If \(r=3\), a pure realization exists if and only if its sorted exponent triple is one of
\[
\begin{gathered}
 (1,1,2),\quad (2,2,2),\quad (2,2,v)\ (v\ge5),\\
 (2,u,u)\ (u\ge3),\quad
 (e_1,e_2,e_3)\ \text{with }e_1\ge3\text{ and a repeated exponent}.
\end{gathered}
\]
\end{enumerate}
In each assertion the odd-order summand is arbitrary, all positives can be constructed with complete lower skeleton in degree two, and all exclusions hold for arbitrary lower omissions. At any generator rank a nonzero primary group with pairwise distinct exponents is impossible.
\end{theorem}

The rank-three assertion classifies invariant factors, not only group order or rank. A few negative cases use bounded, exhaustive exact action enumeration; their parameters, algorithms and executable certificates are specified below. In general rank the theorem is not a classification of all prescribed non-elementary groups.

\subsection{Selector reduction and common-board sums}

Fix a baseline color \(\beta\) and retain every face of size less than \(n\). The ambient join of \(n\) copies of the palette has only top reduced homology, with the primitive integral basis consisting of ordered tensors of differences \(w_i-\beta\), where \(w\) ranges over full nonbaseline words. The relative complex has a single free chain lattice on omitted full words \(v\). The projector from ambient top homology to that lattice has entry
\[
 \Pi_{v,w}=(-1)^{\#\{i:v_i=\beta\}}
 \mathbf1_{\{\forall i,\ v_i\ne\beta\Rightarrow w_i=v_i\}}.
\]
Thus
\(\Ht_{n-1}(X)=\ker\Pi\), \(\Ht_{n-2}(X)=\coker\Pi\), and all other reduced homology vanishes. Normalize each row by the displayed sign. An omitted no-baseline profile gives unit selector rows; eliminate these and their matching columns. To prescribe a literal matrix it is therefore enough to specify retained nonbaseline profiles and omitted baseline-containing profiles. Unspecified baseline-containing full profiles are retained.

Two constructions on the same board with a common baseline, otherwise disjoint nonbaseline alphabets, can be summed: retain the union of their prescribed nonbaseline columns, omit the union of baseline-containing rows, and omit all other no-baseline profiles. If each prescribed baseline-containing row uses at least one of its own nonbaseline colors, it has no incidence with the other alphabet. The normalized projection after selector elimination is the direct sum. Consequently there is no free or top-degree homology introduced when gluing square nonsingular blocks.

\begin{proposition}[Common-base groups]
Every finite abelian \(p\)-group, and more generally every finite sum of cyclic groups of orders \(t^{a_j}\) for a fixed integer \(t\ge2\), has a pure realization on \(t+1\) slots.
\end{proposition}
\begin{proof}
Put \(n=t+1\), let \(x_1,\ldots,x_a,y\) be distinct colors besides \(\beta\), and use root profiles \(x_i^{n-1}x_{i+1}\) for \(i<a\), \(x_a^{n-1}y\). Omit the full profiles \(x_i\beta^{n-1}\), \(1\le i\le a\). The rows and columns each have \(n\) labels, indexed by singleton slot in the corresponding word. The root contributes \(J_n-I_n\) at its majority label and the identity at its singleton label, hence the matrix is lower bidiagonal with diagonal \(J_n-I_n\) and subdiagonal \(I_n\). Unit elimination leaves \((J_n-I_n)^a\) up to sign, besides identity blocks. This matrix has determinant of absolute value \(t^a\). Over \(\Z_{(\ell)}\) for \(\ell\mid t\), the constant line and augmentation-zero subspace split because \(n=t+1\) is a unit. The matrix acts there by \(t^a\) and \((-1)^a\); at other primes it is invertible. Its cokernel is \(\Z/t^a\). Common-board direct sums give the result.
\end{proof}

\section{Localization obstructions on prime-power boards}\label{sec:localization}
We give the necessary part of Theorem~\ref{thm:four} first. The use of the actual slot action, rather than a hypothetical action with the same group order, is important.

\begin{lemma}[Integral localization]\label{lem:localization}
Suppose \(n=p^a\) and a quota-downset complex \(X\) has sole reduced homology \(G\), finite, in degree \(i\). Identify slots with the elementary abelian group \(E=\F_p^a\), acting by regular translation. Let \(c_\ell\in H^2(E;\Z)\) be the connecting class of \(\ell\in H^1(E;\F_p)\) for multiplication by \(p\) on \(\Z\), and let \(D_\Z\) be their product over representatives of all projective lines in \(E^\vee\). Then
\[
 H^\bullet(E;G^\vee)[D_\Z^{-1}]=0,\qquad
 G^\vee=\operatorname{Hom}(G,\Q/\Z).
\]
\end{lemma}
\begin{proof}
The alternating rational chain trace of an \(n\)-cycle is zero by rational acyclicity. Only the empty face and retained monochromatic full facets are fixed setwise. Their alternating trace contributions are \(-1\) and \(1\), respectively (the orientation sign cancels the top chain-degree sign). Thus there is exactly one full monochromatic simplex \(\Delta\). Relative cellular chains for \((X,\Delta)\) compute the reduced homology equivariantly. Each face outside \(\Delta\) has proper stabilizer \(H<E\), since a word fixed by all regular translations is constant. The relative cochains are sums of induced orientation modules from such \(H\).

For every proper \(H\), some covector vanishes on \(H\), and therefore \(D_\Z|_H=0\). Shapiro's lemma and compatibility of cup products with restriction imply that \(D_\Z\) annihilates the group cohomology of every relative cochain lattice. The cell-first spectral sequence for group hypercohomology thus has zero localized page and zero localized abutment; its vertical degree is bounded. The cohomology-first spectral sequence has exactly one row by universal coefficients:
\(H^{i+1}(X,\Delta;\Z)=\operatorname{Ext}^1_\Z(G,\Z)=G^\vee\) naturally. Its localized abutment is the claimed group cohomology up to degree shift.
\end{proof}

\begin{proposition}\label{prop:lowrank}
For \(a\ge2\), a nonzero \(p\)-primary component of generator rank one or two cannot occur. More generally, if \(E\) acts trivially on the two nonzero mod-\(p\) cohomology rows (each of dimension \(r\)), then
\[
 (p^a-1)/(p-1)\mid r.
\]
\end{proposition}
\begin{proof}
Over \(\F_p\) the same cell-first localization applies at the product \(D\) of all rational linear forms in the polynomial generators of group cohomology. The two cohomology rows are in degrees \(i,i+1\), by universal coefficients. For trivial actions they are free of rank \(r\) over \(H^\bullet(E;\F_p)\). The only possible differential is \(d_2\), an isomorphism after localization. For odd \(p\), quotient the exterior-generator ideal (preserved by the differential and its localized inverse); the determinant over the polynomial ring is homogeneous of ordinary degree \(r\). For \(p=2\) the cohomology is polynomial on generators of degree one, so the determinant has degree \(2r\). In either case it is a unit after inverting \(D\), hence a product of the rational hyperplane forms up to scalar. Naturality under the linear normalizer \(\operatorname{GL}_a(\F_p)\) gives equal exponents on all forms by unique factorization and transitivity. For \(p=2\) the number \(2^a-1\) is odd. This proves divisibility. For either mod-\(p\) row the kernel of the \(E\)-action is normalizer-invariant and hence zero or all of \(E\). In ranks one and two a faithful action is impossible since the \(p\)-part of \(|\operatorname{GL}_r(\F_p)|\) is at most \(p\). Consequently both actions are trivial and the nonzero ranks contradict the divisor bound.
\end{proof}

\begin{theorem}[Elementary prime-power restriction]\label{thm:rankvar}
If the full \(p\)-primary component is elementary of rank \(r>0\), its dual \(M\) has rank variety contained in the union of the \(\F_p\)-rational hyperplanes in \(\overline{\F}_p^a\). If its dimension is \(d\), then \(p^{a-d}\mid r\). When \(a=2\), necessarily \(r=p^2z+p(p+1)t\), \(z,t\ge0\).
\end{theorem}
\begin{proof}
The elementary dual is a direct summand of \(G^\vee\). Lemma~\ref{lem:localization} reduces to mod-\(p\) cohomology on this summand: the integral connecting class becomes the degree-two Bockstein, or the square of a degree-one linear form in characteristic two. Its localization kills \(H^\bullet(E;M)\). After extension to \(k=\overline{\F}_p\) the same holds; using a composition series in the first variable with trivial simple factors gives vanishing of the localized self-Ext. Avrunin--Scott's rank-variety theorem \cite{AS} identifies its support with the shifted cyclic rank variety (up to Frobenius, which preserves the rational hyperplanes).

For generators \(g_j\) of \(E\), the shifted cyclic restriction is the action of \(\sum_j x_j(g_j-1)\) on \(M_k\), over \(k[z]/(z^p)\). The nonfree locus is the variety. A generic linear subspace of dimension \(a-d\) meets the homogeneous support only at zero, by the projective dimension count. The corresponding independent linear combinations of the \(g_j-1\) generate a truncated polynomial subalgebra of dimension \(p^{a-d}\), since an invertible linear change of all \(a\) generators is an algebra automorphism. Dade's criterion \cite{Dade} makes the module free over this subalgebra, giving divisibility.

For \(a=2\), decompose into indecomposable \(kE\)-modules. Each projective summand has dimension \(p^2\); each nonprojective indecomposable has connected projectivized support by Carlson \cite{Carlson}. Here that support is a nonempty subset of the \(p+1\) rational projective points, hence a single point. Such a summand has dimension divisible by \(p\), since restriction at a generic shifted direction is free. Twisting by the full affine normalizer permutes the isomorphism classes of summands with their multiplicities (Krull--Schmidt). Transitivity on the \(p+1\) lines makes the total dimension on each line the same multiple \(pt\). Summing establishes the claimed semigroup. This is necessity for actual boards, not a sufficient condition for arbitrary prime squares.
\end{proof}

For the rank-three calculations we need a concrete integral necessary test. On four slots \(E=V_4=\langle g,h\rangle\). If \(M=(G^\vee)_{(2)}\) has exponent \(2^\ell\), set \(A=g-1\), \(B=h-1\), \(N=1+g\), \(P=1+h\). The tensor product of the usual periodic resolutions of the two cyclic groups, with cup-product shifts \(t_1,t_2\) of degree two, folds after localization to the two parity maps
\begin{equation}\label{eq:folded}
 \begin{pmatrix}A&-t_2P\\ B&t_1N\end{pmatrix},
 \qquad
 \begin{pmatrix}t_1N&t_2P\\-B&A\end{pmatrix}.
\end{equation}
The coefficient ring is
\((\Z/2^\ell)[t_1,t_2,(t_1t_2(t_1+t_2))^{-1}]\);
each parity consists of two copies of \(M\) over that ring. Indeed the four possible parities of the two resolution indices give these four summands; incrementing an index by two is multiplication by \(t_j\), and the usual tensor differential supplies the negative sign. The compositions vanish by commutation, \(AN=BP=0\). The integral hyperplane product is exactly the product of the three indicated degree-two classes. Lemma~\ref{lem:localization} implies exactness.

A necessary specialization sets \(t_1=1\), \(t_2=\theta\) in the unramified ring
\(\mathcal O_\ell=(\Z/2^\ell)[\theta]/(\theta^3+\theta+1)\).
Both \(\theta,1+\theta\) are units. Exactness passes to this specialization by successively quotienting injective monic multiplications \(t_1-1,\ t_2^3+t_2+1\) on each cyclic coefficient summand (localization is exact); the resulting long exact sequences in cohomology justify the base change. We only use specialization as a necessary condition. Length below is logarithm of cardinality in base \(8\). For trivial action each cyclic factor of exponent \(2^e\) contributes length two to each parity cohomology: after exterior basis change the differential is \(2\) times contraction by the first coordinate, whose image has length \(e-1\) in each term of length \(2e\). Hence a trivial nonzero module fails exactness.

\section{Four-slot constructions}\label{sec:fourconstruct}

Write \(V=\Z^4\) on singleton slots and \(W=\Z^6\) on unordered pairs. On \(V\) put \(M_0=J_4-I_4\); on \(W\) put \(K e_T=e_{T^c}\), \(L=J_6-I_6-K\). All matrices below are actual normalized tensor projections after unit elimination.

\subsection{Natural and pair gadgets}

A profile such as \(A^3B\) denotes its count multiset, including every slot permutation. For a natural variable with group label \(A\), endpoints \(B,C\), use private distinct labels \(D,E,Q\), and retain
\[
 A^3B,\ A^2BD,\ Q^2BD,\ Q^2ED,\ Q^2EC.
\]
Omit equality profiles \(A^2B\beta,\ BD\beta^2,\ Q^2D\beta,\ Q^2E\beta\). Align each equality row to its auxiliary column by filling \(\beta\)'s with \(D,Q,E,C\), respectively. The auxiliary matrix is unit lower triangular; each row sees its own auxiliary and at most its predecessor. For root index \(q\) (the \(B\)-slot), there is one correction chain for each \(s\ne q\), with signs \(-,+,-,+\); the final \(C\)-slot is \(s\). Thus optional active rows \(A^3\beta,\ B\beta^3,\ C\beta^3\) see \(I,I,M_0\), respectively: the first two auxiliary contributions to the \(B\)-row cancel. Private labels prevent cross-talk in the last three pivot rows; the first pivot can hit another variable only with both the same \(A,B\). Choose group and endpoint alphabets disjoint and distinct \(B\)'s inside every shared group.

Similarly define pair variables with root \(A^2B^2\) and endpoints \(B,C\). The two gadget types are
\[
\begin{array}{c|l|l|c}
 &\text{retained auxiliaries}&\text{omitted equalities}&
 (A^2\beta^2,B^2\beta^2,C^2\beta^2)\\ \hline
 \mathrm P&A^2BD,\ C^2BD&A^2B\beta,\ BD\beta^2&(-K,I,2K)\\
 \mathrm L&ABC^2&AB\beta^2&(K,I,-L).
\end{array}
\]
Here \(D\) is private. In type P the two choices of a \(B\)-slot give negative first corrections and positive final corrections at the same complement \(C\)-pair, so the original \(K\) contribution becomes \(-K\). In type L choose one \(A\)-slot and one \(B\)-slot, giving four negative corrections at the pairs meeting the input pair in one element, precisely \(-L\). The row normalization, not an unsigned chain convention, is responsible for these integral unit pivots.

\begin{lemma}\label{lem:natural}
For integers \(\alpha,\delta\) and \(c=0,1\), a complete-lower-skeleton projection realizes the kernel and cokernel of \(cI+\delta M_0-\alpha M_0^2\). For a nonsingular such matrix the resulting quota complex is pure.
\end{lemma}
\begin{proof}
Use roots \(x_0,\dots,x_H,v\) with \(H=2(|\alpha|+|\delta|)+2\). Enforce \(x_j+x_{j+1}=0\) for successive \(j\), using group rows for even \(j\) and singleton input rows for odd \(j\) with distinct fresh labels. Give \(v\) inactive group, \(B=R_1,C=R_2\). The initial variable has \(B=R_2\) if \(c=1\) and inactive otherwise. Reserve the first pair from weighted outputs; for each of \(|\alpha|\) and \(|\delta|\) contributions assign a distinct remaining index with parity giving the indicated sign to output \(C=R_1\) or \(R_2\), respectively. All unused endpoints are fresh and inactive. Each repeated group has distinct input labels, so the preceding pivot proof applies; every intended shared active row adds its incidences and no private label occurs in a foreign variable. Eliminating the successive unit equations gives \(x_j=(-1)^jx_0\). The final two rows are \(v+\alpha M_0x_0=0\), \(M_0v+\delta M_0x_0+cx_0=0\). Eliminating \(v\) gives the result.
\end{proof}
For nonzero \(a,b\) with \(a\equiv b\pmod4\) and \(a\equiv0,1\pmod3\), take \(c\equiv a\pmod3\) in \(\{0,1\}\), \(\alpha=(4c-3b-a)/12\), \(\delta=c-\alpha-b\). Then the matrix is \(bI+eJ_4\) with \(e=(a-b)/4\), and its Smith factors are
\[
 d,\ |b|,\ |b|,\ |ab|/d,\qquad d=\gcd(b,e)>0.
\]
Indeed for \(q\le3\) all minors of order \(q\) are divisible by \(b^{q-1}d\) using rank-one expansion; minors with \(q-1\) common indices give \(\pm b^{q-1}e\), and principal ones \(b^{q-1}(b+qe)\). The determinant is \(ab^3\). For an arbitrary odd \(t\) choose \(a=\pm t\equiv0,1\bmod3\), \(b=\pm1\equiv a\bmod4\). For equal \(a=b=(-1)^u2^u\) we get \((\Z/2^u)^4\); for \(a=-2,b=2\) we get \((2,2,4)\) as the nonunit factors. Choosing \(a=(-1)^k2^k,b=(-1)^k4\) for \(k>2\) gives \((4,4,2^{k+2})\).

A chain of \(u\) type P pair variables with private group labels, input \(R_{i+1}\) and output \(R_i\) for distinct endpoints \(R_1,\ldots,R_{u+1}\), activates \(R_1^2\beta^2,\ldots,R_u^2\beta^2\) only. Its diagonal is \(2K\), subdiagonal \(I\); unit elimination gives \((2K)^u\), realizing \((\Z/2^u)^6\). These blocks and the arbitrary odd cyclic blocks prove sufficiency in the elementary classification; Theorem~\ref{thm:rankvar} gives necessity.

\begin{lemma}[Pair association-scheme circuit]\label{lem:pair}
Let \(a,b,c\in\Z\), \(a\not\equiv2\pmod4\). For every \(s\ge0\), the matrix \((2K)^s(aI+bK+cL)\) has a literal quota projection realization on four slots.
\end{lemma}
\begin{proof}
Negate all three coefficients if necessary to have \(\epsilon=a\bmod4\in\{0,1\}\). Put \(\alpha=(\epsilon-a)/4\), \(d=b\bmod2\in\{0,1\}\), \(\delta=(b+d)/2\). Use pair variables \(x_0,\ldots,x_H,v\), \(H=2(|\alpha|+|\delta|+|c|+3)\). Consecutive equality rows alternate fresh group and input labels starting with group. Members of each group pair have common type, so the coefficient is \(-K\) or \(K\) on both, giving \(x_{j+1}=-x_j\). Give \(x_0\) input \(R_2\) if \(\epsilon=1\), and \(x_H\) group \(R_2\) if \(d=1\), otherwise inactive; \(x_H,v\) are type P and \(v\) has private group, input \(R_1\), output \(R_2\). Reserve first and last group pairs as type P without weighted outputs. Assign a distinct spare group pair per occurrence of \(\alpha,\delta,c\): use type P for the first two, choosing one member's output \(R_1,R_2\) with the required parity; use type L for \(c\), output \(R_2\) with parity accounting for \(-L\). Other outputs inactive and globally private.

All group/input unordered pairs are distinct. The only possible common group/endpoint label is \(R_2\) on \(x_H\). A foreign type P first pivot needs its exact repeated group and input or repeated output equal to that group; the latter forces \(R_2\) and the input label of the reserved last pair, neither of whose outputs is \(R_2\). Second pivots need their private label. A type L pivot needs its own unordered group/input pair. Foreign auxiliary pairs involving an output cannot contain a group except \(R_2\), or share the group and supply an output equal to the input. The first possibility is the same reserved last pair; the second could use only \(R_1,R_2\) as shared output and input, but their input groups (the first reserved pair and the private group of \(v\)) have no such foreign output. All other output labels are private and distinct from inputs. Hence every auxiliary pivot is exactly the stated unit chain. Elimination leaves
\[
 v+\alpha(2K)x_0=0,\qquad
 (2K)v+(\delta(2K)+\epsilon I-dK+cL)x_0=0.
\]
Substitute \(v\), using \((2K)^2=4I\). To append scaling use \(s\) type P variables with private groups, the first input \(R_2\), following inputs equal to preceding outputs, and new distinct active outputs. Identity pivots give multiplication by \((2K)^s\); private labels ensure no new foreign pivot. This proves the literal realization.
\end{proof}

Put \(A_0=a+b+4c,\ B_0=a+b-2c,\ C_0=a-b\), assumed nonzero. On each complementary pair choose the primitive integral basis \((e_T+e_{T^c},e_{T^c})\). The unscaled matrix becomes
\[
 \begin{pmatrix}B_0 I_3+2cJ_3&(b-c)I_3+cJ_3\\0&C_0I_3\end{pmatrix}.
\]
Since \(3\) is a 2-local unit, the constants and sum-zero pair-index lattices split, giving one block
\(\left(\begin{smallmatrix} A_0&b+2c\\0&C_0\end{smallmatrix}\right)\)
and two copies with \(B_0,b-c\) in the top row. Thus the exact local Smith exponents are the minimum entry valuation and the determinant valuation minus that minimum in each block. Scaling adds \(s\) to each. In particular for \(u,v\ge3\) take signed powers \(A_0=\pm2^{v-1},B_0=\pm2^{u-1}\) congruent modulo 3 and \(C_0=2\). Let \(c=(A_0-B_0)/6\), \(S=(A_0+2B_0)/3\), \(a=(S+C_0)/2,b=(S-C_0)/2\). These are integers, \(c\) even and \(a,b\) odd. Both off-diagonal expressions equal \((A_0-C_0)/2\) or \((B_0-C_0)/2\), hence odd. The three nonunit factors are exactly \(2^v,2^u,2^u\), and the determinant \(A_0B_0^2C_0^3\) is a pure 2-power up to sign. This proves all repeated-exponent triples with exponents at least three. A rank-five example is \(A_0=-2,B_0=4,C_0=4\), so \(c=-1,S=2,a=3,b=-1\); the local exponents are \(0,3,2,2,2,2\) with total rank five. (Equivalently use any admissible parameters in the lemma yielding five positive exponents.) Its determinant has no odd divisors.

\subsection{Mixed matrices for the small repeated exponent}

Set \(B:V\to W\), \(B_{T,i}=\mathbf1_{i\in T}\), and \(A_*=2I_4-J_4\). We first construct the matrix
\[
 F_0=\begin{pmatrix}A_*&-B^TK\\ KB&I+K\end{pmatrix}.
\]
Use eleven nonbaseline labels \(A,R,D,T,F,P,Q,E,U,V',C\); the following table specifies the complete retained nonbaseline profile list, grouped by the root and its auxiliaries, and the omitted equality profiles:
\[
\begin{array}{c|l|l}
 \text{root}&\text{retained auxiliaries}&\text{omitted equalities}\\\hline
 A^3R&\text{none}&\text{none}\\
 A^3D&A^2DP,\ Q^2DP,\ Q^2EP,\ Q^2ER&
 A^2D\beta,\ DP\beta^2,\ Q^2P\beta,\ Q^2E\beta\\
 A^2T^2&AT^2R&AT^2\beta\\
 F^2T^2&FTU^2&FT\beta^2\\
 F^2A^2&F^2AV',\ C^2AV'&F^2A\beta,\ AV'\beta^2
\end{array}
\]
The remaining omitted rows are \(A^3\beta,\ T^2\beta^2,\ F^2\beta^2,\ R\beta^3,\ A^2\beta^2\). Write the root variables in the displayed order \(x,y,z_1,z_2,z_3\). The first natural gadget gives \(M_0 y\) at \(R\beta^3\) and its original \(KB y\) at \(A^2\beta^2\) is canceled by its first auxiliary. The mixed root \(z_1\) contributes \(K\) at \(A^2\beta^2\). Its single mixed auxiliary has correction \(-1\) for each of the two ways to place the remaining \(A\)-slot, so the \(T\)-pair row changes from \(I\) to \(-I\), and the singleton \(R\)-row receives \(-B^TK\). The other pair gadgets are types L and P. The equality rows require private labels or the explicit pairs \(A^2D, AT^2,FT,F^2A\), present only in their intended root/auxiliaries. In the five active rows the prescribed incidences exhaust all the repeated labels or singleton \(R\), so there are no other entries. This yields exactly
\[
 x+y=0,\quad -z_1+z_2=0,\quad Kz_2-Kz_3=0,
 \quad x+M_0y-B^TKz_1=0,\quad KBx+Kz_1+z_3=0.
\]
Substitution leaves \(F_0\). There are 26 root rows and 96 auxiliary unit pivots; this is a \(122\times122\) literal projection with twelve colors including the baseline.

The identities \(A_*^2=4I\), \(B^TB=2I+J_4\), \(BB^T=2I+L\), \(KB=J_{6\times4}-B\) give the Schur complement \(S=I-L/2\). On constants, complement-antisymmetric pairs, and complement-symmetric sum-zero pairs (dimensions \(1,3,2\)), its eigenvalues are \(-1,1,2\). Hence \(\det F_0=64\). Direct block inversion gives
\[
 4F_0^{-1}=\begin{pmatrix}
 J_4&-A_*B^T\\ BA_*&3I-K-J_6
 \end{pmatrix},
\]
so the exponent is at most 4. In the mod-2 kernel, summing complementary coordinates of the bottom equation forces \(\sum_i x_i=0\). Each complementary pair sum of \(z\) equals the sum of the \(x_i\) on the corresponding pair. Differences between singleton top equations then force \(x\) constant, leaving \(z_T=z_{T^c}\) and one constraint on the three complement-orbit values. Thus nullity is three, and \(F_0\) has exactly three nonunit factors, all 4.

For \(u\ge3\), choose the sign \(h=\pm2^{u-1}\equiv2\pmod6\); let \(k=(1+h)/3,\ c=(2-h)/6\), so \(k\equiv3\pmod4\) and \(c\) is odd. The required matrix for the remaining family is
\[
 F_u=\begin{pmatrix}
 A_*&-B^TK\\ KB&k(I+K)+cL
 \end{pmatrix}.
\]
Use the first three roots and their auxiliaries in the table (omit the last two roots), activating the natural rows and \(T^2\beta^2,A^2\beta^2\). Their partial contributions to these pair rows are \(-z\) and \(KBx+Kz\). Append pair variables \(w_0,\dots,w_H,v\) with \(H=2N+5\), where
\(\alpha=(-1-k)/4,\ \delta=(k-1)/2,\ N=|\alpha|+|\delta|+|c|\).
As in Lemma~\ref{lem:pair}, adjacent equalities alternate fresh group and input rows, members of each group pair share type, \(w_0\) has input \(T\), \(w_H\) input \(A\), and \(v\) has private group, input \(R_0\) fresh, output \(A\). First and last group pairs are reserved type P. Assign a spare pair per occurrence of \(\alpha,\delta,c\), using output \(R_0\) for type P \(\alpha\), output \(A\) for type P \(\delta\) and type L \(c\), with parity chosen for their signed incidences. All remaining outputs private. The collision argument of Lemma~\ref{lem:pair} applies here with the input \(A\) in the reserved last pair and \(R_0\) in the private group of \(v\). The only new root containing \(T\) is \(w_0\); no new auxiliary repeats \(T\) and no new group or private label occurs in old roots. Thus the old mixed pivot \(AT^2\beta\) and all old natural pivots remain exclusive. There is no new coefficient at either natural row. The resulting equations give \(w_j=(-1)^j z\), \(v+\alpha(2K)z=0\), and pair coefficient
\(-I+K+2\delta K+cL-4\alpha I=k(I+K)+cL\), as claimed.

The Schur complement now has eigenvalues \(-1,1,h\) on the same three subspaces, so \(\det F_u=16h^2\). Its inverse is
\[
 S^{-1}=\tfrac{1+1/h}{2}I+\tfrac{1/h-1}{2}K-\tfrac{1+1/h}{6}J_6,\quad
 F_u^{-1}=\begin{pmatrix}J_4/4&-A_*B^T/4\\ BA_*/4&S^{-1}\end{pmatrix}.
\]
This follows using \(S^{-1}KB=-B\) and \(B^TK B=2J_4-2I_4\). Thus \(2^uF_u^{-1}\) is integral (all denominators divide a power of 2 in the actual inverse). Its reduction vanishes outside the bottom block, where it is \(L\bmod2\), of rank two: on the three complement-pair sums it acts by \(J_3+I_3\). Exactly two Smith exponents equal \(u\), and none is larger. Modulo 2, the bottom equation forces \(KBx\) constant, so \(x\) is constant and \(\sum z=0\). The top equation is \(B^TKz=0\), of rank three, and \(\sum z\) is independent of its row span since no slot vector has pair sum 1 on every pair. Nullity is three. The determinant length \(2u+2\) forces the last exponent to be 2. Hence this family realizes \((2,u,u)\).

The positive triples in Theorem~\ref{thm:four} have now all been obtained. Rank three, rank four and the rank-five example in Lemma~\ref{lem:pair} generate all numerical ranks \(r\ge3\) by direct sums. Arbitrary odd summands glue by the natural cyclic construction.

\section{Excluding the remaining rank-three groups}\label{sec:fournegative}

In order to exclude groups even with lower omissions, apply the necessary integral localization to the actual dual primary module. For a finite abelian 2-group, endomorphism entries in row \(i\) modulo \(2^{e_i}\) and column \(j\) are divisible by \(2^{\max(e_i-e_j,0)}\). If equal-exponent classes have multiplicities \(m_e\), its automorphism group maps onto \(\prod_e\operatorname{GL}_{m_e}(\F_2)\) with 2-group kernel: the admissible lifts with fixed diagonal residue blocks have a power of two choices and invertibility is equivalent to invertibility of all those blocks by Nakayama. If exponents are distinct the automorphism group is a 2-group. Every \(S_4\)-action then kills its 3-cycles and hence \(A_4\), so \(E=V_4\) acts trivially, contrary to \eqref{eq:folded}. This proves the claimed all-rank obstruction.

For rank three with repeated exponent \(u\) and singleton \(v\ne u\), the action on the repeated residue block gives a homomorphism to \(\operatorname{GL}_2(\F_2)\cong S_3\). Its restriction to \(E\) cannot be faithful, and its kernel is invariant under the order-three conjugation permuting the nonzero elements of \(E\), so the restriction is trivial. If the 3-cycle also acts trivially on that block, it acts through a 2-group kernel and is killed, which again kills \(E\). Thus an order-three element \(\tau\) acts irreducibly on the repeated block. The idempotent \((1+\tau+\tau^2)/3\) splits the module as the fixed singleton and the two-dimensional norm-zero summand, with exponents determined by its induced ranks on
\(M[2^e]/(M[2^{e-1}]+2M[2^{e+1}])\).
Choosing a vector and its \(\tau\)-translate on the latter gives
\[
 S=(\Z/2^u)^2,\quad R=\Z/2^v,\qquad
 \tau|_S=J_*=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\quad\tau|_R=1.
\]
The translation generators satisfy \(g_2=\tau g_1\tau^{-1}\), \(g_3=\tau^2g_1\tau^{-2}=g_1g_2\). The block on \(S\) is identity modulo 2. A reflection \(\sigma\) inverting \(\tau\) and swapping \(g_1,g_2\) has to preserve \(S,R\), because these are the norm-zero and fixed summands. This normalization exhausts all full \(S_4\)-actions.

\subsection{Repeated exponent one}

Take \(u=1,v\ge2,q=2^{v-1}\). The translations must have form
\(g_i=\left(\begin{smallmatrix}I_2&b_i\\qc_i&a\end{smallmatrix}\right)\), where \(b_i,c_i\) in \(\F_2^2\) and its dual are conjugate cyclically and \(a\) is odd. From the involution and product equations,
\(a^2+qc_1b_1=1,\ a^2+qc_1b_2=a\).
It follows that \(a=1+qc_1(b_2-b_1)\), \(a^2=1\), \(c_1b_1=0\). If either orbit of off-diagonals is zero, the module is an extension of trivial rank-two and rank-one modules. Exact middle specialization would identify endpoint cohomologies in opposite parities, impossible by their respective lengths four and two.

If both are nonzero, \(b_1,b_2\) form a basis, with \(c_1b_2=c_2b_1=1\), \(c_1b_1=c_2b_2=0\). On the specialized ring the action is therefore
\[
\begin{split}
g_1(x,y,z)&=(x+\bar z,y,(1+q)z+qy),\\
g_2(x,y,z)&=(x,y+\bar z,(1+q)z+qx),
\end{split}
\]
with \(x,y\in\F_8,\ z\in\mathcal O_v\), bars indicating reduction. For \(v\ge3\), the even kernel on two copies \((x,y,z),(X,Y,Z)\) forces \(z,Z\) even and
\[
 qy-\theta(2Z+qX)=0,\qquad qx+2Z+qY=0.
\]
Thus \(Z\) ranges over \(2^{v-2}\mathcal O_v\) (length two), \(z\) over even elements (length \(v-1\)), \(X,Y\) freely (length two), and \(x,y\) are forced. For the odd kernel the corresponding equations are
\(2(z+\theta Z)+q(y+\bar\theta X)=0,\ q(-x+Y)=0\);
choose \(Z\) even and \(z+\theta Z\in2^{v-2}\mathcal O_v\), and \(X,Y\) freely. Each kernel has length \(v+3\), and each image length \(v+1\) in a term of length \(2v+4\). Their image length sum is too small for exactness. This excludes every \(v\ge3\), leaving the actual positive \((1,1,2)\).

\subsection{Singleton exponent one}

Let \(v=1,u\ge4,q=2^{u-1}\), with translations now
\(g_i=\left(\begin{smallmatrix}U_i&qb_i\\c_i&1\end{smallmatrix}\right)\),
\(U_i\equiv I\bmod2\). Off-diagonal orbits are additive over \(\F_2\) by the product equation. Write \(U_i=I+2A_i\). Modulo 8 the squares and commutation imply the \(A_i\bmod2\) are commuting idempotents; their joint characters are permuted by \(\tau\). Since the dimension is two and the three nonzero characters must have equal multiplicity, they all vanish. Thus \(U_i\equiv I\bmod4\). Iterating the involution congruence modulo \(2^{j+2}\) for \(U_i=I+2^jA_i\), \(2\le j\le u-3\), gives \(U_i\equiv I\bmod2^{u-2}\). At this last exponent, squaring gives \(A_i\bmod2=b_ic_i\), while the product mod \(2^{u-1}\) makes \(A_3=A_1+A_2\bmod2\). Hence \(b_1c_2+b_2c_1=0\). If both off-diagonal orbits were nonzero the \(b_i\)'s for \(i=1,2\) would be independent and their dual basis gives \(c_1=c_2=0\), impossible. One orbit therefore vanishes, and \(U_i=I+qT_i\) with \(T_3=T_1+T_2\). This exhibits an equivariant extension of \(S\) and \(R\) with \(R\) trivial.

If all \(T_i=0\), unequal trivial-module cohomology lengths again contradict exactness. Otherwise the map from \(E\) to \(\operatorname{End}(\F_2^2)\) is injective by irreducible order-three conjugation. The determinant polynomial of \(xT_1+yT_2\) cannot vanish identically: if so, two independent rank-one matrices with rank-one sum must have common image or common kernel (write them as outer products). That common line would be invariant under \(\tau\), contradicting its irreducibility. Thus \(T_1+\theta T_2\) is invertible over \(\F_8\).

For completeness, near-identity action \(g_i=I+qT_i\) on the homocyclic \(S\) has exact specialized fold whenever this pencil is invertible. In the exterior description of the tensor resolution, the differential is the sum of wedge terms \(qT_i\) and contraction terms \(t_i(2I+qT_i)\). Change exterior basis so the ordinary contraction is only in the first generator; with and without that generator the total fold is
\(\left(\begin{smallmatrix}qB'&2K'\\qC'&-qB'\end{smallmatrix}\right)\),
where \(K'\equiv I\bmod2\) is invertible and \(C'\) is the invertible residue pencil on the remaining exterior factor. A cycle \((z,w)\) has
\(w=-2^{u-2}K'^{-1}B'z+q y\), \(\overline{C'}\bar z=0\), so \(z=2z'\), \(w=qw'\). Solve for a preimage by
\(w_0=K'^{-1}(z'-2^{u-2}B'z_0)\),
\(\bar z_0=\overline{C'}^{-1}(\bar w'+\overline{B'}\bar w_0)\);
the first residue does not depend on \(z_0\), so these equations are solvable. Both parities are exact. But \(R\) has nonzero cohomology and hence the middle extension cannot be exact. This excludes all \(u\ge4\).

\subsection{The four finite exhaustion cases}\label{sec:exhaustion}

Four cases remain:
\[(u,v)=(2,1),\ (3,1),\ (2,3),\ (2,4).\] These are fixed groups, not a cutoff extrapolated to all exponents. The normal form above permits the following entirely finite exact proof. Enumerate each \(U=I+2D\) with four entries of \(D\) modulo \(2^{u-1}\), all off-diagonal columns and rows allowed by their cyclic row divisibilities, and all odd singleton scalars \(a\bmod2^v\). Check \(g_1^2=I,\ g_1g_2=g_3\) with the fixed \(\tau\); these are the full \(E\rtimes C_3\) conditions. For each survivor evaluate the two matrices \eqref{eq:folded}, expanding multiplication by \(\theta\) by the integral companion matrix of \(\theta^3+\theta+1\). If \(D_e,D_o\) are these expanded matrices, their images in the finite parity lattices have bit lengths obtained from the cokernels of \([\,\operatorname{diag}(2^{f_j}),D_e\,]\) and its odd counterpart by integer Smith; \(f_j\) is the list \((u,u,v,u,u,v)\) each repeated three. Exactness requires the sum of image lengths \(6(2u+v)\). For those survivors enumerate every reflection \(\sigma=\operatorname{diag}(V,s)\) with \(V\) arbitrary \(2\times2\) modulo \(2^u\) and \(s\) odd modulo \(2^v\); check \(\sigma^2=1,\ \sigma\tau\sigma=\tau^{-1},\ \sigma g_1\sigma=g_2\). These check all extension conditions, since \(\sigma\) must preserve the fixed and norm-zero summands.

\[
\begin{array}{c|r|l|r|r}
 (u,v)&E\rtimes C_3&\text{image-length sum : count}&
 \text{exact}&\text{full-action exact}\\\hline
 (2,1)&28&12:1,\ 18:9,\ 24:18&0&0\\
 (3,1)&40&24:1,\ 36:33,\ 42:6&6&0\\
 (2,3)&112&24:1,\ 30:42,\ 36:57,\ 42:12&12&0\\
 (2,4)&136&30:1,\ 36:18,\ 42:105,\ 48:12&12&0
\end{array}
\]
The accompanying finite-action checkers reproduce the integer Smith computations and exhaustive relation tests. Thus all four groups are excluded by a necessary condition on every possible full slot action. Together with the elementary rank obstruction, the distinct-exponent obstruction, and the analytic families proved above, this covers every sorted rank-three exponent triple not in Theorem~\ref{thm:four}. Necessity does not assume the complete lower skeleton; sufficiency always uses it. The arguments of this section alone do not provide a general higher-rank invariant-list criterion; the arbitrary-rank decision theorem in Section~\ref{sec:h2-class} gives a separate complete existence criterion in degree two.

\section{Three-slot pure realization and the group-ring criterion}\label{sec:threefixed}

The corresponding result on three slots can be stated in terms of just the finite primary group. It provides a useful contrast with the numerical four-slot classifications.

\begin{theorem}\label{thm:threefixed}
A finite abelian group \(G\) has a pure realization on exactly three slots if and only if its 3-primary component \(M\) admits automorphisms \(s,t\) satisfying
\[
 s^3=t^2=1,\quad tst=s^{-1},\qquad
 \ker(s-1)=\operatorname{im}(1+s+s^2).
\]
Every positive case has a complete-lower-skeleton realization in degree one. There is no restriction on the prime-to-three component.
\end{theorem}

First we explain why arbitrary prime-to-three groups are available. On three slots a root \(A^2B\) with an auxiliary \(ABC\), pivot row \(AB\beta\), yields \(I,I,J_3-I_3\) in the optional rows \(A^2\beta,B\beta^2,C\beta^2\) after singleton row negation. Indeed for fixed \(B\)-slot two correction words have \(B\) in that slot and \(C\) once in each other slot. Use disjoint group and endpoint alphabets, distinct input labels within each group, and no output equal to an input within that group. The pivot matches only its own auxiliary and root. The alternating equality chain of Lemma~\ref{lem:natural} (first pair reserved from weighted outputs) gives \(p(J_3-I_3)\) for every \(p(z)=c+\delta z-\alpha z^2,\ c=0,1\). Given \(t_0\ge2\) prime to 3, start with \(p_0(z)=c+(t_0-c)z/2\), \(c=t_0\bmod2\). Choose \(\epsilon=\pm1\equiv t_0\bmod3\) and add \(kz(z-2)\) with \(k=(\epsilon-p_0(-1))/3\); this is integral and gives \(p(2)=t_0,\ p(-1)=\epsilon\). The primitive augmentation-zero sublattice is acted on by \(\epsilon\), the quotient by \(t_0\), so the entire cokernel is cyclic of order \(t_0\). Common-board gluing gives any prime-to-three part.

\begin{lemma}
Every square nonsingular regular-representation matrix over \(\Z[S_3]\) is realized by a three-slot quota projection (kernel and cokernel in degrees two and one).
\end{lemma}
\begin{proof}
Retain distinct-label triples as six-word variables and omit only the specified pair-plus-baseline rows after selectors. Fix an ordered triple for each variable and an ordered pair for each equation, with baseline in position three. Assignment permutations \(p\) send formal positions to physical slots. A pair equation adjacent to a triple at coordinates \(i,j\), remaining \(k\), has permutation block \(p\mapsto p\circ(i,j,k)\). An equality between two triples obtained by replacing a single coordinate has identical incidence blocks in their shared pair row; eliminating one variable gives the negative of the other in the common formal coordinate assignment.

For every matrix entry expand its signed integer group-ring coefficient into occurrences of \(\pm g\). Allocate a private target pair for each equation and a fresh root triple for each column. Form a comb, one node per occurrence of that column; each edge replaces one coordinate by a fresh private label. Never reuse the incoming port as outgoing. At each node reserve the third unused port for a leaf wire. Along a wire first replace the designated port, then both other coordinates once by fresh labels; order the latter replacements so the last is not coordinate \(i\) of the desired permutation \(g=(i,j,k)\). Then introduce the two target labels at \(i,j\) successively, inserting a fresh replacement in a coordinate distinct from the last and \(i\) if an extra sign change is needed. All active private shared pairs occur only at the two adjacent triples: a new private label has never appeared earlier; a pair can persist down an edge only at its matching port, and incoming ports are never reused. Target labels first appear in the final two steps, and a pair containing one target and one private label cannot match another wire. No other triple contains both target labels except intended leaves. Thus each private equation is exactly a unit equality; the terminal target equation has the required signed permutation block after elimination. There is one unit-pivot row for every nonroot variable orbit. The remaining matrix is exactly the prescribed regular matrix, and the selector long exact sequence proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threefixed}]
Necessity follows from Lemma~\ref{lem:localization} with \(E=C_3\): localization at the cyclic degree-two class makes cohomology equal to Tate cohomology by periodicity. The primary dual therefore has \(\widehat H^0(C_3;M)=0\), exactly the stated kernel/image equality, with the reflection relation supplied by the actual \(S_3\)-action. It suffices to use the abstract invariant factors of the dual, which equal those of \(G_{(3)}\). On a finite module the equality also implies \(\widehat H^{-1}=0\) by cardinalities, hence all Tate groups vanish.

For sufficiency let \(\Lambda_3=\Z_3[S_3]\) and take a finite free presentation surjection \(F=\Lambda_3^N\to M\), kernel the \(\Z_3\)-free lattice \(L\). The long exact Tate sequence makes \(L\) Tate-trivial for \(C_3\), and then \(L/3L\) also. Its Jordan blocks for \(s-1\) thus have length three, so it is free over \(\F_3[C_3]\); lifting a basis makes \(L\) free over \(\Z_3[C_3]\) by Nakayama and equal dimensions. It is projective over \(\Lambda_3\): a surjection onto \(L\) splits \(C_3\)-equivariantly and averaging over two cosets (2 is invertible) makes the splitting \(S_3\)-equivariant. The radical quotient of \(\Lambda_3\) is \(\F_3[C_2]\), since the normal \(C_3\) gives a nilpotent augmentation ideal modulo 3. Primitive projectives are \(P_\pm=\Lambda_3(1\pm t)/2\); their simple tops give a complete projective decomposition by lifting top generators, splitting, and Nakayama. Rationally \(L\otimes\Q_3=F\otimes\Q_3\). Trivial and sign representations occur once in their respective projectives and not in the other, so each projective multiplicity is \(N\). Thus \(L=\Lambda_3^N\), yielding a square injective matrix over \(\Lambda_3\).

We must integralize without introducing other primary torsion. Embed \(\Lambda=\Z[S_3]\) in \(O=\Z\oplus\Z\oplus M_2(\Z)\) via trivial, sign and the standard representation \(\rho\) on the sum-zero lattice. Schur inversion has coefficient at \(g\) equal to
\([a+\operatorname{sgn}(g)b+2\operatorname{tr}(\rho(g^{-1})C)]/6\)
for a rational triple \((a,b,C)\); hence \(6O\subset\Lambda\subset O\). In the three matrix components of the local presentation take Smith decompositions \(U_iD_iV_i\) with pure powers of 3 on \(D_i\). Normalize \(\det U_i\det V_i\) to its sign modulo 3 by a determinant-adjusting matrix congruent to identity mod 3 in each component, a unit of \(\Lambda_3\) by the conductor inclusion. Redistribute diagonal units commuting with \(D_i\) to make \(\det U_i=1,\det V_i=\pm1\) exactly. Fix \(h\) with \(3^hM=0\). Lift both changes of basis to integral unimodular matrices with the same determinant sign, equal to them modulo \(3^{h+2}\) and identity mod 2. Such lifts exist by CRT and elementary generation of \(\operatorname{SL}_d(\Z/m)\) in size \(d\ge2\); size one already has the required sign. The reconstructed integral tuple agrees with the normalized presentation mod 3 and identity mod 2, hence belongs to \(M_N(\Lambda)\) by the conductor and local intersection. The difference is in \(3^{h+2}O_3\subset3^{h+1}\Lambda_3\); since the normalized inverse times \(3^h\) is integral over \(\Lambda_3\), the difference is absorbed by a unit congruent to identity mod 3. The local cokernel is exactly \(M\). Each component determinant is a signed power of 3, and the regular determinant is their product with the standard determinant squared. Thus no other torsion prime appears. The group-ring realization lemma (using inversion to match the right regular convention if needed) and common-board gluing of the prime-to-three part prove the theorem.
\end{proof}

This is an effective criterion on a finite input group (enumerate its automorphisms) rather than a search through unbounded palettes. In particular elementary 3-primary rank must be a multiple of three by the length-three Jordan blocks, and multiples of three are realized by the common-base construction above. The theorem does not claim polynomial size of the expanded color lists. It is distinct from the three-\emph{color} polynomial-bit homology computation proved earlier, which allows arbitrary slot count and arbitrary lower skeleton.

%% file: h2-new.tex
\section{An exact four-slot criterion in degree two}\label{sec:h2-class}

We now characterize pure finite homology in degree two on four slots, with no restriction on the lower faces. Here pure in degree two means that all reduced integral homology except \(\Ht_2\) is zero, and \(\Ht_2\) is finite. We allow the zero group.

Let \(R=\Z[S_4]\), \(W=\Z^{\binom42}\), \(V=\Z^4\), and \(U=\Z^{4\cdot3}\) be the permutation lattices on regular assignments, unordered pairs, points, and ordered distinct pairs, respectively. All permutation actions in the presentation use the common sign twist of the original oriented chains. Put \(P_0=R\oplus W\oplus V\oplus U\).

\begin{theorem}[Four-slot orbit universality]\label{thm:orbit-universal-four}
For every ordinary permutation lattice \(P=R^a\oplus W^b\oplus V^c\oplus U^d\), where \(a,b,c,d\) are nonnegative integers, and every integral \(S_4\)-equivariant endomorphism \(F\) of \(P\), there is a four-slot quota downset with all proper faces retained and reduced homology
\[
 \Ht_3=\ker F,\qquad \Ht_2=\coker F,\qquad \Ht_i=0\quad(i\ne2,3).
\]
Conversely, every finite group purely realized in degree two on such a complete lower skeleton is the cokernel of a nonsingular integral equivariant endomorphism of an orbit sum of this form.
\end{theorem}

\begin{proof}[Projection convention and converse]
Use a nonempty palette and baseline \(\beta\). The complete join of four copies of the palette has top lattice with basis the products of four differences \(w_i-\beta\), with each \(w_i\ne\beta\). Its projection to missing full words \(v\), in the relative chain complex, has entry \((-1)^{\#\beta(v)}\) if \(w\) agrees with \(v\) at all nonbaseline positions, and zero otherwise. Multiply each row by this displayed sign. Every omitted nonbaseline full profile supplies unit selectors for its own word columns; remove them. Surviving columns are retained nonbaseline profiles and surviving rows are omitted profiles containing \(\beta\). Both are ordinary permutation lattices after the common sign twist. Integral unit elimination preserves kernel and cokernel, which give the indicated homology by the relative exact sequence.

The five possible orbit types \(R,U,W,V,T\), where \(T\) is the trivial lattice, correspond to multiplicity partitions \(1^4,2\,1^2,2^2,3\,1,4\). The matrix of their characters on these same cycle classes is
\[
 \begin{pmatrix}
 24&12&6&4&1\\0&2&2&2&1\\0&0&2&0&1\\0&0&0&1&1\\0&0&0&0&1
 \end{pmatrix}.
\]
It is invertible. If the projection is nonsingular, equal rational characters therefore force equal row and column multiplicities of each type. There is at most one \(T\) row (\(\beta^4\)); if present, there is exactly one \(T\) column, with unit coefficient in that row. Remove this pair equivariantly by Schur elimination. If absent there is no \(T\) column. This proves the converse. The following explicit circuit proves the other direction, including singular matrices.
\end{proof}

\subsection{Literal realization of arbitrary orbit matrices}
In this construction a profile denotes all of its slot assignments. A listed pivot is matched by filling the baseline positions of the omitted profile with the specified new labels. Its matching is a permutation matrix. As above, all other nonbaseline full profiles are omitted (and removed by selectors), all unlisted baseline full profiles retained, and all lower faces retained. Internal connectors are distinct from target labels; every label called private is fresh unless explicitly carried on a connector. Increasing an integer coefficient is allowed to increase the finite palette.

For any pair of permutation orbits, integral intertwiners are the integer spans of their orbital matrices: for each source assignment take the sum of the target assignments in one orbit of its stabilizer, and translate equivariantly. No division by an orbit size is used. On \(W\) put \(K e_T=e_{T^c}\) and \(L=J_6-I-K\); on \(V\) put \(M_0=J_4-I\). Set \(B_{T,i}=\one_{\{i\in T\}}\). The endomorphism rings of \(W,V\) have bases \((I,K,L)\) and \((I,M_0)\), with
\[
 K^2=I,\quad KL=L,\quad L^2=2L+4I+4K,\qquad M_0^2=2M_0+3I.
\]
Independently reduce the \(W,W\) block modulo the ideal \((2I,L)\), whose quotient is \(\F_2[\epsilon]/(\epsilon^2)\), \(\epsilon=I+K\). Ordinary unit pivots followed by pivots \(\epsilon\) give a diagonal matrix with entries \(1,\epsilon,0\): once there is no unit remaining all entries are zero or \(\epsilon\), so use row and column additions to clear the row and column of a nonzero entry. Additions, swaps and unit scales \(1,K\) lift to integral invertible operations. Extend them by identities on all other summands. Thus off-diagonal \(I,K\) coefficients in the \(W,W\) block are even. Similarly reduce the \(V,V\) block modulo \((M_0)\), with quotient \(\F_3\); ordinary elimination lifts using scalar additions, swaps and signs. Off-diagonal \(I\) coefficients are divisible by three, and diagonal \(I\) coefficients have residues zero or one. Both operations preserve kernel and cokernel; the other blocks remain unrestricted. We build this normalized matrix.

Reserve for each \(R\) target a unique triple of labels (row triple followed by one \(\beta\)); for each \(W\) target a distinct label \(T\) (row \(T^2\beta^2\)); for each \(V\) target a distinct label \(C\) (row \(C\beta^3\)); and for each \(U\) target unique labels \(A,B\) (row \(A^2B\beta\), marked slots \(B,\beta\) in order). These alphabets are disjoint.

\paragraph{Regular and ordered-pair copying.}
A regular root has four distinct labels in four formal coordinates. Replacing one coordinate by a fresh private label yields a child; omit the common three labels with one \(\beta\). Elimination of the child gives negative copy in the same formal assignment coordinates. A comb uses a different incoming, outgoing and output-leaf port at each node, so each signed occurrence of an orbital coefficient has its own leaf. A leaf flushes all four original labels, in an order beginning at its designated port and ending in a coordinate different from the first desired target coordinate. It then introduces the required target labels in distinct coordinates. One extra private replacement at a coordinate different from the previous and next coordinate adjusts parity if necessary. Neither consecutive replacements nor separate children use the same parent port.

An ordered-pair root \(A^2BC\) has three blocks, the repeated pair and the two marked singleton slots. Replacing one entire block by a new label gives a child, with the equality profile obtained by replacing that block with \(\beta\)'s. This is again a unit matching and negative copy. Use the same comb, now with three ports. Flush every block before introducing target labels. For prescribed first and last flush ports \(a,b\), if distinct and the third is \(c\), the sequences \(a,c,b\) and \(a,b,c,b\) have opposite parities and cover every block without consecutive repetition; if equal, the sequences \(a,b,c,a\) and \(a,b,c,b,a\) do so. Arrange first introduction to differ from the last flush. Thus all the indicated terminal maps allow either sign.

\paragraph{Regular emissions.}
A regular source maps to a regular target by placing its three target labels in any three prescribed formal coordinates. To map to a point, introduce its target singleton in the desired coordinate at the last replacement. To map to a pair, introduce two fresh terminal labels \(D,E\) in the complementary formal coordinates, omit \(DE\beta^2\), and retain \(DET^2\). The auxiliary coefficient is minus one for each assignment of the terminal regular word, giving exactly the negative of the orbital pair projection. To map to an ordered-pair target \(A^2B\beta\), introduce its marker \(B\) and a private marker \(C\) (the latter last) at the two desired marked coordinates, omit \(BC\beta^2\), and retain \(A^2BC\). Again the minus sign from matching is corrected by the leaf parity. These give all \(24,4,6,12\) orbital projections, respectively.

\paragraph{Pair paths and emitters.}
Use \(G^2I^2\) as root indexed by its \(I\)-pair; here \(I\) denotes a color, not the identity operator. The two ports are \(G^2\beta^2,I^2\beta^2\). The following table lists additional retained profiles and omitted equalities, and the port coefficients after elimination. Letters \(D,E\) are private, \(C\) is an output label (private if unused).
\[
\begin{array}{c|l|l|c}
 &\text{additional retained}&\text{omitted equalities}&(G,I)\ \text{ports}\\ \hline
 \mathrm P&G^2ID,\ C^2ID&G^2I\beta,\ ID\beta^2&(-K,I_6)\\
 \mathrm L&GIC^2&GI\beta^2&(K,I_6)\\
 \mathrm N&GI^2C&GI^2\beta&(K,-I_6)\\
 \mathrm P_2&G^2ID,\ GIDE&G^2I\beta,\ GID\beta&(-K,I_6)\\
 \mathrm P_1&G^2ID&G^2I\beta&(-K,I_6).
\end{array}
\]
Types P and L are the gadgets of Section~\ref{sec:fourconstruct}, emitting \(2K\) and \(-L\) at a pair row \(C^2\beta^2\). For N there are two negative corrections retaining the two \(I\) slots, so the input port becomes \(-I_6\), and the singleton row \(C\beta^3\) receives \(-B^TK\). The \(\mathrm P_2\) pivots first distinguish the two input positions and then the two complementary positions: the resulting regular assignment \(GIDE\) has coefficient \(+1\) for each of the four choices with slots \(I,D\) comprising the input pair. Attach a regular wire that first drops \(I\) (not the incoming missing-\(E\) port). This gives all regular outputs and, by the regular-to-ordered-pair merge, all ordered-pair outputs with one marked position inside and one outside the input pair. The \(\mathrm P_1\) pivot emits its ordered-pair auxiliary with coefficient \(-1\) for each of the two assignments of \(I,D\) within the input pair, its group port being \(K-2K=-K\). Attach an ordered-pair wire first dropping the repeated \(G\)-block. This emits both ordered markings of the input pair. For the complement pair twist by \(K\), as permitted below. These are all \(W\)-to-\(U\) orbit maps. In particular every assignment has the stated coefficient once, not its stabilizer order.

Arrange the variables for each \(W\) source along a path with separate, private labels at successive equality rows. A connector consumes either port of each of the two adjacent variables. Its coefficients are signed \(sK^\ell,tK^h\), where exponents are taken modulo two. If the current variable is \(\sigma K^k z\), with \(\sigma=\pm1\), the next is \(-st\sigma K^{k+\ell+h}z\). All states are reachable. Indeed, at P nodes define \(c=\sigma\) when the outgoing port is the group port and \(c=-\sigma\) otherwise. Same-port P-to-P moves flip the outgoing port and \(\sigma\), preserving \(c,k\); mixed-port moves preserve the outgoing port and \(\sigma\), flipping \(k\). A P-to-L-to-P route flips \(c\), as is seen by the displayed transition with L's ports \(K,I_6\). These moves reach every P state, then a final transition reaches any prescribed L, N, \(\mathrm P_1\) or \(\mathrm P_2\) state. Dummy interior P or L nodes may have private unused outputs.

If the diagonal block at this source is \(xI_6+yK+z'L\), use an initial P with input equal to its own target label when \(x\) is odd, otherwise inactive, and a terminal P in state \(+I_6\) with group equal to its own target when \(y\) is odd, otherwise inactive. Reserve both endpoints and their adjacent P nodes with private outputs. Together the endpoints contribute \(e I_6-dK\), \(e=x\bmod2,d=y\bmod2\). All remaining \(I_6,K\) coefficients are even, in every target. A P at state \(\pm K\) or \(\pm I_6\) emits respectively \(\pm2I_6\) or \(\pm2K\); L emits arbitrary signed copies of \(L\). N emits either of the two point maps \(-B^TK,-B^T\) after state adjustment. Use separate interior nodes for the required regular and ordered-pair emissions. Insert private transitions between outputs and before the terminal, obtaining its prescribed state. This realizes every \(W\)-source block.

\paragraph{Point paths and emitters.}
Use the natural root \(A^3B\) and the four successive matchings of Section~\ref{sec:fourconstruct}:
\[
 A^2BD,\ Q^2BD,\ Q^2ED,\ Q^2EC
 \quad\text{matched by}\quad
 A^2B\beta,\ BD\beta^2,\ Q^2D\beta,\ Q^2E\beta .
\]
The two ports \(A^3\beta,B\beta^3\) both give the identity. For a fixed incoming point \(q\), each \(s\ne q\) gives coefficients \(-,+,-,+\) in the four auxiliary words; the first two have \(B\) at \(q\), last two \(E\) at \(q\), first three \(D\) at \(s\), fourth \(C\) at \(s\). Thus \(C\beta^3\) receives \(M_0\). With \(Q\) a designated pair target or private connector, \(Q^2\beta^2\) receives \(KB\), since its three contributions are \(+,-,+\) on the complement of \(\{q,s\}\). For the noncomplemented incidence use a private connector \(X\) for \(Q\), with auxiliary P variable \(w\) having group equal to the intended pair target and input \(X\). The connector equation \(w+KBv=0\) gives the desired target contribution \(-Kw=Bv\).

For a regular output stop the chain after \(Q^2ED\), then omit \(QED\beta\) and retain \(QEDX\), with \(X\) private. The six resulting assignments with \(E\) at \(q\) have coefficient \(+1\). Attach a regular wire first dropping \(E\). This gives any regular orbital map by choosing the marked coordinate appropriately. For an ordered-pair output, stop instead after \(Q^2BD\); attach an ordered-pair wire first dropping \(B\). The original point and the chosen \(D\)-slot are the two marks in the emitted variables (one occurrence for every \(s\ne q\)). Output either ordering of these marks directly; alternatively split to regular and project onto the two unmarked slots, producing the single remaining orbital map in which the source point is unmarked. In that case the discarded \(D\)-slot is uniquely determined by the two desired output marks and \(q\), so again there is no multiplicity factor. Both truncated chains preserve the two original point ports: \(B\beta^3\) has the original coefficient and the cancelling \(-3,+3\) terms, and no subsequent auxiliary contains \(B\).

Arrange each \(V\) source in its own path of alternating group and input equalities with fresh connectors; every equality makes the successor the negative of the predecessor. Use its own target singleton at the first input if the diagonal \(I_4\) residue is one, otherwise an inactive private label. All other endpoint ports are either equality connectors or private. Reserve endpoints and their neighbors with unused outputs. Each remaining \(V,V\) block has the form \(3\alpha I_4+yM_0=\alpha M_0^2+(y-2\alpha)M_0\). Direct outputs supply \(M_0\); to obtain \(M_0^2\) give one node a private singleton output \(X\), and use a separate natural auxiliary variable with input \(X\) and output the desired target. The connector equation \(w+M_0v=0\) gives \(-M_0^2v\); adjust sign by parity. Likewise schedule the pair, regular and ordered-pair emissions above at distinct interior nodes. Dummy nodes give any requested sign. This constructs all point-source blocks.

\paragraph{Ordered-pair emissions.}
For a source \(A^2BC\) the stabilizer swaps its unmarked pair. With the block-copy comb above, the two ordered-pair orbital maps whose target marks equal both source marks are given directly by introducing the two target labels (repeated color and first marker) into the prescribed blocks. A point at a source mark is given by introducing the target singleton there last. A pair equal to the source unmarked pair is given by introducing its target repeated color on that block last. For the pair of both marked slots, flush to a private \(Q^2BD\) with its repeated block \(Q\) introduced last, omit \(Q^2\beta^2\), and retain \(Q^2T^2\); the auxiliary receives minus the desired map. Adjust parity.

All other targets have stabilizer intersecting that of the source trivially. For these use a regular split: flush to a private \(A^2BC\) with last replacement a singleton, omit \(ABC\beta\), and retain \(ABCD\) for a private \(D\). It distinguishes the two unmarked positions, giving negative duplication into its two regular assignments. Attach a regular wire first dropping \(B\); then use the regular projections described above. When the stabilizer intersection is trivial, these two assignments project to two distinct target assignments, exactly the required orbital sum. This handles all regular targets, the other ordered-pair targets, unmarked points, and mixed pairs. It also proves the claimed split used by point-to-ordered-pair emissions. Thus all \(12,7,3,4\) ordered-pair-source orbital maps to \(R,U,V,W\) have been supplied.

\paragraph{Absence of unwanted incidences.}
For clarity, we check the simultaneous use of the circuits, since independent realization of individual blocks would not suffice. A projection row matches a column precisely by containment of its prescribed labels with their prescribed multiplicities; it requires no conditions at baseline positions. In a regular wire a connector retains three blocks of its parent; only its designated child retains those three, since each sibling uses another port. The same holds for the two retained blocks of an ordered-pair connector. The child never reuses its incoming port; any later substitution loses a retained private label, never reintroduced. Fresh branches and target alphabets are disjoint, and the terminal introductions follow a full flush; hence only the scheduled terminal can meet its target triple, pair-plus-marker, pair, or singleton, apart from the explicit common output rows. The auxiliary ordered-pair merges use a private marker introduced last, the regular-to-pair merge uses two terminal private labels, and the marked-pair merge uses a private repeated block introduced last. Their pivot rows see their own terminal and matching auxiliary only. Earlier wire pivots retain a lost private label or both original marks (absent from the marked-pair merge). In the ordered-pair-to-regular split, last singleton flush rules out an earlier pivot retaining both marks; a pivot requiring the repeated color cannot meet the split auxiliary. Its outgoing wire drops a different port, so does not recreate the split pivot.

In a pair path every unordered port-label pair is unique; internal labels are shared only by the two adjacent nodes and never used as weighted outputs. Endpoints are reserved with unused outputs. A foreign weighted auxiliary with repeated output equal to a target group label \(G\) cannot also have the other label \(I\) of a pivot \(G^2I\beta\): \(I\) is private to the terminal connector and its reserved neighbor, which has no such output. For the separate P auxiliary in the point-to-pair construction, \(I\) is a dedicated private connector, used only in the point output and that auxiliary; the point output repeats \(I\), not \(G\). Type L requires both interior port labels; so does N. No other variable has both, or uses an interior label as output. The second P pivot includes its private \(D\); the second \(\mathrm P_2\) pivot retains \(I\), dropped immediately by the outgoing regular wire. The first \(\mathrm P_1\) descendant drops the repeated \(G\)-block, so cannot change its group port. A later singleton mark \(I\) does not match an old repeated pair row. In the auxiliary P used to obtain \(B\), its private labels cannot occur in another pair-path variable. The only other repeated target-pair labels occur in fresh regular/ordered-pair merges or the point \(Q\)-output, whose other labels do not occur in pair connectors. They cannot match a pair equality with another prescribed port.

For a point path the group alphabet is private and disjoint from all point-input, pair and regular target alphabets. The pivot \(A^2B\beta\) requires both the group and input labels; even roots sharing a group have distinct inputs. The pivot \(BD\beta^2\) requires the private \(D\), and after the first two auxiliaries the input \(B\) is dropped (also in the truncated ordered-pair and regular branches). The \(Q^2D\beta\) and \(Q^2E\beta\) pivots require the private \(D,E\), respectively. A regular split destroys the repeated block, and its three initial labels are private; it first drops \(E\), avoiding its incoming pivot. An ordered-pair descendant starts by dropping \(B\), so does not modify the port-cancellation calculation. The \(M_0^2\) connector is private and the auxiliary input does not match a pivot containing another group's private \(D,E\). Weighted \(Q\) may be a pair target but its remaining labels are private to the point node, or in the disjoint point-input alphabet. They cannot be labels of another pair-path pivot. Finally each \(\mathrm P_1\) or point-to-ordered-pair child keeps old labels only during its initial flush; its active connector belongs to its own branch and after the flush every private label is fresh. It uses no target label as a path connector.

These containment checks exhaust the private matching rows, including interactions of the four source families. In each active common row the only possible incidences are its prescribed ports, direct terminals and weighted emissions: retained roots use the target alphabets only at the declared endpoints, and auxiliaries involving target labels use only the declared terminal/output labels. Consequently private matching blocks are unit triangular in parent-before-descendant order. Equality connectors on the paths give signed permutation unit equations and the two weighted auxiliaries solve by identities. All substitutions are integral and leave precisely the normalized prescribed matrix on the original variables and target rows. This proves the constructive assertion of Theorem~\ref{thm:orbit-universal-four}; the zero orbit sum is realized by a single simplex.

\subsection{Elimination of arbitrary lower omissions}

We prove the necessary local presentation for a board with arbitrary lower omissions. Write \(\Z_2\) for the ring of 2-adic integers and \(G_{(2)}\) for the 2-primary part of a finite group \(G\). All modules in this subsection are over \(\Z_2\).

\begin{theorem}[Stable permutation presentation]\label{thm:lower-omission-four}
Suppose \(X\) is a four-slot quota downset pure in degree two with group \(G\). Then \(G_{(2)}\) is the cokernel of an injective \(S_4\)-equivariant endomorphism over \(\Z_2\) on a sum of the four ordinary orbit lattices \(R,W,V,U\).
\end{theorem}
\begin{proof}
Delete absent singleton colors from the palette, which removes no face. Let \(J\) be the complete join on the remaining palette. Rational augmented chains of \(X\) are exact. A 4-cycle fixes no proper nonempty face, and each fixed monochromatic full face has augmented alternating trace \(+1\), whereas the empty face has contribution \(-1\). There is therefore exactly one monochromatic full face; choose its color as \(\beta\).

Twist the oriented chain actions by the slot sign, equivalently orient a face by the ordered list of its empty slots (a uniform degree sign in the boundary has no effect). The normalized top and triangle actions are ordinary permutation actions; for edges the two empty slots carry the sign of their induced order permutation. Write
\[
 Q=C_3(J,X;\Z_2),\quad C_2=C_2(J,X;\Z_2),\quad C_1=C_1(J,X;\Z_2),
 \qquad d:Q\to C_2,\ \partial:C_2\to C_1.
\]
There are no relative vertices. By the relative sequence, \(\partial\) is onto, and \(d\) maps onto \(L_0=\ker\partial\), since \(\Ht_1(X)=0\). Put \(Z_0=\ker d\) and \(P=\Ht_3(J;\Z_2)\). The tensor difference basis of \(P\) is ordinary permutation in the twisted convention. Since \(\Ht_3(X)=0\), the same sequence gives
\[
 0\longrightarrow P\longrightarrow Z_0\longrightarrow G_{(2)}
 \longrightarrow0.
\]
We need a stabilized lift of \(L_0\) through \(d\). We establish invariant-surjectivity for precisely the stabilizers that occur in the needed permutation bases.

\paragraph{An involution calculation.}
If \(s^2=1\) and \(D\) is a signed permutation lattice, write \(N=1+s\). The quotients \(D^s/ND\) and \(\ker N/(1-s)D\) have \(\F_2\) bases the positive and negative fixed words respectively: exchanged pairs contribute zero to both. For an exact sequence \(0\to L\to A\overset{f}{\to}D\to0\) with \(A\) ordinary permutation there is an exact sequence
\begin{equation}\label{eq:tate-four}
0\to\ker N_D/(1-s)D\to L^s/NL
 \to\ker(A^s/NA\to D^s/ND)\to0 .
\end{equation}
For an anti-invariant \(a\in D\), lift to \(y\in A\); the first map sends \([a]\) to \([Ny]\). It is well-defined, and injectivity follows from \(\ker N_A=(1-s)A\). For surjectivity on the right, a fixed \(y\in A\) whose image is a norm can be modified by the norm of a lift to lie in \(L\). The kernel then has the asserted connecting description. In practice for \(l\in L^s\) with zero positive-fixed residues in \(A\), take \(l=Ny\) using half its even fixed coefficients and one representative from each exchanged pair, and read the negative-fixed coefficients of \(f(y)\) modulo two. For a surjection from an ordinary permutation lattice to \(L\), it suffices to obtain all classes in \(L^s/NL\) from fixed source generators, since the remaining norms lift by surjectivity.

\paragraph{A transposition.}
Let \(h=(12)\), leaving singleton slots \(3,4\). The positive fixed basis words of \(C_1\) are missing \(AA\) edges on \(1,2\), the negative fixed ones missing \(BC\) edges on \(3,4\); other words form exchanged pairs. First \(\partial:C_2^h\to C_1^h\) is onto. Invariant exchanged sums lift by norms. A positive fixed missing \(AA\) edge is a boundary term of the missing, \(h\)-fixed triangle \(AAA\) on \(1,2,3\) (missing by downward closure). Choose its sign, and subtract the norm of an arbitrary preimage of one of its other exchanged boundary terms, if these are missing. This gives a fixed lift of the desired edge.

Next \(d:Q^h\to L_0^h\) is onto. The geometric fixed sets of \(h\) are simplicial complexes on three blocks, the swapped pair and the singleton slots. Indeed equality of barycentric coordinates on a swapped orbit identifies a fixed face with a simplex on the blocks it contains. The ambient \(J^h\) is a three-fold join. The retained color adjacency graph, with edges the retained color profiles (loops allowed), is connected by projecting paths in \(X\), and has the loop \(\beta\beta\). Its bipartite doubling on slots \(3,4\) is connected: the parity of any path can be changed by walking to the loop and back. Every additional block vertex \(A\) (retained \(AA\)) attaches to this bipartite graph by a retained triangle \(AAB\) for some color \(B\). Otherwise no retained triangle contains an \(AA\) edge at any position; the 3-edge circuit among three distinct \(A\)-vertices would then give a nonzero rational 1-cycle not a boundary, a contradiction. Thus \(X^h\) is connected.

Consequently \(H_1(J^h,X^h;\F_2)=0\). Its relative vertices are missing \(AA\) block vertices; relative edges are missing block-singleton edges (positive fixed missing triangles of \(C_2\)) and missing singleton-pair edges \(BC\) (negative fixed \(C_1\)). Its relative 1-cycles are precisely a pair \((c,b)\), where \(c\) lies in the kernel of the mod-two incidence from positive fixed triangles to positive fixed edges, and \(b\) is arbitrary on the negative fixed edges. A missing fixed-complex triangle corresponds to a missing \(h\)-fixed full facet \(AABC\). Its boundary in \(Q\to C_2\) has positive fixed residues the two relevant block-singleton edges, and one exchanged pair of triangles containing the singleton pair \(BC\) when it is missing. For a combination with zero fixed-triangle residues, write its invariant original boundary as \(Ny\) by the procedure following \eqref{eq:tate-four}. The negative-fixed coefficient of \(\partial y\) at \(BC\) is precisely the number of these missing fixed-complex triangle boundaries that contain \(BC\), modulo two: a fixed original triangle contains both swapped slots and cannot contain \(BC\), while one representative of the exchanged pair contains it once. Signs do not affect the bits.

Every pair \((c,0)\), and every \((0,b)\), is a relative fixed-complex triangle boundary by the vanishing just proved. Their original boundaries span the right-hand quotient and the connecting kernel of \eqref{eq:tate-four}, respectively, with \(A=C_2,D=C_1,L=L_0\). Norm lifting through \(d\) gives the desired surjectivity.

\paragraph{Two disjoint transpositions.}
Put \(k=(34)\) and \(K_0=\langle h,k\rangle\). We have exact \(0\to L_0^h\to C_2^h\to C_1^h\to0\). Under \(k\), \(Q^h,C_2^h\) are ordinary permutation (with \(h\)-orbit-sum bases) and \(C_1^h\) is signed permutation. Its only \(k\)-fixed basis words are negative: missing edges \(AC\) on the \(h\)-pair, represented by the single word if \(A=C\), or its \(h\)-orbit sum otherwise. Denote these bits by \(\zeta_{AC}\), indexed by missing unordered color edges including repetitions. Edges on the \(k\)-pair were negative fixed under \(h\) and so absent in \(C_1^h\); crossing edges are exchanged under \(k\). The positive fixed words of \(C_2^h\) are the missing \(AB^2\) triangles with \(B^2\) on the \(k\)-pair, represented by the \(h\)-orbit sum. The \(k\)-fixed words of \(Q^h\) are missing facets \(A^2B^2\) on the two pairs, and \(h\)-orbit sums of missing facets \(ACB^2\), \(A\ne C\).

In \eqref{eq:tate-four} for this \(k\)-sequence, the projection of \(A^2B^2\) onto the positive bits is the single bit \(AB^2\) if missing (otherwise zero); its contribution to the connecting-coordinate calculation is \(\zeta_{AA}\) if that edge is missing. For \(ACB^2\) the positive projection is the two missing bits \(AB^2,CB^2\), and the connecting contribution is \(\zeta_{AC}\) if present. To verify these statements, deleting an \(h\)-slot gives the fixed triangle orbit sums, while deleting a \(k\)-slot gives an exchanged pair of \(h\)-orbit sums. One representative of this pair has \(AC\) in its boundary once, as a single invariant edge generator (for distinct \(A,C\) its two constituent assignments form that generator, not twice it). Half the even fixed-triangle coefficients cannot contribute to a negative-fixed edge. Thus, for any combination with zero positive residues, the connecting class is the sum of the stated edge bits. This is the norm calculation in \eqref{eq:tate-four}, not an assumed splitting of its extension.

Every positive bit \(AB^2\) has a lift from missing \(A^2B^2\), by downward closure. To isolate the connecting bits, use \(B=\beta\). If \(AA\) is missing and \(A\beta^2\) retained, the full \(A^2\beta^2\) is missing and has zero positive projection; it isolates \(\zeta_{AA}\). Define \(v_A=\zeta_{AA}\) if both \(AA\) and \(A\beta^2\) are missing, and zero otherwise. In particular \(v_\beta=0\). For any retained distinct color edge \(AC\), if both \(A\beta^2,C\beta^2\) are retained then \(v_A=v_C=0\). Otherwise \(AC\beta^2\) is missing; take its \(h\)-orbit sum and subtract \(A^2\beta^2\) or \(C^2\beta^2\) whenever the respective positive bit is missing. The subtractands are missing by downward closure. The resulting zero-positive-boundary combination has connecting class \(v_A+v_C\) since \(AC\) is retained. The retained color graph's connectivity and \(v_\beta=0\) now isolate every \(v_A\). For any distinct missing \(AC\), the same operation on \(AC\beta^2\) gives \(\zeta_{AC}+v_A+v_C\); hence it isolates that bit also. We have spanned all connecting bits. Norm lifting through the already surjective \(Q^h\to L_0^h\) proves \(Q^{K_0}\to L_0^{K_0}\) surjective.

Conjugation proves invariant-surjectivity for all transpositions and all disjoint-transposition Klein subgroups. For an \(S_3\) stabilizing a triple, take a transposition-fixed lift of an \(S_3\)-fixed target and average over the three cosets; division by three is permitted over \(\Z_2\). The trivial stabilizer lifts by ordinary surjectivity.

\paragraph{The stabilized injection.}
For each missing edge word, order its two empty positions to obtain two unsigned basis words, an ordinary permutation lattice \(P_1\). The map \(p:P_1\to C_1\) forgets the order with its sign relative to increasing empty positions. Its kernel \(P_e\) is the ordinary symmetric-sum lattice. Distinct occupied colors give source orbits \(R\), equal colors orbits \(U\); the corresponding kernel orbits are \(U,W\). There is a lift \(b:C_2\to P_1\) of \(\partial\): for a triangle with empty slot \(s\) deleting \(t\), give the missing edge order \((t,s)\), which maps to the normalized boundary coefficient. There is also a lift \(a:P_1\to C_2\) of \(p\): a representative of a distinct-color occupied edge with ordered empty slots has trivial stabilizer, and one with repeated occupied color has a transposition stabilizer; use the corresponding invariant lift of \(\partial\) above and translate. These yield an equivariant isomorphism
\[
 \phi:C_2\oplus P_e\ \longrightarrow\ L_0\oplus P_1,\qquad
 (x,z)\mapsto (x-a(bx+z),bx+z).
\]
Its inverse sends \((l,y)\) to \((l+ay,y-b(l+ay))\), since \(\partial a=p\) and \(pb=\partial\).

Write \(\phi=(\ell,y)\). Every orbit stabilizer of \(C_2\oplus P_e\) is trivial, a transposition, a triple \(S_3\), or a disjoint-transposition Klein subgroup. The invariant-surjectivity just proved therefore lifts \(\ell\) equivariantly to \(s_Q:C_2\oplus P_e\to Q\). The map
\[
 P\oplus C_2\oplus P_e\ \longrightarrow\ Q\oplus P_1
\]
is the ambient injection on \(P\) (in \(Q\) with zero \(P_1\)-component) and \((s_Q,y)\) on the extra summands. Its composite with \(d\oplus1\) on the extra summands is the isomorphism \(\phi\); hence it is injective with cokernel \(Z_0/P=G_{(2)}\). Both sides are ordinary permutation sums of \(R,U,W,V,T\); equal rational characters imply equal multiplicities. The only possible \(T\) columns are the tensor vectors of \(P\) at nonbaseline monochromatic words \(A^4\), and the corresponding \(T\) rows are exactly these missing facets since \(\beta^4\) is retained. Each has coefficient one at its own column and zero at other tensor columns, independent of additional lower omissions. Equivariantly remove this identity block, even if extra lift columns occur in its rows. No other \(T\) summands remain. Identifying the remaining matched orbit sums gives the claimed endomorphism.
\end{proof}

\subsection{The bounded presentation and removal of odd factors}

First we bound the number of copies of the four orbit lattices required at 2; a fixed-rank bound is essential for the arithmetic consequence below.

\begin{lemma}[Canonical orbit cover]\label{lem:cover-four}
Let \(M\) be a finite 2-primary \(S_4\)-module of additive generator rank \(r\). Suppose \(M\) has an injective endomorphism presentation on an ordinary sum of \(R,W,V,U\) over \(\Z_2\). Then it has such a presentation on \(P_0^r\otimes\Z_2\).
\end{lemma}
\begin{proof}
Let \(\mathcal C\) consist of all direct summands of finite sums of \(P_0\otimes\Z_2\). For \(A,B\in\mathcal C\),
\[
 \operatorname{Ext}^1_{\Z_2[S_4]}(A,B)=0.
\]
Indeed on an orbit \(\Z_2[S_4/H]\) in the first argument this is \(H^1(H,B)\) by Shapiro. Restrict a full permutation \(B\) to \(H\) and use Shapiro on its orbits: \(H^1(H',\Z_2)=0\) for every finite \(H'\). Direct sums and direct summands preserve the vanishing.

For each of the four stabilizers \(H\) (trivial, disjoint-transposition Klein, point \(S_3\), and transposition), choose a minimal additive generator set of \(M^H\), of size \(r_H\le r\) since \(M^H[2]\subset M[2]\). Mapping each representative coset of an orbit \(\Z_2[S_4/H]\) to its chosen fixed generator defines a cover \(q:A\to M\), with at most \(r\) copies of each orbit. It is onto (use the trivial stabilizer). Moreover \(\operatorname{Hom}(C,q)\) is onto for every \(C\in\mathcal C\): each map from an orbit is a fixed element and lifts by a linear combination of the chosen generators in that orbit type; extend maps from summands by their splitting projection.

Write \(K_q=\ker q\), a free lattice. The assumed presentation \(0\to A'\to A'\to M\to0\) is likewise surjective on \(\operatorname{Hom}(C,-)\) by the Ext vanishing. Pulling back its surjection and \(q\), both projections split equivariantly: the pullback is simultaneously \(K_q\oplus A'\) and \(A\oplus A'\). Thus \(K_q\simeq A\) by Krull--Schmidt cancellation for finite \(\Z_2\)-lattices with finite group action. To recall why it applies here, endomorphism rings are finite over the complete DVR \(\Z_2\), with \(2\) in their Jacobson radicals, and are semiperfect by lifting idempotents modulo \(2\) and the nilpotent radical of the finite-dimensional algebra there. Lattice idempotents split, and the resulting indecomposable endomorphism rings are local, giving uniqueness of decompositions and cancellation. This applies to \(K_q\) even before knowing it belongs to \(\mathcal C\). Composing \(A\simeq K_q\) with inclusion gives an endomorphism presentation. Pad each of its four orbit multiplicities to \(r\) by identities.
\end{proof}

This proof also gives a finite test for a prescribed action on a finite 2-group: construct its cover \(q\) and test \(K_q\simeq A\). Conversely that isomorphism gives a local presentation. For example its necessity implies
\[
 M^H=\sum_{I,g}\operatorname{Tr}_{H\cap gIg^{-1}}^H
                  \bigl(M^{gIg^{-1}}\bigr)
 \qquad(H\le S_4),
\]
where \(I\) ranges over the four orbit stabilizers and \(g\in S_4\). Indeed \(H^1(H,K_q)=0\) for such a presentation and the images of orbit sums in \(A^H\) are exactly these transfers. This tests an actual specified action; it is not by itself a sufficiency criterion for all underlying groups.

We next show that an arbitrary nonsingular local presentation on \(P_0^r\) can be replaced by an integral one with precisely the 2-primary group and no unwanted odd factors. It is not enough just to choose integer representatives of its orbital coefficients.

\begin{lemma}[Pure 2-adic integralization]\label{lem:integralize-four}
If \(r\ge1\) and \(F\) is a nonsingular equivariant endomorphism of \(P_0^r\otimes\Z_2\), there is an integral equivariant endomorphism of \(P_0^r\) with finite cokernel equal as an abelian group to \(\coker F\) over \(\Z_2\), and no odd part.
\end{lemma}
\begin{proof}
Let \(E\) be the largest local Smith valuation (take \(E=0\) if all are zero). Choose integer orbital coefficients congruent to \(F\) modulo \(2^{E+1}\). The integer matrix \(F_0\) is nonsingular and has precisely those local Smith valuations, by the truncated Smith form modulo \(2^{E+1}\). Work next over \(\Z_{(2)}\).

There are five split rational irreducibles of \(S_4\), of dimensions \(d_\lambda=1,1,3,3,2\), namely trivial, sign, standard sum-zero point representation, its sign twist, and the standard sum-zero representation on the three partitions into complementary pairs. Fix a rank-one matrix-unit projector \(e_\lambda\in\Q[S_4]\) on each isotype, and use an integral saturated basis of \(L_\lambda=P\cap e_\lambda(P_\Q)\) for \(P=P_0^r\). Every integral intertwiner restricts integrally to these lattices; its rational channel determinants multiply with powers \(d_\lambda\) to give its full determinant.

The inverse channel transform has denominator dividing 24 uniformly, for all \(r\). In fact \(L_\lambda\) is a primitive sublattice of \(P\), so any integral map \(C:L_\lambda\to L_\lambda\) extends to a map \(T:P\to L_\lambda\) by a nonequivariant integral projection. Then
\[
 \frac{d_\lambda}{24}\sum_{g\in S_4}gTg^{-1}
\]
is an equivariant map with precisely channel \(C\), all other channels zero. On the \(\lambda\)-isotype this follows by taking the average partial trace over the irreducible factor: \(T\) has only the one matrix-unit output row, and its diagonal multiplicity block is \(C\). On other isotypes the equivariant average with image in the \(\lambda\)-isotype vanishes. Summing over the five channels proves the denominator assertion (and likewise for coefficients in \(\Z_{(2)}\)). All five channels are nonempty for \(P_0^r\).

We require an equivariant integral matrix, invertible at 2, whose five channel determinant residues modulo 8 are any prescribed tuple of odd units. Here is a finite integer certificate within \(R\oplus W\), which is a summand of \(P_0^r\). Index its basis first by the \(24\) permutations of \(0,1,2,3\) in lexicographic order, then by the six increasing pairs. Enumerate the 39 orbital \(0\)-\(1\) matrices in order of the first row-column pair not already covered, scanning rows then columns. Each string in the table gives the 39 coefficients (single decimal digits); the right column encodes the five channel units by putting the two bits \(1\mapsto0,\ 7\mapsto1,\ 5\mapsto2,\ 3\mapsto3\) in successive positions, starting with the low two bits, in the irreducible order above:
\[
\begin{array}{c|r}
\text{orbital coefficient string}&\text{unit vector}\\\hline
\mathtt{727522764570526222065106340641620142146}&546\\
\mathtt{441032273552550526647412712327566536021}&558\\
\mathtt{014305505211330263757611077443503700544}&383\\
\mathtt{467115150223005700067555164164651432766}&368\\
\mathtt{252414366631614020073243732047411336300}&836\\
\mathtt{545110370757350506250747475523665470160}&624\\
\mathtt{740130530040101074201145320010502375700}&735\\
\mathtt{060006005524677570006764407746374165740}&54\\
\mathtt{605751011026155071266006050006572472750}&725\\
\mathtt{007332760214455766455423050220165136512}&848
\end{array}
\]
For reproducibility the table can be checked using only rational linear algebra: for each permutation \(g\), form the assignment permutation matrix \(P_g\) of \(R\oplus W\) (column indexed by an assignment, row by its \(g\)-translate). For the five representations \(\rho_\lambda\) take the bases \(e_i-e_{\rm last}\) of the stated sum-zero representations and their sign twists. Form
\[
 e_\lambda=\frac{d_\lambda}{24}\sum_g
                   (\rho_\lambda(g^{-1}))_{11}P_g.
\]
Take any rational column-space basis \(C_\lambda\), solve
\(F C_\lambda=C_\lambda A_\lambda\) for the matrix of the string in that basis, and reduce \(\det A_\lambda\) modulo 8. The ranks are \(2,1,4,3,3\); all five determinants are odd. This calculation gives the right column. Equivalently one may use the inverse coefficient convention for \(g\) with transposed assignment actions, yielding the same determinants. The ten displayed binary vectors have rank ten by elimination over \(\F_2\). Under multiplication of odd units their encodings add by bitwise exclusive-or. Their products therefore supply all \(2^{10}\) tuples. Embedding the chosen product on one \(R\oplus W\) summand, with identity elsewhere, multiplies channel determinants by precisely these residues; channel lattices of a direct sum split.

Let the channel determinants of \(F_0\) be \(d'_\lambda\) and \(e_\lambda'=\nu_2(d'_\lambda)\), with target \(t_\lambda=(-2)^{e_\lambda'}\). Multiply \(F_0\) by a certificate unit with residues \(t_\lambda/d'_\lambda\) modulo 8. The resulting target-to-actual determinant ratios are all \(1\) modulo 8 in \(\Z_{(2)}\). Multiply each channel on the right by a diagonal unit with first entry that ratio and other entries one. By the uniform inverse-transform denominator, the resulting simultaneous diagonal units reconstruct an integral-at-2 equivariant unit (the difference from identity has channel entries divisible by 8). Its determinant is a local unit. Thus the local Smith group is unchanged, and the new rational channel matrices \(A_\lambda\) have determinants \(t_\lambda\) exactly and integral-at-2 entries.

Take a local Smith factorization \(A_\lambda=U_\lambda D_\lambda V_\lambda\), with \(D_\lambda\) diagonal positive 2-powers, \(U_\lambda,V_\lambda\) invertible over \(\Z_{(2)}\). Transfer the determinant of \(U_\lambda\) across the diagonal by reciprocal scaling, obtaining \(\det U_\lambda=1,\det V_\lambda=(-1)^{e_\lambda'}\). Let \(m=2^{E+4}\). Lift \(U_\lambda,V_\lambda\) to integral unimodular matrices \(U_\lambda',V_\lambda'\) congruent modulo \(m\) and respectively congruent to \(1,D_\lambda^{-1}\) modulo 3. This is possible by CRT: determinant compatibility is \(\det D_\lambda\equiv(-1)^{e_\lambda'}\pmod3\), and reduction \(\mathrm{SL}_n(\Z)\to\mathrm{SL}_n(\Z/(3m))\) is onto. Explicitly, elementary row additions over this ring produce a unit pivot by choosing coefficients separately modulo 2 and 3, then clear the column and continue. Diagonal unit pairs \(\operatorname{diag}(u,u^{-1})\) are products of elementary addition matrices, allowing reduction to identity. Lift their inverse operations to integer elementary matrices. For determinant minus one remove and restore one row sign; dimension one is immediate. Therefore
\(A_\lambda'=U_\lambda'D_\lambda V_\lambda'\) is integral, has determinant \(t_\lambda\), agrees with \(A_\lambda\) modulo \(m\) at 2, and is identity modulo 3.

Reassemble the channels. Their difference at 2 changes orbital coefficients by multiples of \(m/8=2^{E+1}\), by the denominator bound. At 3 their congruence to identity ensures integrality by that same bound; no other prime divides 24. Hence the reconstructed coefficients are integers. The full determinant is a signed pure 2-power. Truncated Smith invariance gives exactly the desired 2-primary list, with no odd factors.
\end{proof}

\begin{theorem}[Exact finite test for four-slot pure degree two]\label{thm:h2-fpt-four}
Let \(G\) be any finite abelian group. Write
\[
 G_{(2)}=\bigoplus_{i=1}^{r}\Z/2^{e_i},
 \qquad 1\le e_1\le\cdots\le e_r,
\]
and, for \(r>0\), \(E=e_r\). If \(r=0\) then \(G\) always occurs purely in degree two on four slots. Otherwise the following are equivalent:
\begin{enumerate}
\item \(G\) occurs purely in degree two on four slots, allowing arbitrary lower omissions.
\item \(G\) has such a realization with complete lower skeleton.
\item Among the equivariant endomorphisms of \(P_0^r\) modulo \(2^{E+1}\) there is one with precisely \(46r-r\) Smith valuations zero and the remaining \(r\) equal to \(e_1,\ldots,e_r\), with no pivot zero modulo \(2^{E+1}\).
\end{enumerate}
There are \(98r^2\) orbital coefficients in (3). Thus this is a finite decision criterion, with no unbounded palette search. The prescribed odd part is unrestricted.
\end{theorem}
\begin{proof}
The Hom ranks in the order \(R,W,V,U\), obtained by counting stabilizer orbits, are
\[
 \begin{pmatrix}
 24&6&4&12\\6&3&2&4\\4&2&2&3\\12&4&3&7
 \end{pmatrix},
\]
whose sum is 98; \(P_0\) has rank 46. Modulo \(2^{E+1}\) the same orbital basis parametrizes all commuting matrices, since the entries must be constant under the diagonal action. Necessity follows from Theorem~\ref{thm:lower-omission-four} and Lemma~\ref{lem:cover-four}. Conversely lift the coefficients to integers. The truncated Smith valuations, all strictly below the modulus exponent, give the specified local group without a free part. Lemma~\ref{lem:integralize-four} removes odd factors, and Theorem~\ref{thm:orbit-universal-four} realizes the resulting matrix. The arbitrary odd cyclic blocks of Lemma~\ref{lem:natural} glue by direct sum of orbit matrices under the same theorem. This also handles \(r=0\); the zero group has a simplex realization.
\end{proof}

The theorem is a group realization criterion, not a classification of all finite actions by \(S_4\). Its naive residue test is exponential in \(E\) even at fixed \(r\), and the physical palette in the literal circuit may be very large. We next remove the dependence on exponent magnitude for decision alone.

\subsection{Effective arithmetic classification at fixed rank}

\begin{theorem}[Semilinearity and fixed-parameter bit decision]\label{thm:h2-semilinear}
For every \(r\ge1\), the nondecreasing positive 2-primary exponent lists of length \(r\) occurring in Theorem~\ref{thm:h2-fpt-four} form a Presburger-definable (semilinear) subset of \(\Z^r\). A defining quantifier-free Presburger formula can be computed effectively from \(r\) alone. Consequently the decision on binary input exponents has running time
\[
 f(r)\,\operatorname{poly}\!\left(\sum_i\log(1+e_i)\right)
\]
for a computable function \(f\). This is a decision theorem, not a practical quantifier-elimination implementation or a bound for outputting a realizing board in that time.
\end{theorem}
\begin{proof}
Put \(n=46r\) and \(b=98r^2\), and enumerate the integral orbital basis matrices \(B_1,\ldots,B_b\) of the endomorphism algebra of \(P_0^r\). This enumeration depends only on \(r\). Write \(F(x)=\sum_j x_jB_j\), and let \(\nu=\nu_2\) on \(\Q_2\). For nonzero \(t_1,\ldots,t_r\) define the following field-definable set \(X_r\):
\[
 \begin{gathered}
  1\le\nu(t_1)\le\cdots\le\nu(t_r),\\
 \exists x\in\Z_2^b,\quad A,B\in {\rm GL}_n(\Z_2):\
      A F(x) B=\operatorname{diag}(1^{n-r},t_1,\ldots,t_r).
 \end{gathered}
\]
Here invertibility over the valuation ring is expressed by integral entries and determinant valuation zero. This uses only polynomial equations and a definable valuation-ring predicate, with rational integer coefficients dependent on \(r\), not input exponent values. Smith theory and Theorem~\ref{thm:h2-fpt-four} say that the required set of exponent vectors is exactly \(\nu(X_r)\). In fact \(X_r\) is valuation-saturated: adjusting \(t_i\) by arbitrary integral units is absorbed into a diagonal unit factor multiplying \(A\).

By the \(p\)-adic semialgebraic definability theorem of Macintyre~\cite{MacintyrePadic} and the rectilinearization theorem of Cluckers~\cite[Proposition 3]{CluckersRect}, \(X_r\) has a finite partition into pieces on which the valuations of the coordinate functions \(t_i\) are simultaneously affine-linear integer functions of valuation coordinates. More explicitly, on each piece the rectilinearization domain is a product of the one-dimensional principal-unit sets \(R^{(k)}\) used in that proposition, whose valuations range over all nonnegative integers, and each coordinate function has the valuation of a constant times an integral monomial in the domain coordinates. Thus the valuation image is a finite union of affine integer images of \(\N^\ell\) (allowing a point when \(\ell=0\)); it is semilinear. This argument uses the geometric rectilinearization theorem and does not presume any complexity or computable bound on its partition data.

To obtain an effective defining formula, use quantifier elimination for Presburger arithmetic: a semilinear set has a quantifier-free description as a Boolean combination of constant integer linear inequalities, equalities and congruences. Enumerate all such candidate formulas \(\Psi\) in \(r\) variables in an effective length-lexicographic order. Translate each into a field formula on nonzero \(t_i\): a linear expression \(\sum_i a_i e_i-b_0\) is the valuation of \(z=2^{-b_0}\prod_i t_i^{a_i}\), where the \(a_i,b_0\) are fixed constants of the candidate. Equality to zero is \(z,z^{-1}\in\Z_2\), nonnegativity is \(z\in\Z_2\), and divisibility by \(m>0\) is existence of a nonzero \(w\) with both \(z/w^m\) and its inverse integral. The last equivalence uses \(\nu(\Q_2^\times)=\Z\). These translations commute with Boolean combinations; negative powers use ordinary field inverses.

For each candidate decide the first-order sentence over \(\Q_2\)
\[
 \forall t_1,\ldots,t_r\ne0,\qquad
 X_r(t)\ \Longleftrightarrow\ \Psi(\nu(t)).
\]
The right side denotes the translated field formula, not a field-language exponentiation map. The fixed \(p\)-adic field with the definable valuation predicate has an effective decision procedure~\cite{AxKochenIII,CohenPadic}. Valuation saturation and semilinearity guarantee a correct candidate, so the uniform enumeration halts with a verified defining formula. The entire preprocessing, including the coefficients and length of this formula, depends only on \(r\), not on the eventual input exponents, and is bounded by some computable function of \(r\). Evaluating a fixed quantifier-free formula on binary exponents requires only constant-count additions, fixed-coefficient multiplications, comparisons and fixed-modulus remainders for that \(r\); their bit complexity is polynomial in the indicated input length. Sorting the input if necessary is also polynomial. This proves the claimed fixed-parameter complexity.
\end{proof}

The algorithm does not construct an explicit simple list of inequalities for every rank; it computes a correct defining formula by a decidability argument. No such compiler run at production ranks is asserted. The finite residue enumeration in Theorem~\ref{thm:h2-fpt-four} remains a direct construction procedure, but the decision theorem puts no fixed-parameter bound on outputting the explicit integer matrices or palette. All results of this section concern pure degree two, and do not assume that arbitrary finite actions on prescribed abelian groups admit permutation presentations.

\paragraph{Exact finite controls for the four-slot criterion.}
The reproducibility material distinguishes the uniform arguments above from computational checks of their ingredients. The regular--pair and regular--pair--point generators expand the actual full words and check unit pivot triangularity, equality substitution and exact residual block entries, including independent \(W,W\) and \(V,V\) normalization. The ordered-pair and integrated four-orbit generators check all 26 ordered-pair-source orbital directions and all mixed inputs. Their simultaneous controls use 12,138 and 6,668 original projection rows, with exact equality substitutions and Smith or determinant checks. The local integralization control verifies the ten unit vectors and all \(1024\) residues, the \(46\)-dimensional \(P_0\) channel transform (sizes \(4,1,7,4,4\), inverse denominator 24), and two pure-2 repairs by direct modular Smith and independent Hermite index checks. The lower-omission checker constructs signed relative matrices on 610 quota ideals, verifies all qualifying invariant-lift and residue calculations (344 exact lower chains, including 287 with omissions), and gives explicit stable square spectator controls. These are exact checks of finite fixtures, not the proof of the exhaustive infinite criterion or its Presburger consequence.

%% file: h1-new.tex
\section{Complete realization criterion for finite first homology on four slots}
\label{sec:h1-four}
We now distinguish the degree of the pure homology. In degree one the answer has a particularly simple form, in contrast to the orbit-matrix criterion for degree two.

\begin{theorem}[Four-slot pure first homology]\label{thm:h1-four}
Let \(G\) be a finite abelian group. On exactly four slots, there exists a quota-downset complex, with any finite number of colors, whose only nonzero reduced integral homology is \(\Ht_1\cong G\), if and only if
\[
                         \gcd(|G|,6)=1.
\]
The trivial group is included as the acyclic case. The exclusion of the primes \(2\) and \(3\) holds for arbitrary lower-skeleton omissions.
\end{theorem}

We first prove necessity. The constructive direction uses a finite collection of integral local matrices and a uniform signed-degree construction; no search over an unbounded family of groups is needed.

\subsection{Triviality of the first-homology action}

\begin{proposition}\label{prop:h1-action}
If a four-slot quota-downset complex \(X\) has finite \(\Ht_1(X;\Z)\) and vanishing other reduced integral homology, the action of \(S_4\) on \(\Ht_1(X;\Z)\) is trivial.
\end{proposition}

\begin{proof}
The complex is connected and rationally acyclic. A \(4\)-cycle on the slots has setwise fixed nonempty faces only at monochromatic full profiles. The orientation sign of each such facet cancels its degree sign in the alternating trace. Consequently the Lefschetz number \(1\) forces precisely one monochromatic full profile. Denote its label by \(\beta\) and its closed simplex by \(\Delta\).

Consider the graph on retained unordered edge profiles: two profiles are adjacent when they occur as sides of some retained triangle. Each connected component of this graph determines a subcomplex consisting of its edges, their vertices, and the triangles and tetrahedra on those edges. Every triangle belongs to one component, as does every tetrahedron since its triangles join its six edges. Distinct such subcomplexes meet only in a set of vertices. Each is connected: the literal edge graph of a repeated-color profile is \(K_4\); that of two distinct colors is \(K_{4,4}\) minus a matching. Both are connected, and triangle adjacency joins their graphs. Each subcomplex is \(S_4\)-invariant. There are no isolated vertices of \(X\) not incident to an edge, by connectedness and slot symmetry.

Mayer--Vietoris, applied successively along intersections of dimension zero, injects the rational first homology of each component subcomplex into that of \(X\) and gives direct summands in higher degrees. Thus each is rationally acyclic. The same \(4\)-cycle Lefschetz computation forces one monochromatic full profile in each. There is only one altogether, so the graph on edge profiles is connected and contains \(\beta\beta\).

Fix a coefficient group \(A=\Z/m\Z\), and a simplicial \(1\)-cocycle \(c\) with these coefficients. For a retained ordered pair of labels \(a,b\), write \(c_{ab}(i,j)\) for its value on the directed edge from slot \(i\) of color \(a\) to slot \(j\) of color \(b\), for \(i\ne j\). In particular
\[
 c_{ba}(j,i)=-c_{ab}(i,j).
\]
Call an off-diagonal array additive if it has the form \(u(i)+v(j)\) for functions \(u,v\) on the four slots. For a retained triangle \(abc\), allowing repeated labels, slot symmetry gives
\[
 c_{ab}(i,j)+c_{bc}(j,k)+c_{ca}(k,i)=0
 \qquad (i,j,k\text{ distinct}).
\]
If \(c_{ab}(i,j)=u(i)+v(j)\), fix \(k\). Then
\[
 \bigl(c_{bc}(j,k)+v(j)\bigr)+
 \bigl(c_{ca}(k,i)+u(i)\bigr)=0
\]
on the connected bipartite graph \(K_{3,3}\) minus a matching, indexed by the three slots other than \(k\). Both bracketed expressions must be constant in their respective arguments, with opposite values. It follows that \(c_{bc}\) and \(c_{ca}\) are additive as well. This works over any abelian coefficient group and is unaffected by repeated labels or reversal of an edge. On \(\Delta\) every cocycle is a coboundary, so \(c_{\beta\beta}\) is additive. Connectedness of the edge-profile graph therefore propagates additivity to every retained edge profile.

An additive array has a unique decomposition into normalized row and column functions and a constant, normalizing both functions to vanish at slot \(0\): uniqueness follows from connectedness of \(K_{4,4}\) minus a matching. The skew relation consequently lets us write
\[
 c_{ab}(i,j)=h_{ab}(i)-h_{ba}(j)+k_{ab},\qquad h_{ab}(0)=0.
\]
Here \(k_{ba}=-k_{ab}\); in particular \(2k_{aa}=0\), which need not force \(k_{aa}=0\) in these coefficients. Apply the triangle equation again:
\begin{multline*}
 (h_{ab}(i)-h_{ac}(i))+(h_{bc}(j)-h_{ba}(j))\\
 +(h_{ca}(k)-h_{cb}(k))+k_{ab}+k_{bc}+k_{ca}=0.
\end{multline*}
For two distinct slots \(i,i'\) choose the other two slots for \(j,k\), and subtract the equations. The first bracket is a constant function; it is zero at slot \(0\). Thus \(h_{ab}=h_{ac}\) whenever the labels occur in a retained triangle, and likewise at its other vertices. For each fixed label \(a\), take the equivalence classes of ordered-neighbor types under these particular triangle equalities. Within each class lift the common normalized function consistently to integer coefficients, denoted \(\widetilde h_{ab}\). The directed edge cochain
\[
                 \widetilde h_{ab}(i)-\widetilde h_{ba}(j)
\]
is an integral cocycle by the lifted equalities, also for repeated labels. Since \(H^1(X;\Z)=0\), it is a coboundary. After reduction modulo \(m\), the class of \(c\) is therefore represented by the slot-independent constants \(k_{ab}\). Slot permutations fix this directed cochain, also when the labels coincide. This proves that \(S_4\) fixes \(H^1(X;\Z/m\Z)\) for every \(m\).

By the natural universal coefficient theorem this group is \(\operatorname{Hom}(G,\Z/m\Z)\). When \(m\) is the exponent of \(G\), these homomorphisms separate points of \(G\). Hence \(S_4\) acts trivially on \(G\) itself.
\end{proof}

\subsection{The obstructions at two and three}

\begin{proposition}\label{prop:h1-odd}
Under the hypotheses of Proposition~\ref{prop:h1-action}, \(G\) has no nonzero \(2\)-primary part.
\end{proposition}
\begin{proof}
Use the Klein four group \(E\) of regular translations on the slots. We recall the integral localization argument in this degree. The pair \((X,\Delta)\) has sole relative finite homology \(G\) in degree \(1\). Every face outside \(\Delta\) has proper setwise stabilizer in \(E\) because \(E\) is transitive and the only monochromatic full profile is \(\beta^4\).

For each nonzero character \(\ell:E\to\F_2\), let \(c_\ell\in H^2(E;\Z)\) be its integral connecting class for \(0\to\Z\xrightarrow{2}\Z\to\F_2\to0\), and let \(D_{\Z}\) be the product of the three such classes. On every proper subgroup of \(E\) at least one of the characters restricts to zero, so \(D_{\Z}\) restricts to zero. The oriented relative cellular cochains are sums of modules induced from proper stabilizers, possibly twisted by their orientation characters. Shapiro's lemma and cup-product compatibility kill their group cohomology after inverting \(D_{\Z}\). The group-first hypercohomology spectral sequence consequently has zero localized abutment (the cellular degree is bounded). Ordinary integral universal coefficients give sole relative cellular cohomology \(G^\vee=\operatorname{Hom}(G,\Q/\Z)\) in degree \(2\). The cohomology-first spectral sequence has one row, and hence
\[
                  H^*(E;G^\vee)[1/D_{\Z}]=0.
\]
This is the integral condition, with no restriction to elementary groups or to reduction of a two-row complex.

Proposition~\ref{prop:h1-action} makes every cyclic primary summand of \(G^\vee\) a trivial coefficient module. If a summand \(\Z/2^u\Z\) with \(u\ge1\) is present, its localized group cohomology must vanish. But the coefficient map from this trivial module to \(\F_2\) sends \(1\) to \(1\), and sends
\[
             D_{\Z}^k\cdot 1
       \quad\text{to}\quad
        \bigl(t_1^2t_2^2(t_1+t_2)^2\bigr)^k
         \in H^*(E;\F_2)=\F_2[t_1,t_2].
\]
Here reduction of the integral connecting class is the usual mod-two Bockstein, the square of its degree-one character. The polynomial is nonzero for every \(k\ge1\). Thus \(1\) survives localization, a contradiction at every exponent \(u\).
\end{proof}

\begin{proposition}\label{prop:h1-not-three}
Under the hypotheses of Proposition~\ref{prop:h1-action}, \(G\) has no nonzero \(3\)-primary part.
\end{proposition}
\begin{proof}
Let \(C=\langle(123)\rangle\) and \(\tau=(12)\), so conjugation by \(\tau\) inverts \(C\). Pass to the barycentric subdivision and let \(F=|X|^C\). A setwise fixed simplex of the subdivision is a chain of original faces of different sizes, each fixed as a set; its barycentric vertices are fixed pointwise. An original nonempty fixed face must consist of the singleton fixed slot, the monochromatic triplet of permuted slots, or both. The singleton and triplet are incomparable, so their fixed-face poset has chains of length at most two. Thus \(F\) is a graph, possibly disconnected, and \(\Delta^C\) is an interval. Moreover \(\tau\) fixes every such original face as a set and hence fixes \(F\) pointwise.

Restriction of integral relative cochains from \((X,\Delta)\) to \((F,\Delta^C)\) is surjective, with kernel the cochains of \((X,\Delta\cup F)\). All cells of the latter pair have trivial \(C\)-stabilizer in the barycentric subdivision, so their group cohomology vanishes in positive degrees by Shapiro. Bounded cellular degree then implies that the high-degree hypercohomologies of \((X,\Delta)\) and \((F,\Delta^C)\) are isomorphic. The isomorphism is natural for \(\tau\), acting with its conjugation automorphism on \(C\).

On the first pair the sole ordinary integral cohomology is \(M=G^\vee\) in degree \(2\), with trivial action by Proposition~\ref{prop:h1-action}. In sufficiently high even total degree \(2k+2\), its hypercohomology is \(H^{2k}(C;M)=M/3M\). The integral generator \(c\in H^2(C;\Z)\) gives cyclic periodicity; inversion sends \(c\) to \(-c\), by the integral connecting map from \(\operatorname{Hom}(C,\F_3)\). Thus \(\tau\) acts on \(H^{2k}(C;M)\) by scalar \((-1)^k\) (the invariant coefficients in degree zero are fixed).

On the second pair, relative ordinary integral cohomology is free and occurs only in degrees \(0,1\), because \(F\) is a graph and \(\Delta^C\) a contractible nonempty interval. Its cochains split integrally into cohomology and contractible pairs, equivariantly since both actions are pointwise trivial. In high even total degree \(2k+2\), the degree-one row contributes zero, as \(H^{2k+1}(C;\Z)=0\). The degree-zero row contributes copies of \(H^{2k+2}(C;\Z)\cong\Z/3\Z\), on each of which \(\tau\) has scalar \((-1)^{k+1}\). The two scalars under the equivariant comparison are opposite. Multiplication by two is invertible on a group killed by three, so an isomorphism with these actions is possible only for the zero group. Hence \(M/3M=0\), excluding the \(3\)-primary part of \(G\).
\end{proof}

\subsection{A constructive reduction to thirteen-dimensional matrices}

We prove the positive direction of Theorem~\ref{thm:h1-four} by constructing every cyclic order \(m\) prime to six. We first specify a general local construction. Let \(L\) be a connected simplicial \(2\)-complex, with finite \(H_1(L;\Z)\) and \(H_2(L;\Z)=0\), and fix a spanning tree of its graph. Call the other edges selected. The ordinary oriented triangle boundary to selected-edge coordinates is a square integral matrix \(D\), nonsingular with cokernel \(H_1(L;\Z)\). Indeed these coordinates identify the ordinary cycle lattice with the free lattice on selected edges. In particular every triangle has at least one selected edge, since otherwise \(D\) has a zero column.

For each ordered triangle \((a,b,c)\) introduce its own new apex \(x\) and attach the tetrahedron \(abcx\) along the old face. This is a homotopy expansion. Add \(ax\) to the tree and select \(bx,cx\). The four local ordered triangles are
\[
                       abc,\quad abx,\quad acx,\quad bcx.
\]
Use the enlarged vertex palette and one new baseline color \(\beta\). The following profiles specify a four-slot quota downset:
\begin{enumerate}
\item retain all vertices and edges; among triangles without \(\beta\), retain the distinct-label triangles of the enlarged simplicial complex and both repeated-label triangles \(aab,abb\) on each of its edges;
\item among triangles with \(\beta\), omit exactly \(\beta ab\) on selected edges;
\item retain a full profile with \(\beta\) precisely if every triangular face is retained;
\item retain every apex tetrahedral profile \(abcx\) without \(\beta\). Of the twelve one-repeat profiles obtained from the four ordered triangles (repeat each vertex in its local order), retain nine, omitting a specified triple of indices from \(0,\ldots,11\). Omit all other full profiles without \(\beta\).
\end{enumerate}
All full profiles retained have their faces retained. The omitted triples of indices will be chosen below. Each original triangle uses private \(x\), so distinct local tetrahedra have no shared auxiliary faces.

We describe the exact integer matrices, including how to verify the finite local computations. Write \(R\) for the lattice of the \(24\) assignments of four distinct formal positions, and \(U\) for the \(12\) assignments of a profile with one repeated color. For the ambient complete join, top cycles have the primitive tensor-difference basis indexed by all four-slot words without \(\beta\). Relative chains for our downset have only degrees \(3,2\), since all edges are retained. The ambient top-cycle projection followed by the relative differential is the three-term presentation computing \(\Ht_3,\Ht_2,\Ht_1\) respectively as its first kernel, middle homology, and last cokernel. In tensor-difference coordinates the projection replaces nonempty subsets of slots by \(\beta\) with sign \((-1)^{\#\mathrm{replaced}}\); on relative top words the boundary deletes a slot, with positive coefficients in the complementary-empty orientation. In slot-increasing orientation deletion of slot \(k\in\{0,1,2,3\}\) has sign \((-1)^k\); multiplying each one-blank relative row by \((-1)^k\) for its empty slot makes these coefficients positive. This is an integral change of orientation. Their composition vanishes because the ambient top words represent cycles.

An omitted full word without \(\beta\) gives a unique unit selector of its own top-cycle column. After eliminating these, each omitted triangle without \(\beta\) gives a unique selector of its \(\beta\)-completion, with no retained source containing that triangle. Remove both types of unit pairs. The surviving source consists of the retained full words without \(\beta\). The target of their projection consists of \(R\) on every triangle (\(\beta\) plus the triangle) and three copies of \(U\) on every selected edge \(ab\) (the profiles \(\beta aab,\beta abb,\beta\beta ab\)); the final relative lattice is \(R\) on each selected edge (\(\beta ab\) with one empty slot). Every auxiliary triangle has a selected edge among \(bx,cx\), and each original triangle has one by nonsingularity of \(D\). This verifies the enumerations.

For a selected ordered edge, let \(B_e:U^{\oplus3}\to R\) be its actual last boundary on these three profile types. The image is the sign-zero sublattice of \(R\), primitive of rank \(23\), and \(K_e=\ker B_e\) is free of rank \(13\). One way to see this is to arrange the endpoint, missing, and baseline positions in the four-position frame. The three boundary blocks, after a unit triangular column change, become the duplication maps on the pairs of assignments differing by the three star transpositions of the baseline position. Their sums identify every assignment with its sign times the identity assignment; the star transpositions generate \(S_4\). The quotient is exactly a free sign line. Equivalently the direct literal matrix \(B_e\) has \(23\) unit pivots with zero residual, and sign annihilates it. The exact certificate used below uses the latter description.

For each apex tetrahedron split the private part of the target as follows: \(R^{\oplus3}\) on its auxiliary triangles and \(U^{\oplus6}\) on its two private selected edges \(bx,cx\), of total rank \(144\); the final private lattice is \(R^{\oplus2}\), rank \(48\). Local source rank is \(24+9\cdot12=132\). The other target rows (its original triangle and the old selected edges) have no boundary in the private final lattice, because they do not contain the private apex.

The finite local calculations for the types used in our construction are recorded below. The private boundary is primitive surjective of rank \(48\); the local source projects into its kernel with primitive rank \(96\), hence onto that kernel. Eliminate the \(48\) private boundary unit pairs and the \(96\) projection unit pairs. Source becomes \(L_t\), the free rank-\(36\) kernel of the private projection. Its projection to the original triangle \(R\) has primitive rank \(23\), exactly the sign-zero sublattice. Its own kernel \(K'_t\) has rank \(13\). For each old selected edge of this triangle, the source \(K'_t\) projects into \(K_e\) by the chain relation, giving an integral \(13\times13\) matrix \(H_c(t)\), where \(c\in\{0,1,2\}\) is the position of the omitted original vertex and \(t\) denotes the omitted-index triple.

For clarity, these eliminations identify the homology without assuming any splitting over the slot group. Splitting the surjective private boundary into a section and kernel and clearing the section rows leaves all old target generators unchanged; the image of the private projection is the kernel just computed. Its unit pairs can be removed using its cycle images. Private parts of different apex tetrahedra are disjoint. After these cancellations, quotienting each old final \(R\) by \(\operatorname{im}B_e\) gives \(D\), since the alternating assignment functional reads the ordinary signed orientation. Thus the last cokernel is \(\operatorname{coker}D\). In a middle cycle the old triangle \(R\)-coordinates have zero image in \(\ker D\) on their sign quotients, since \(D\) is injective. They are in the sign-zero image of \(L_t\); remove them by such source images. The remaining cycles lie in the sum of \(K_e\), with ambiguity exactly the images of \(K'_t\). If \(E_L\) is the square matrix of the blocks \(H_c(t)\) on these old incidences, we have
\[
 \Ht_1\cong\operatorname{coker}D,\qquad
 \Ht_2\cong\operatorname{coker}E_L,\qquad
 \Ht_3\cong\ker E_L.                         \tag{H1.0}
 \label{eq:h1-apex-reduction}
\]
Here and below an incidence reversing the chosen ordered edge uses the corresponding edge-endpoint permutation on \(K_e\). All constructions retain the full vertex-edge skeleton, so reduced degree zero vanishes.

\subsection{Exact local data and how they are verified}

We give the local computation recipe rather than listing dozens of large matrices. For each local tetrahedron set its labels to \(1,2,3,4\) in order, and \(\beta=0\). Enumerate each profile by all distinct permutations of its four entries, in lexicographic order; an empty position is denoted by \(-1\). Order the four triangles as \(123,124,134,234\), and repeat each triangle's three vertices in local order. The source consists of permutations of \(1234\) followed by the nine retained groups of repeat words. For the private projection order the target as the permutations of \(0124,0134,0234\), then the two edge groups on \(24\) and \(34\). Each edge group for ordered labels \(a,b\) is the concatenation of permutations of \(0aab,0abb,00ab\). The final private boundary rows are permutations of \((-1,0,2,4)\) and \((-1,0,3,4)\). The old triangle projection rows are permutations of \(0123\). Form the integer projection entries by the replacement rule explicitly above, and the differential by deletion; no weights other than \(0,\pm1\) are used.

To compute a primitive kernel basis, perform integer row elimination using a pivot of absolute value one, choosing the lexicographically first such entry in the remaining submatrix and permuting its row and column to the leading position. Normalize its sign, clear below by row operations, and record column permutations. Once the remaining block is zero, assign the nonpivot variables the identity matrix and solve the triangular equations by back substitution, undoing the recorded permutation. This supplies a basis over \(\Z\) (no nonunit division), and its free-coordinate rows are an identity. Apply this to the private boundary, the private projection, and the old triangle projection of the latter kernel. For the fixed edge kernel \(K_e\) use the canonical labels \(1,2\) and order just described; project onto its free-coordinate rows. For each \(H_c(t)\), compute the actual old edge projection on the computed \(K'_t\) basis, and read these coordinates after the ordered endpoint relabeling; multiplication by the fixed kernel basis must reproduce the whole projection. This also verifies that the columns lie in \(K_e\).

The following are exact local determinant triples in this common convention; in every case the private boundary has \(48\) unit pivots, the private projection \(96\), the old triangle projection \(23\), each with zero residual; the old triangle image is sign-zero. The rank assertions and all old-edge basis factorizations are finite exact identities in the accompanying checker. The abbreviated type \(012\), for example, means omission of indices \(0,1,2\), not a profile count.
\[
\begin{array}{c|rrr}
t & \det H_0(t)&\det H_1(t)&\det H_2(t)\\ \hline
012&-1&1&-1\\
015&16&-16&1\\
017&-1&1&-16\\
025&-16&1&-16\\
045&-16&16&-1\\
123&16&-16&1\\
126&16&-1&16\\
135&-1&16&-1\\
157&-1&16&-1\\
167&16&-1&16\\
234&16&-16&1\\
345&-1&1&-1
\end{array}                                                    \tag{H1.1}
\label{tab:h1-local-types}
\]
No nonsingularity of all local boundary matrices is presumed; only the specific unit pivots and inverse matrices specified here are used.

\subsection{Signed degrees and a neutral twelve-loop sequence}

Choose target circle \(q_0,q_1,q_2\) and a cyclic source walk \(f_0,\ldots,f_L=f_0\) on \(\Z/3\Z\) with consecutive terms distinct. Each step is forward or backward according as its increment is \(+1\) or \(-1\). Give the source circle distinct vertices \(p_0,\ldots,p_{L-1}\), mapped to \(q_{f_j}\). For \(L\geq3\), its simplicial mapping cylinder followed by coning the source at a fresh vertex \(a\) has ordered triangles
\begin{align*}
 T_{1,j}&=(p_j,p_{j+1},q_{f_{j+1}}),\\
 T_{2,j}&=(p_j,q_{f_j},q_{f_{j+1}}),\\
 T_{3,j}&=(a,p_j,p_{j+1}),
\end{align*}
with cyclic source indices. The prism squares triangulated by the first two faces give the usual mapping cylinder, also at reversals of the walk (each edge maps nondegenerately, and the source vertices distinguish the prisms). Its degree is the signed step count divided by three, say \(m>0\). The mapping-cone sequence gives \(H_1=\Z/m\Z\), \(H_2=0\).

Choose the spanning tree \(q_1q_2,q_2q_0\), all \(p_j q_{f_j}\), and \(ap_0\). The selected ordered edges are the base \(q_0q_1\), the source \(p_jp_{j+1}\), the diagonal \(p_jq_{f_{j+1}}\), and the radial \(ap_j\) for \(j\geq1\). There are \(3L\) selected edges and original triangles. Every chosen selected-edge order agrees with its triangle incidence order, except the base on a backward step \(q_1\to q_0\). On that incidence the integral ordered-endpoint reversal permutes the actual edge rows and restricts to an involutory unit \(J\) of \(K_e\).

Use pattern triples \(t_{1,j},t_{2,j},t_{3,j}\) for the three triangle types. Put
\[
 \mathcal L(u,v)=H_0(v)H_1(v)^{-1}H_1(u)H_2(u)^{-1},\quad
 \mathcal G(w)=H_0(w)H_2(w)^{-1},\quad
 \mathcal A(w)=-H_1(w)H_2(w)^{-1}.
\]
All inverses in what follows are units in the chosen cases. The diagonal, source and radial equations in \(E_L\), for vectors \(x_{l,j}\in\Z^{13}\), are respectively
\begin{align*}
 &H_1(t_{1,j})x_{1,j}+H_1(t_{2,j})x_{2,j},\\
 &H_2(t_{1,j})x_{1,j}+H_0(t_{3,j})x_{3,j},\\
 &H_2(t_{3,j})x_{3,j}+H_1(t_{3,j-1})x_{3,j-1}\quad(j\geq1).
\end{align*}
Eliminate using the units \(H_1(t_{2,j})\), \(H_2(t_{1,j})\), and \(H_2(t_{3,j})\). Set \(y_j=H_2(t_{3,j})x_{3,j}\), \(P_0=I\) and \(P_{j+1}=\mathcal A(t_{3,j})P_j\). The precise remaining base matrix in \(y_0\)-coordinates is
\[
       S=\sum_{j:\,\{f_j,f_{j+1}\}=\{0,1\}}
       J_j\,\mathcal L(t_{1,j},t_{2,j})\mathcal G(t_{3,j})P_j,
       \qquad J_j=\begin{cases}I&(f_j,f_{j+1})=(0,1),\\J&(f_j,f_{j+1})=(1,0).\end{cases}                 \tag{H1.2}
\label{eq:h1-transfer}
\]
All other pivots integral units, so \(E_L\) unimodular iff \(S\) is.

Write \(\delta=012\). The exact local matrices satisfy \(\mathcal A(\delta)^2=I\). Consider a block of \(36\) forward steps (twelve positive loops). Use \(t_3=\delta\) always and \(t_1=t_2=\delta\) except on the twelve base-edge steps. On these, in chronological order, take the following ordered pairs:
\[
\begin{array}{c|cc@{\qquad}c|cc}
 k&t_1&t_2& k&t_1&t_2\\\hline
0&012&126&6&045&012\\
1&045&017&7&157&345\\
2&012&345&8&123&012\\
3&045&126&9&345&025\\
4&015&025&10&234&345\\
5&157&126&11&345&167
\end{array}                                                     \tag{H1.3}
\label{tab:h1-neutral}
\]
All needed pivot determinants in \eqref{eq:h1-transfer} are units by the local data. The following finite \emph{full matrix} identities are verified from the literal integer recipe, for each \(r=0,1,2\) (the phase of the base step):
\[
 \sum_{k=0}^{11}\mathcal L(t_{1,k},t_{2,k})
     \mathcal G(\delta)\mathcal A(\delta)^{3k+r}=0,\qquad
                 \mathcal A(\delta)^{36}=I.                      \tag{H1.4}
\label{eq:h1-neutral}
\]
They involve \(13\times13\) integer matrices, not merely their determinant factors. Consequently appending this neutral block to any preceding sequence increases the ordinary degree by twelve without changing \(S\): the additional sum is zero times the incoming transport on the right, and the outgoing transport unchanged. This works for each phase.

For degree one use three positive steps with default types; the base residual is a product of units. For degree five use fifteen positive steps, \(t_1=t_2=\delta\) always and the chronological \(t_3\) list
\[
 \begin{gathered}
 012,\ 135,\ 123,\ 012,\ 012,\ 345,\ 345,\ 157,\\
 345,\ 157,\ 345,\ 345,\ 157,\ 157,\ 123.
 \end{gathered}                                                    \tag{H1.5}
\label{eq:h1-five-seed}
\]
Starting at \(q_0\), the base steps are the first in each triple. Substitution in \eqref{eq:h1-transfer} gives determinant \(1\) (all thirteen Smith entries are units), as checked by exact integer arithmetic. This first cyclic order-five seed also admits an independent block replay of its entire \(585\times585\) condensed matrix using \(44\) unimodular \(13\times13\) pivots and the final unit residual.

For a negative seed of degree \(-1\) or \(-5\), use the same local types and start at \(q_1\), walking backwards. The base steps remain first in each triple, now all reversed. The base residual becomes exactly \(J\) times the positive one; all other equations and transport products are unchanged. Both negative seeds therefore have unit residual as well.

Every positive integer \(m\) prime to six is uniquely expressible
\[
                   m=s+12k,\qquad
                   s\in\{1,5,-5,-1\},\quad k\geq0 .
\]
Use the seed of signed degree \(s\) followed by \(k\) forward neutral blocks. Each seed returns to its starting target vertex; after a negative seed, the forward blocks start at \(q_1\) and their base steps have phase two, covered by \eqref{eq:h1-neutral}. The source length is \(3|s|+36k\), and the signed degree is exactly \(m\), even if direction reverses at the junction. The mapping-cylinder triangulation is nondegenerate: consecutive target labels differ, all source vertices are distinct, and the prism triangulations identify only the intended shared edges. A selected edge has the stated ordered incidence everywhere except the reversed base steps, for which \(J\) was included. This gives an actual simplicial Moore complex and, by the explicit quota construction, an actual four-slot board. Its residual \(S\) is the seed unit, so \eqref{eq:h1-apex-reduction} yields pure \(\Ht_1=\Z/m\Z\), \(\Ht_2=\Ht_3=0\). No bounded-degree enumeration is involved in this extension. The trivial group may instead be represented by \(\Delta\).

For a general finite abelian group of order prime to six, decompose it into cyclic factors of orders prime to six. Use the private palettes of the above boards, identifying the common baseline simplex only, and omit mixed-private-palette faces (including their edges). The complexes meet just in the contractible \(\beta\)-simplex, so their reduced homologies direct sum. This proves the positive direction of Theorem~\ref{thm:h1-four}; Propositions~\ref{prop:h1-odd} and~\ref{prop:h1-not-three} prove its converse.

\subsection{Finite certificates for the construction}

The ring-theoretic proof of Proposition~\ref{prop:h1-action} requires no computation; the accompanying local integer certificate independently checks it using the \(24\times36\) triangle matrix, whose Smith form has \(23\) unit entries and one zero. For completeness the construction has literal, exact finite verification of every local type in \eqref{tab:h1-local-types}, all primitive elimination ranks and kernel factorizations, the unit endpoint reversal, all three phases of the full neutral matrix identities \eqref{eq:h1-neutral}, and the full exact cyclic seed determinant. Selected test degrees \(1,5,7,11,13,17,19,23,29,113\) replay the uniform residual; degrees \(5,7,11,13,17,29\) also independently assemble the oriented incidence and entire condensed matrix and perform its unit block elimination (up to dimension \(3393\)). These controls are not extrapolated to arbitrary orders; the signed seed/neutral-block proof supplies the quantifier.

A separate internal reconstruction of the order-five actual board verified all allowed profiles, the omitted-full and omitted-triangle selectors, and the sparse zero chain composition on the \(5940\), \(9180\), \(3240\) surviving coordinates. Independent internal proof checks tested the component and cochain arguments including repeated labels, the all-exponent localization at two, the fixed-graph parity at three, and the sign reversal in the constructive direction. These are computational and AI-assisted internal checks, not independent human peer review or formal kernel certification.